\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs,enumitem,booktabs,array,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{22,53,88}
\definecolor{sea}{RGB}{0,96,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\setlist{leftmargin=*,itemsep=2pt}

\title{\bfseries Smooth Quartics with\\Arbitrary Integral Images\\[4pt]
\large Strong Approximation, Polynomial Sections and\\
the Signature of a Number Field}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdftitle={Smooth Quartics with Arbitrary Integral Images: Strong Approximation, Polynomial Sections and the Signature of a Number Field},pdfauthor={David Ganz},pdfsubject={Integral points, strong approximation and Diophantine representation}}
\begin{document}
\maketitle
\begin{abstract}
Every computably enumerable subset of $\mathbb Z^a$, $a\ge1$, is
the integral image of a smooth surjection to affine space defined by
one equation of total degree four. For the same family, over the
integers of any number field, a polynomial section exists exactly
when the field has a complex place. The union of section images is
Zariski dense exactly when the field is totally imaginary. In mixed
signature its closure is an explicit divisor. Over totally imaginary
fields restrictions of integral sections to every finite subscheme
of the base form a nonthin set, with a linear bound on the degree
in terms of the length of the subscheme.

At every integral parameter the fiber has local integral points
everywhere, a rational point and constant Brauer group. Rational
points satisfy strong approximation off any one finite or complex
place and can avoid any prescribed thin subset. Omission of one
real place never suffices. The construction uses ordinary
Diophantine representation. In a second family every integer pair
$(n,x)$ has a computable integral lift, yet the set of $n$ admitting
an affine-linear integral section in $x$ can be any computably
enumerable set. Using separate single-fold and
finite-fold representation theorems we obtain finite sets of
integral points and prescribe the computational degrees of lists
of coordinate projections, even when every integer parameter has
an integer lift.
\end{abstract}
\clearpage
\tableofcontents
\section{Integral images, individual points and uniform choices}
\label{intro}

Consider a polynomial equation over $\mathbb Z$ with one parameter
$x$. Suppose that, for every integer $n$, substituting $x=n$
leaves an equation with an integer solution. Can the solutions be
chosen by polynomials in $x$? What if we allow the coefficients
of those polynomials to lie in a larger ring of integers?

We construct an equation for which the answer over $\mathbb Z$
is negative and the answer over the integers of a number field
$L$ is determined exactly by the existence of a complex place.
The equation defines a smooth family. Its fibers have strong
approximation away from each individual prime. Yet, for a field
with both real and complex places, even allowing \emph{all}
integral polynomial choices together reaches only a divisor.
Within every integral fiber there are points outside that divisor
satisfying any compatible finite collection of local conditions
away from one complex place.

The construction is uniform in another sense. The assumption that
all integer parameters have a solution can be replaced by an
arbitrary computably enumerable condition on the parameters. The
same criterion for sections continues to hold over every number
field. We describe first the conclusions that use only classical
Diophantine representation, and then the stronger conclusions
that control the number of witnesses.

\subsection{Three questions for one equation}

For $a\ge1$ let $E\subseteq\mathbb Z^a$ be computably enumerable
(c.e.), meaning that a procedure can list its members, with no
requirement of a decision procedure for nonmembership. For a
morphism $\pi:X\to\mathbb A^a_{\mathbb Z}$ its integral image is
$\pi(X(\mathbb Z))$. A section over $\mathcal O_L$ means a section
after base change to $\mathcal O_L$. All our schemes $X$ are affine
hypersurfaces in a specified affine space over the base. Thus a
section is a tuple of polynomials in $x=(x_1,\ldots,x_a)$ with
coefficients in $\mathcal O_L$ satisfying the equation identically.
It is constant if the fiber coordinates are constant. We use
$X_L$ for the variety obtained by base change to the field $L$.
A complex place of $L$ means a pair of conjugate nonreal embeddings.

\begin{mainthm}[Integral images and sections]\label{main:sign}
For every $a$ and $E$ as above there is a smooth surjection
\[
                     \pi:X\longrightarrow\mathbb A^a_{\mathbb Z}
\]
given by one integral equation of total degree four in the base
and fiber variables together, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The integral image is $E$. All geometric fibers are integral
and factorial, with only constant units.
\item For every number field $L$, an $\mathcal O_L$-section exists
if and only if a constant $\mathcal O_L$-section exists, if and
only if $L$ has a complex place.
\item In $X_L$ the closure of the union of the graphs of all
$\mathcal O_L$-sections is empty for totally real $L$, a proper
geometrically integral divisor for $L$ of mixed signature, and
all of $X_L$ for totally imaginary $L$.
\item For every finite place $p$ of every $L$ there is a constant
section over the elements of $L$ integral outside $p$.
\end{enumerate}
\end{mainthm}

In particular the field in (ii) may vary after the equation has
been fixed. One can take $E=\varnothing$, or $E=\mathbb Z^a$, or
a complete c.e.\ set under many-one reductions. The number of
fiber coordinates depends on a polynomial presentation of $E$.

For the next statement recall that a thin set of rational points
of a geometrically integral variety is contained in a finite union
of proper closed subsets and images of rational points under
dominant generically finite maps of degree at least two from
integral varieties. We use characteristic zero in this definition.
A nonthin set remains Zariski dense after removing any given thin
set. By approximation off $p$ we mean strong approximation in the
restricted product over all places other than $p$, so integrality
outside the finitely many places of a basic approximation problem
is part of the requirement.

\begin{mainthm}[Individual fibers]\label{main:point}
For the same $X$, let $L$ be any number field and
$\xi\in\mathcal O_L^a$. Write $V=(X_\xi)_L$ for the variety over
$L$ obtained from the fiber at $\xi$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are integral points over every completed integer ring,
points over all archimedean completions and an $L$-point. The product of the normalized
finite local densities converges to a positive number bounded away
from zero uniformly in $\xi$ for fixed $L$.
\item The natural map $\operatorname{Br}L\to\operatorname{Br}V$ is
an isomorphism. Every finite \'etale cover of $V$ comes from the
ground field.
\item Strong approximation off a single place $p$ holds exactly
when $p$ is finite or complex. In these cases the $L$-points in each
nonempty adelic open away from $p$ are nonthin.
\item Using the arithmetic purity theorem for affine quadrics
\cite{APCHZ}, the approximation and nonthinness in \textup{(iii)}
at finite or complex $p$ persist on deleting a closed subset of
codimension at least two.
\end{enumerate}
\end{mainthm}

In mixed signature, omit a complex place. One may impose integrality
at every finite place, arbitrary compatible open conditions at the
remaining places of a finite list, and avoidance of any given thin
set. Even after imposing these conditions one can find points of
the fiber reached by no integral section. In the totally imaginary
case we can instead require points in several fibers to be obtained
from a \emph{single} section while escaping thin sets in the product.

\begin{mainthm}[Simultaneous evaluation]\label{main:jets}
If $L$ is totally imaginary and $D\subset\mathbb A^a_L$ is a finite
closed subscheme of length $d\ge1$, the restrictions of integral
sections of degree at most $6\max(1,d-1)$ form a nonthin set in
the variety of sections over $D$. For one rational point of the
base, degree two suffices.
\end{mainthm}

The variety here is the restriction of scalars from $D$ of the
base change of $X_L$ to $D$. When $D$ consists of $d$ distinct
$L$-points it is the product of their fibers. A thickened point
tests coefficients of Taylor expansions. We give explicit
parametrizations, including the verification for nonreduced $D$,
in Section~\ref{jet:sec}. Nonthinness does not assert that one
can prescribe every tuple of integral values. Polynomial evaluation
itself imposes congruences on the values at nearby points.

\subsection{What counting witnesses adds}

A polynomial representation of $E$ is finite-fold if the full set
of auxiliary tuples above each input is finite. In contrast to
a finite morphism, this condition is imposed only on integral
points. Our geometric fibers have large positive dimension.
We use the natural-number single-fold theorem of OpenAI
\cite{FFsingle} and the totally real finite-fold theorem of the
Truth Mines contributors \cite{FF404} as external results.
The latter uses the former. We distinguish their roles and the
conversion between the coefficient rings in Section~\ref{fin:start}.

\begin{mainthm}[Finite integral sets and information in projections]
\label{main:finite}
Under the external single-fold theorem over the natural numbers,
the family in Theorems~\ref{main:sign}--\ref{main:jets} can be
chosen with $X_\xi(\mathbb Z)$ finite for every integer tuple $\xi$.
Under the totally real finite-fold theorem, arbitrary c.e.\ integral
images with finite integral fibers can also be realized over each
fixed totally real integer ring, with the geometry and approximation
of Theorem~\ref{main:point} over extensions of its fraction field.

Over $\mathbb Z$ the single-fold input also gives the following
realization. Let $m\ge1$. Assign a c.e.\ Turing degree $\mathbf a_S$
to each subset $S\subseteq\{1,\ldots,m\}$, monotonically for
inclusion, with $\mathbf a_\varnothing=\mathbf 0$. Prescribe also
a c.e.\ degree $\mathbf b\ge\mathbf a_{\{1,\ldots,m\}}$. In a
single smooth quartic family over the integer line, each integer
fiber has a nonempty finite set of integral points. There are $m$
marked coordinates such that the list of distinct projections to
$S$, as a function of the parameter, has degree $\mathbf a_S$.
The cardinality of that list has the same degree. The list of all
points and its cardinality each have degree $\mathbf b$.
\end{mainthm}

For example one can make the list on every proper subset of the
marked coordinates computable while the joint list has the degree
of the halting problem. Or every marked projection can be computable
and the full count can have that degree. The proof uses independent
parity constraints. A projection missing one bit of a parity block
cannot detect whether the constraint was imposed. This construction
requires care in passing from a prescribed finite alphabet to all
the integral points, since extra witnesses could carry additional
information. The exact upper bound on the degree of the full list
uses the single-fold input.

\subsection{The equation and the proof plan}

Choose quadratic tests $f_j(y,w)=0$ for membership of $y$ in $E$
by recording the intermediate values in an ordinary Diophantine
representation. Include a test for the sign of $y_1$ with a
choice of sign and a sum of four integer squares. Introduce
$u=1+2t$, a coordinate $b$ and six coordinates $v_i$. Put
\[
 H=\big( u^2 f_j(y/u,w/u),\ b-u^2,\ uy_i-x_i b\big)_{j,i},
\]
where the notation means one entry per test, one entry $b-u^2$ and
one per input coordinate. The fractions are expanded as polynomials.
Our equation is
\begin{equation}\label{intro:eq}
       \frac{(1+2t)^4-1}{8}+\sum_{h\in H} h^2+\sum_{i=1}^6 v_i^2=0 .
\end{equation}
The first quotient is an integral polynomial and the whole equation
has degree four. Its roles over different rings can be seen directly.

\begin{itemize}
\item Over $\mathbb Z$, $u$ is an odd nonzero integer. Thus the
first term is nonnegative and all residuals vanish. Over totally
real rings the analogous argument uses a trace and a norm.
\item In residue characteristic two the derivative in $t$ is one.
At the other characteristics a weighted Euler identity gives
smoothness. The six squares split into three hyperbolic pairs
over an algebraic closure in those characteristics.
\item At $t=-1/2$, $y=w=b=0$, a rational solution independent of
$x$ is immediate. To get an integral constant section over a field
with a complex place we instead approximate on a smaller variety
inside $b=0$.
\item In a real embedding each squared residual of a polynomial
section is bounded on all real parameter space. This forces a
polynomial identity expressing $bx_1$ as a constant plus a scalar
multiple of a sum of squares. Consequently $b=0$.
\item In the absence of real places the six-square form has a
global isotropic line. Translation along it corrects a polynomial
error exactly. A second orthogonal transformation allows several
values to vary together.
\end{itemize}

\subsection{When a section exists is itself undecidable}

The sign constraint can be made conditional. In a second family
with two base variables $(n,x)$, an integer point above every pair
can be found by a terminating algorithm, but the set of $n$ for
which one can choose the point by integral polynomials in $x$ can
be any c.e.\ set. Indeed the same set of $n$ is obtained if one
allows only affine-linear polynomials. Constant sections exist
simultaneously over $\mathbb Q$, over every $\mathbb Z_p$, and
over every $\mathbb Z[1/p]$. This result, Theorem~\ref{choice:main},
uses the sign equations to rule out a uniform choice on a branch
which always gives a point. A second branch supplies the uniform
choice exactly at the desired indices. The decision result uses
no finite-fold hypothesis.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small},
bx/.style={draw=ink,rounded corners,align=center,inner sep=6pt}]
\node[bx] (test) at (0,0) {Quadratic tests on integers\\with a sign constraint};
\node[bx] (eq) at (0,-1.75) {One smooth quartic\\$u^4+8\sum h^2+8q(v)=1$};
\node[bx] (trace) at (-4.85,-4) {Totally real\\trace forces $b=1$\\at integral points};
\node[bx] (mix) at (0,-4) {Mixed signature\\section images fill\\the divisor $b=0$ densely};
\node[bx] (imag) at (4.85,-4) {Totally imaginary\\nonthin simultaneous\\values and jets};
\draw[->,ink] (test)--(eq);
\draw[->,sea] (eq.south)--++(0,-.35)-|(trace.north);
\draw[->,sea] (eq)--(mix);
\draw[->,sea] (eq.south)--++(0,-.35)-|(imag.north);
\end{tikzpicture}
\caption{A real embedding forces $b=0$ on sections. In the first
case this contradicts the integral point condition. In the middle
case the divisor is proper in every fiber.}
\end{figure}

\section{Earlier results and the scope of the argument}\label{context}

\subsection{Smooth equations and Diophantine representation}

The existence theorem for the initial polynomial system is the
Davis--Putnam--Robinson--Matiyasevich theorem
\cite{FFDPR,FFMRDP,FFJones}. We recall the domain conversion since
the distinction between the natural numbers and signed integers
will recur. For $E\subseteq\mathbb Z^a$ take its inverse image
under $(p_i,n_i)\mapsto(p_i-n_i)$ on $\mathbb N^{2a}$.
This inverse image is c.e. Apply the theorem over $\mathbb N$,
represent each nonnegative variable by a sum of four integer
squares, and impose $y_i=p_i-n_i$. This gives ordinary integer
equations. For mere existence any signed representatives work.
If one wants finite sets of witnesses the same procedure can
already fail at $y_i=0$, where $p_i=n_i$ leaves infinitely many
choices. We impose additional conditions in Section~\ref{fin:start}.

Representing a system by quadrics at the expense of extra variables
and combining their squares over $\mathbb Z$ are standard ways to
obtain degree four. The sum of squares alone is a poor smooth
model: its gradient vanishes wherever all the original residuals
vanish. A direct precedent for smoothing while retaining an
integral decision problem is Poonen \cite[Lemma~4.1]{APPO}.
Given $f$, he adds a variable $y$ and uses
$c(y^2-y)+f^2$ with a suitable positive integer $c$ to obtain
a smooth geometrically integral affine hypersurface over
$\mathbb Q$. His work also treats smooth projective closure
after changing the embedding. The idea of a summand which is
nonnegative on integers and behaves differently over a field is
central to both constructions.

In \eqref{intro:eq} the factor $1+2t$ and the denominator eight
are chosen together. They turn the equation of a nonzero weighted
level into a polynomial whose derivative at two is a unit. The
same choice lets the norm of a nonzero algebraic integer force
vanishing of all the tests over totally real rings. The coordinate
$b$ avoids a potential degree increase. Homogenizing a test that
substitutes a free parameter directly could produce terms
$x_i u^2$ in a residual. Instead $b$ has weight two but ordinary
degree one, and $uy_i-x_i b$ still has ordinary degree two. Thus
we control the total degree including the parameter variables
while imposing arithmetic conditions simultaneously in every
fiber. Smoothness here is relative over the entire integral base.
No smoothness of the projective closure in the given coordinates
is claimed.

The question of finite-fold transfer over integer rings occurs
in Ganz \cite[Remark~11.11]{FFGanz}. The extra inputs
\cite{FFsingle,FF404} concern the representation of sets before
the passage to smooth quartics. The distinctions among mere
existence, finite witnesses, and exhaustive recovery of witnesses
on a known positive instance are important even if one takes
both input theorems for granted. They affect different conclusions
in Theorem~\ref{main:finite}.

\subsection{Integral points and the omitted place}

For an affine variety, even complete information about rational
points can leave a substantial integral question. This is particularly
visible on affine quadrics \cite{QMCTX,APSantens}, on affine
Ch\^atelet surfaces \cite{APBerg} and on Markoff surfaces
\cite{APMarkoff}. In these settings the arithmetic of the Brauer
group and the set of places being omitted play essential roles.
One must specify both the variety on which Brauer classes are
taken and the integral model in which the points are sought.

For \eqref{intro:eq} the affine variety above each integral parameter
has constant Brauer group and no nontrivial geometric finite
\'etale covers. The criterion of integral solubility over $\mathbb Z$
can nevertheless be arbitrary. There is no contradiction with
approximation off an arbitrary \emph{single finite} place $p$:
at that place a rational approximant is allowed to have a
denominator. Even for a fixed point in the finite and infinite
local product, the approximants obtained for different $p$ need
not be the same rational point. The assertion about one omitted
place does not yield density in the full adelic space.

The general approximation input for quadrics has a long history.
Colliot-Th\'el\`ene and Xu \cite[Propositions~3.2 and 3.4]{APQuad}
give the affine quadric result and its use for a polynomial
right side in one base variable. Their fibration criterion
\cite[Proposition~3.1]{APQuad} explains the mechanism of our
proof. Colliot-Th\'el\`ene and Harari \cite{APFam} treat families
of homogeneous spaces over the affine line in much greater
generality. In our situation the six squares make the local
surjectivity outside the prescribed places elementary. We give
the argument with all base variables present because fixing only
some of them is needed to pass from arbitrary images to counting
in a single family. To retain approximation after deleting
subsets we use the more recent individual-place theorem
\cite{APCHZ}. The reduction to quadrics with a deleted subset
requires controlling the locus where an entire fiber could be
removed on reduction.

\subsection{Hilbert irreducibility and polynomial evaluation}

Thin sets in the sense of Serre \cite{THSerre} provide a precise
way to ask whether rational points escape finite covers. For
background on the Hilbert property and the geometric fundamental
group see Corvaja and Zannier \cite{APCZ}. The fibration theorem
of Bary-Soroker, Fehm and Petersen \cite{APBFP} explains how the
Hilbert property of base and fibers can imply it for the total
space. Our approximation argument instead starts with a specified
adelic open and excludes lifts by imposing further integral residue
conditions. This approach to Hilbert irreducibility is established
in the literature \cite{THEke,THNS,THMoer,THLuger}. We give details
of both the elimination of possible lifts and the distribution of
the permutations used for it. The additional conditions must be
imposed at primes where the desired coordinates were already
required to be integral.

\subsection{Parametrization and interpolation}

There are two different quantifiers in a polynomial parametrization
problem. Given a set of integral points, one can ask for polynomials
whose values as the parameters vary give all the points of the set.
For the role of the coefficient ring and the distinction between
one parametrization and a finite list see Vaserstein \cite{APVas}
and Frisch and Lettl \cite{APFL}. Here the projection is fixed in
advance. A parametrization by a section must have the prescribed
identity coordinates. Even many independent parametrizations of a
variety need not give such a section. Conversely we allow a family
of sections to omit integral points, and ask how large the family
is after imposing finitely many tests.

For a geometric comparison, the interpolation of jets by
automorphisms on flexible varieties is studied in \cite{APAK}.
Our transformations also use unipotent subgroups. The questions
about coefficients and evaluation are different. A polynomial
family has to act integrally at every prime, and a test can
simultaneously involve conjugate points and infinitesimal
neighborhoods. Even dominance of an evaluation map would allow
its rational image to be thin. We therefore compute a geometric
generic fiber of an explicit parameter map. This calculation is
where it matters that the orthogonal transformation is allowed to
vary with the input.

\section{A smooth quartic model of a polynomial projection}\label{mod:sec}

We first construct the family without any computability hypothesis.
This makes it possible to change the input theorem that supplies a
system of equations without changing the geometry of the family. It
also keeps two different finiteness assertions separate. A fiber
will have large positive dimension over every field. Over the ring
of integers, the set of points of the same fiber can be finite, even
empty.

\subsection{The input and output of the construction}

Let $K$ be a number field and write $R=\mathcal O_K$. The base
coordinates are $x=(x_1,\ldots,x_a)$, with $a\ge1$. We use $y$ for
a second copy of this tuple. The input consists of a finite list
of polynomials
\[
       f_1,\ldots,f_j\ \in R[y_1,\ldots,y_a,w_1,\ldots,w_m],
                        \qquad \deg f_i\le 2.
\]
The letter $w$ denotes the whole tuple of $m$ auxiliary coordinates.
The list or the auxiliary tuple can be empty. For an $R$-algebra
$B$ and $\xi\in B^a$ put
\[
       W_\xi(B)=\{\omega\in B^m:f_i(\xi,\omega)=0
                                      \text{ for every }i\}.
\]
In particular $W_\xi(B)$ counts full tuples. A projection that
forgets some of $w$ can have finite fibers over the input even
when the full set above an input is infinite. In this section all
finiteness tests on witnesses refer to the full tuple.

\begin{theorem}[Quartic model]\label{mod:construction}
From these data one obtains an affine hypersurface
\[
             X\ \subset\ \mathbb A_R^a\times\mathbb A_R^{a+m+8}
\]
of total degree at most four in all the coordinates, with projection
$\pi:X\to\mathbb A_R^a$. The following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The map $\pi$ is smooth and surjective, of relative dimension
$N=a+m+7$. Its geometric fibers are integral and factorial, with
no nonconstant units. In residue characteristic two the family
itself becomes relative affine $N$-space.
\item If $L/K$ is a totally real extension and
$\xi\in\mathcal O_L^a$, then
\[
                 X_\xi(\mathcal O_L)
                    \simeq \{1,-1\}\times W_\xi(\mathcal O_L)
\]
as sets. In particular if $K$ is totally real the integral image
over $R$ is the projection of the input system.
\item For every number field extension $L/K$ and
$\xi\in\mathcal O_L^a$, the fiber has a point over $L$ and over
each completed local ring at a finite place of $L$. Its $L$-variety
has Picard group zero and Brauer group $\operatorname{Br} L$ via
pullback. The integral model has Picard and Brauer groups given
by pullback from $\mathcal O_L$.
\item The smoothness, geometric integrality, factoriality and
unit assertions also hold for the family obtained by fixing only
some parameters, treating the remaining parameters as additional
fiber coordinates. For fixed integral values of the chosen parameters
the assertions of \textup{(iii)} hold with the remaining parameters
free.
\end{enumerate}
\end{theorem}

We use $X_\xi$ for the fiber over the specified base point with
its ground ring understood. In part (iii) the field in
$\operatorname{Br} L$ is the ground field \emph{after} the
parameters have been fixed. For a variety over the generic point
of the full parameter space the corresponding field would be
$K(x_1,\ldots,x_a)$. The theorem concerns the affine models. No
claim about a chosen projective closure is intended.

\begin{lemma}[Quadratic presentation]\label{mod:gates}
Any finite system of polynomial equations over a commutative ring
admits a presentation with equations of total degree at most two,
preserving the input coordinates and preserving the sets of full
witnesses bijectively over all test algebras.
\end{lemma}
\begin{proof}
Choose an expression for each polynomial using constants, the
variables, sums and products. Subtraction can be included among
the linear operations. In an order in which the operands precede
the operation, adjoin one variable for each intermediate value.
For a product of values represented by $A,B$, impose $C-AB=0$
on its new value $C$. For a sum use $C-A-B=0$. Impose vanishing
of each output. Starting at the leaves of each expression shows
inductively that the new values are forced over any algebra, and
evaluation supplies them whenever the original system vanishes.
The inverse to this extension of tuples is projection to the old
coordinates, and both operations commute with every change of
algebra. Equivalently, the successive quotients by equations
$C-g=0$, with $C$ new, each simply give back the preceding ring.
\end{proof}

Thus total degree four in Theorem~\ref{mod:construction} costs
additional variables. The construction gives no bound on the
number of variables independent of the chosen presentation.
An application where the presentation is fixed and only the
input changes does have fixed ambient dimension. The bijection
in Lemma~\ref{mod:gates} is stronger than preservation of
existence. In particular no new choice of a factorization, ordering
of roots or denominator is made. This will matter when the
input representation has finitely many witnesses.

\subsection{The sign test}

Over $\mathbb Z$ we shall make one change of presentation that
adds a finite amount of choice at each input. It is independent
of the auxiliary variables already present. The point of this
change is to distinguish the existence of points above parameters
from the existence of a polynomial choice of points as the
parameters vary.

\begin{lemma}[Additional sign test]\label{mod:sign}
Adjoin to the input system the six variables $s,D,d_1,d_2,d_3,d_4$
and the three quadratic equations
\begin{equation}\label{mod:signlist}
      s(1-s)=0,\qquad D-\sum_{i=1}^4d_i^2=0,\qquad
                             y_1-(1-2s)D=0 .
\end{equation}
Over $\mathbb Z$ this preserves the projected set. For each
witness above $\xi\in\mathbb Z^a$, the number of possible
extensions is
\[
          \nu(\xi_1)=
          \begin{cases}
            r_4(|\xi_1|),&\xi_1\ne0,\\
            2,&\xi_1=0 ,
          \end{cases}
\]
where $r_4(n)=\#\{d\in\mathbb Z^4:\sum_i d_i^2=n\}$.
\end{lemma}
\begin{proof}
For a positive first parameter $s=0$ is necessary and $D=\xi_1$.
For a negative one $s=1$ is necessary and $D=-\xi_1$.
Lagrange's four-square theorem \cite{QMHW} supplies at least one
quadruple for either choice. All coordinates have absolute value
at most $\sqrt{|\xi_1|}$. At zero both values of $s$ are allowed
and the quadruple is zero. These choices are independent of the
previous equations.
\end{proof}

In applying the quartic construction to this augmented list, the
new variables count among $w$, and $m$ includes all six. We
call this the signed presentation. The choice of retaining the
three equations exactly in the form \eqref{mod:signlist} matters
for their later use at a real embedding. Changing a system without
changing its zero set need not preserve the behavior of its
polynomials on a nonzero level set.

For instance, over a totally real ring the first two equations
force $s$ to be either zero or one and $D$ to be nonnegative at
\emph{every} real embedding. An element with two conjugates of
opposite signs therefore fails the sign test. One must not append
this test indiscriminately when the aim is to prescribe an
arbitrary integral image in a totally real ring distinct from
$\mathbb Z$. For that application use the initial presentation
without the extra test. For the signature question the prescribed
image is over $\mathbb Z$ and the test is appropriate.

\subsection{Building the equation}

Introduce $t,b,v_1,\ldots,v_6$ in addition to $y,w$, and put
\[
                u=1+2t,\qquad q(v)=\sum_{\ell=1}^6 v_\ell^2 .
\]
Here $u$ is an abbreviation, not an independent coordinate in
the integral model. For each $f_i=f_{i,2}+f_{i,1}+f_{i,0}$ written
in homogeneous parts in $y,w$, set
\[
             F_i(u,y,w)=f_{i,2}(y,w)+u f_{i,1}(y,w)+u^2 f_{i,0}.
\]
The notation $u^2 f_i(y/u,w/u)$ will always mean this polynomial,
even at $u=0$. Use the list, with multiplicities,
\begin{equation}\label{mod:list}
            H=\big(F_i(u,y,w)\big)_{1\le i\le j}
                   \ \sqcup\ (b-u^2)\
                   \sqcup\ \big(uy_i-x_i b\big)_{1\le i\le a}.
\end{equation}
Every entry has total degree at most two, including the parameters
in this count. The intermediate coordinate $b$ avoids terms of
the form $x_i u^2$ inside the squares. We take as equation for $X$
\begin{equation}\label{mod:model}
       q(v)=c(x,t,y,w,b),\qquad
       c(x,t,y,w,b)=\frac{1-u^4}{8}-\sum_{h\in H}h^2 .
\end{equation}
Division by eight abbreviates the following identity in
$\mathbb Z[t]$:
\begin{equation}\label{mod:poly}
         P(t)=\frac{(1+2t)^4-1}{8}
                       =t+3t^2+4t^3+2t^4.
\end{equation}
In particular the defining polynomial over $R$ is
$P(t)+\sum_{h\in H}h^2+q(v)$. Multiplying it by eight over $R$
would change the model at every dyadic place.

For the signed presentation the entries coming from
\eqref{mod:signlist} are precisely
\begin{equation}\label{mod:signhom}
                 s(u-s),\qquad uD-\sum_{i=1}^4 d_i^2,\qquad
                                uy_1-(u-2s)D .
\end{equation}
These, together with $b-u^2$ and $uy_1-x_1 b$, will later put a
restriction on polynomial sections in the presence of even one
real embedding.

The two roles of $t$ can be seen in the expansion of $P$.
It restores the entire input system on integral points by means
of a fourth-power norm bound. At the prime two its linear term
prevents singularities. Over a field of characteristic different
from two we can use $u$ itself as a coordinate, and $u=0$
becomes an allowed value. It will yield a rational section
irrespective of the input system.

\begin{example}[An empty projected set]\label{mod:empty}
Take $a=1$, no auxiliary variable in the input, and the single
equation $f_1=1$. Then $F_1=u^2$, and the new equation is
\[
           P(t)+u^4+(b-u^2)^2+(uy-xb)^2+q(v)=0 .
\]
For $t\in\mathbb Z$
one has $P(t)\ge0$ and $u^4\ge1$, so every integer fiber lacks
an integer point. For $t=-1/2$ one can instead take $b=y=0$,
$v_1=v_2=1/4$ and the remaining $v_i$ zero. These coordinates
do not depend on $x$. This example requires neither undecidability
nor nontrivial witness sets. It highlights how a denominator at
two defeats the integral constraint. Approximation will eventually
allow one arbitrary finite place in place of the dyadic set.
\end{example}

\subsection{The integral trace calculation}

\begin{lemma}\label{mod:trace}
Let $L/K$ be totally real, meaning that $L$ itself is totally
real, and take $\xi\in\mathcal O_L^a$. For either choice of input
list the map
\[
  (\epsilon,\omega)\longmapsto
   \left(t=\frac{\epsilon-1}{2},\ y=\epsilon\xi,\
       w=\epsilon\omega,\ b=1,\ v=0\right)
\]
is a bijection from $\{1,-1\}\times W_\xi(\mathcal O_L)$ to
$X_\xi(\mathcal O_L)$, with $W_\xi$ computed for that list.
\end{lemma}
\begin{proof}
The two possible values of $t$ displayed here are $0,-1$. At
these values $u=\epsilon$ and $P(t)=0$. The listed points satisfy
$b=u^2$ and $uy_i=\xi_i b$, and the remaining equations hold
by homogeneity.

Conversely, for an integral point one has $u\ne0$, since otherwise
$-1/2$ would be an algebraic integer. Let $e=[L:\mathbb Q]$.
Every embedding $\sigma:L\to\mathbb R$ sends $u^4$ to a strictly
positive real number. The arithmetic-geometric mean inequality gives
\[
 \frac1e\operatorname{Tr}_{L/\mathbb Q}(u^4)
     \ \ge\ \left|\operatorname{Norm}_{L/\mathbb Q}(u)\right|^{4/e}
     \ \ge\ 1,
\]
where the last inequality uses the nonzero integer norm. Taking
the trace of the equation gives
\[
 0=\frac{\operatorname{Tr}_{L/\mathbb Q}(u^4)-e}{8}
              +\sum_\sigma\left(\sum_{h\in H}\sigma(h)^2
                                    +\sum_\ell\sigma(v_\ell)^2\right).
\]
Both summands are nonnegative. Equality forces all $h$ and $v_\ell$
to vanish, and each $\sigma(u)^4$ to equal one. In a real embedding
this implies $u=1$ or $u=-1$ in the field itself. There is no
independent choice of sign for different embeddings. We obtain
$b=1$, $y=u\xi$, and $\omega=w/u$ is integral and satisfies
the original list. This recovers exactly the displayed map.
\end{proof}

There is also a direct way to see the equality case. At each real
embedding the equation itself bounds $|\sigma(u)|$ by one. The
nonzero integral norm then forces equality simultaneously. This
argument also shows why a single complex place can invalidate the
reasoning, since the conjugates there need not satisfy the bound.

\begin{corollary}\label{mod:cardinality}
Suppose the initial system over $\mathbb Z$ has exactly $M(\xi)$
witnesses at $\xi$, with $M(\xi)$ finite. The unsigned quartic has
$2M(\xi)$ integral points there. The signed quartic has
$2\nu(\xi_1)M(\xi)$ integral points. In particular zero, finiteness
and infinitude of the witness set are all preserved, also when
the input allows infinite witness sets.
\end{corollary}
\begin{proof}
Lemma~\ref{mod:gates} does not change the number of witnesses.
Lemma~\ref{mod:sign} multiplies it by a positive finite number
depending on the first input alone. Finally Lemma~\ref{mod:trace}
doubles the number, as the two possible values of $t$ are distinct.
The bijections and the finite positive factor apply to the
infinitude assertion as well.
\end{proof}

In particular, for a computably enumerable subset of $\mathbb Z^a$
one may start with an ordinary Diophantine representation
\cite{FFMRDP}. No control on $M(\xi)$ is needed to prescribe the
image or to add the sign test. To obtain finite witness sets, an
additional input such as \cite{FF404} is used at the initial
representation step. A comparison of two polynomials solely by
their zero sets after projection would lose this distinction.

\section{Geometry and local points of the quartic}\label{mod:geometry}

\subsection{Free parameters and smoothness}

We prove the geometric assertions once for all partial substitutions.
Let $J\subseteq\{1,\ldots,a\}$ index the coordinates left free.
After a ground-ring extension, specialize the other $x_i$ to chosen
scalars. Denote the resulting space, considered over the ground
ring rather than over the remaining parameter space, by $Y$.
Let $j_0=|J|$ and put
\[
       n=N+j_0=a+m+7+j_0,\qquad r=n-5=a+m+2+j_0 .
\]
Here $r$ counts the coordinates $(x_J,t,y,w,b)$, which will be
called the base coordinates of the quadric equation in $v$.
This second use of a base concerns the six-square equation inside
a fixed $Y$. The original parameters of $\pi$ remain the $x_i$.
In particular when $J$ is empty, $Y$ is one parameter fiber.

\begin{proposition}\label{mod:smooth}
The map $\pi$ is smooth of relative dimension $N$, with nonempty
geometric fibers. In characteristic two the reduction of $\pi$
is isomorphic over the parameter space to the projection from
a product with affine $N$-space. Each $Y$ is smooth of relative
dimension $n$ over its ground ring.
\end{proposition}
\begin{proof}
In characteristic two $u=1$ and the entries of $H$ do not involve
$t$. The equation is
\[
 t+t^2+v_1^2+\sum_{\ell=2}^6v_\ell^2
                          +\sum_{h\in H}h(1,y,w,b,x)^2=0.
\]
Writing $v'_1=v_1+t$ makes this linear and monic in $t$, so it
eliminates that variable. The other coordinates, including $v'_1$,
are free. This proves the claimed isomorphism, including over any
base algebra of characteristic two. For the Jacobian criterion
one may also differentiate the original integral polynomial in
$t$. Modulo two its derivative equals one.

After inverting two, the substitution $t\mapsto u$ is an affine
change of coordinate. Write
\[
          G=u^4+8\sum_{h\in H}h^2+8q(v).
\]
Assign weight one to $u,y,w$, weight two to $b,v$, and weight
zero to $x$. All terms of $G$ have weight four and the equation
is $G=1$. Euler's identity gives
\[
            \sum_z \operatorname{wt}(z)z\frac{\partial G}{\partial z}
                =4G=4
\]
on $X$, the sum ranging over the fiber coordinates. At every
geometric point in this region some relative partial derivative
is nonzero. There is a point with $u=y=w=b=0$,
$v_1=v_2=1/4$, $v_3=\cdots=v_6=0$, for every parameter.
Indeed at these coordinates all $h$ vanish and $8q(v)=1$.

At every point of the integral model a partial derivative in the
fiber coordinates is therefore a unit in the local ring. The
relative hypersurface Jacobian criterion proves smoothness and
the relative dimension, without first assuming flatness. The
statements for $Y$ follow by base change to the partially
specialized parameter space and composition with the smooth
projection of that affine space onto the ground ring.
\end{proof}

The chosen point in the second half of this proof gives a section
over $R[1/2]$ that is constant in the parameters. In characteristic
zero the same point works for $Y$ after free parameters have been
given any values. In residue characteristic two the affine-space
description provides sections by a different formula. Smoothness
by itself does not lift one such formula to a global polynomial
section over a ring of integers.

\subsection{Three hyperbolic pairs}

Let $k$ be algebraically closed of characteristic different from
two. Choose $\iota\in k$ with $\iota^2=-1$. The two independent
linear forms $v_1+\iota v_2$ and $v_1-\iota v_2$ have product
$v_1^2+v_2^2$. Apply the same change to the other pairs, writing
the new coordinates as $A,B,C,D',E,F$. The prime on $D'$ distinguishes
this coordinate from the sign-test variable $D$. With $z$ the
tuple of $r$ base coordinates, we obtain
\begin{equation}\label{mod:split}
            A B+C D'+E F=c(z).
\end{equation}
In $c(z)$ one may use either $t$ or $u$ for the corresponding
coordinate. We will use only the fact that $c$ belongs to $k[z]$.

\begin{lemma}[The split ring]\label{mod:splitring}
For any polynomial $c(z)$ over $k$ the ring
\[
       B_c=k[z,A,B,C,D',E,F]/(A B+C D'+E F-c(z))
\]
is a unique factorization domain, $A$ generates a nonzero prime
ideal, and $B_c^\times=k^\times$.
\end{lemma}
\begin{proof}
The defining polynomial is primitive of degree one in $B$ over
the polynomial ring in all other variables. Indeed $A$ does not
divide $C D'+E F-c(z)$. Irreducibility over the fraction field,
followed by Gauss's lemma, proves irreducibility and hence primality.
On setting $A=0$ the remaining equation is still primitive and
linear, now in $D'$, as $C$ does not divide $E F-c(z)$. This
shows that the image of $A$ is prime in $B_c$. It is nonzero,
for example by its image in the localization
\begin{equation}\label{mod:laurent}
               B_c[1/A]\simeq k[z,A,A^{-1},C,D',E,F],
\end{equation}
where $B$ has been eliminated. The latter ring is factorial.
Nagata's criterion \cite{QMNagata} applied to the prime element
$A$ proves factoriality of $B_c$. Every unit restricts to an element
$\lambda A^e$ in the Laurent ring, where $\lambda\in k^\times$
and $e\in\mathbb Z$. For $e>0$ this element cannot be a unit in
$B_c$ and for $e<0$ its inverse cannot be a unit. Injectivity of
localization now gives the units assertion.
\end{proof}

\begin{corollary}\label{mod:geom}
All geometric fibers in Proposition~\ref{mod:smooth} are integral
and factorial with only constant units and trivial Picard group.
They contain an open affine space in characteristic two, and in
other characteristics a dense open isomorphic to
$\mathbb G_m\times\mathbb A^{n-1}$ for $Y$ of dimension $n$.
\end{corollary}
\begin{proof}
Use the affine-space description in characteristic two and
Lemma~\ref{mod:splitring} and \eqref{mod:laurent} otherwise.
For a normal affine integral scheme the Picard group injects
into the divisor class group, which vanishes for a factorial
coordinate ring.
\end{proof}

What matters about the number of pairs in \eqref{mod:split} is
particularly visible on the divisor $A=0$. In the displayed
argument one pair was used for elimination and two remain. If
one had used only two pairs in total and $c$ vanished identically,
the corresponding divisor would instead be given by a product of
two linear forms. Taking three pairs makes the factoriality
argument insensitive to any specialization of $c$, even before
one uses smoothness. The six variables will serve a second purpose
in the study of approximation, where the dimension of an
orthogonal complement matters.

\subsection{Integral and local points independently of witnesses}

For a number field $L$, write $\mathcal O_{L,\mathfrak p}^{\wedge}$
for the completed local ring at a finite prime $\mathfrak p$.
The following proof chooses a point where lifting uses a coordinate
that is free over this ring. In particular the original parameter
$\xi$ is held fixed throughout the lift.

\begin{proposition}\label{mod:local}
Let $L/K$ be any number field extension. For every
$\xi\in\mathcal O_L^a$ the model \eqref{mod:model} has a point of
$X_\xi(L)$ and a point of
$X_\xi(\mathcal O_{L,\mathfrak p}^{\wedge})$ for each finite
$\mathfrak p$. The latter assertion also holds for every
$\xi\in(\mathcal O_{L,\mathfrak p}^{\wedge})^a$. At a prime of
odd residue characteristic one can prescribe arbitrary integral
values of $t,y,w,b$ with this conclusion. At a dyadic prime one
can prescribe arbitrary integral $y,w,b$.
\end{proposition}
\begin{proof}
For the field point use the constant section over $R[1/2]$
in Proposition~\ref{mod:smooth}. It also gives points at all
archimedean completions.

Let $\kappa$ be a finite residue field of odd cardinality $Q$.
There are $(Q+1)/2$ squares in $\kappa$, including zero.
For every $\alpha\in\kappa$ the set of squares and its image
under $z\mapsto\alpha-z$ intersect, so $\alpha$ is a sum of two
squares. After fixing $t,y,w,b$ as stated, take $v_3=1$ and
$v_4=v_5=v_6=0$ modulo $\mathfrak p$. Now use $v_1,v_2$ to
represent the reduction of $c-1$ as a sum of two squares.
The derivative with respect to $v_3$ is a unit. Lift the other
coordinates arbitrarily within their residue classes and solve
for $v_3$ by Hensel's lemma.

In residue characteristic two fix the required $y,w,b$ and
choose any residue value of $t$, for instance zero. Perfection
of the finite field lets one solve the residual equation by a
single square. When the desired square is zero one may use
two copies of one instead, so the vector of residues of $v$
can always be made nonzero. Lift the vector integrally.
The derivative in $t$ is one modulo $\mathfrak p$ by
\eqref{mod:poly} and the factors two in the derivatives of
the squares. Hensel's lemma now solves for $t$. There is no
restriction on the ramification index of $\mathfrak p$ over two.
\end{proof}

In the dyadic case the proof guarantees a nonzero coordinate of
$v$ if desired. Its derivative $2v_\ell$ is nonzero in the
local \emph{field}, though it is not a unit in the local ring.
This difference allows perturbations of base values in sufficiently
small local neighborhoods after the original lift. It would be
incorrect to divide by $2v_\ell$ when using the residual Jacobian
at a dyadic prime.

\begin{corollary}\label{mod:congruences}
For any ideal $0\ne\mathfrak a\subsetneq\mathcal O_L$ and any
parameter over $\mathcal O_L/\mathfrak a$ there is a point above
that parameter. More generally a tuple of prescribed parameters
in the product of all completed local rings has a lift to a tuple
of points in that same product. For the integral points over the
original ground ring the image can be empty.
\end{corollary}
\begin{proof}
Lift the parameters separately at each prime of $\mathfrak a$,
apply Proposition~\ref{mod:local}, and reduce modulo the required
powers before applying the Chinese remainder theorem. The product
assertion follows by making the local choices independently.
Example~\ref{mod:empty} gives the last assertion over $\mathbb Z$.
\end{proof}

\subsection{Uniform local counts}

There is a quantitative version of local existence. The estimates
below apply also after holding any subset of parameters fixed.
They show that loss of local density does not account for a
prescribed failure of integral existence. They also give a
convergent product over all finite primes even for an empty
integral fiber.

Let $\kappa$ be a finite field of cardinality $Q$ and take
$Y$ as above, defined over $\kappa$. When $Q$ is odd let
$\chi$ denote the quadratic character of $\kappa^\times$,
extended by $\chi(0)=0$. Write
\[
          Z_c(\kappa)=\#\{z\in\kappa^r:c(z)=0\}.
\]
We recall the elementary six-variable quadratic count, a
special case of the general formulas in \cite[Chapter~6]{QMLN}.
The sign of the secondary term differs according as $-1$ is a
square or a nonsquare in $\kappa$.

\begin{lemma}\label{mod:sixcount}
If $Q$ is odd, then for $\beta\in\kappa$ one has
\[
   \#\{v\in\kappa^6:q(v)=\beta\}
          =Q^5+\chi(-1)Q^2\big(Q\,\mathbf 1_{\beta=0}-1\big).
\]
\end{lemma}
\begin{proof}
Choose a nontrivial complex additive character $\psi$ of $\kappa$.
Let $\mathcal G=\sum_{t\in\kappa}\chi(t)\psi(t)$. For nonzero
$\alpha$ the number of square roots of $t$ equals $1+\chi(t)$,
so
\[
      \sum_{v\in\kappa}\psi(\alpha v^2)
                          =\chi(\alpha)\mathcal G.
\]
We have $\overline{\mathcal G}=\chi(-1)\mathcal G$ by negating
$t$. To compute the squared modulus in the double sum, write
the first variable as $z$ times the second nonzero variable $t$.
This gives
\[
 |\mathcal G|^2
      =\sum_{z\in\kappa}\chi(z)\sum_{t\in\kappa^\times}
                                             \psi((z-1)t)=Q,
\]
because the inner sum is $Q-1$ at $z=1$ and $-1$ elsewhere.
It follows that $\mathcal G^2=\chi(-1)Q$. Orthogonality now
expresses the desired count as
\[
       \frac1Q\sum_{\alpha\in\kappa}\psi(-\alpha\beta)
             \left(\sum_{v\in\kappa}\psi(\alpha v^2)\right)^6 .
\]
The zero term gives $Q^5$. The sixth power in every other term
is $\chi(-1)Q^3$, giving the result upon summation.
\end{proof}

\begin{proposition}[Finite-field count]\label{mod:pointcount}
For the dimension $n=r+5$ of $Y$, one has
\begin{equation}\label{mod:count}
 \#Y(\kappa)=
 \begin{cases}
      Q^n,& Q\text{ even},\\
      Q^n+\chi(-1)Q^2\big(QZ_c(\kappa)-Q^r\big),& Q\text{ odd}.
 \end{cases}
\end{equation}
In particular for every odd $Q$,
\begin{equation}\label{mod:density}
          \left|Q^{-n}\#Y(\kappa)-1\right|\le 3Q^{-3}.
\end{equation}
The bound is independent of the number and degrees of the
initial equations before the quadratic presentation.
\end{proposition}
\begin{proof}
The even case follows from Proposition~\ref{mod:smooth}, and the
odd case by summing Lemma~\ref{mod:sixcount} over $z$. In odd
characteristic $c$ is a nonzero polynomial. Indeed $c=1/8$
at $u=y=w=b=0$, regardless of the free parameters. A nonzero
polynomial of degree at most four in $r$ variables has at most
$4Q^{r-1}$ zeros. To recall the argument, write the polynomial
in the last variable with leading coefficient of degree at most
$4-e$ in the other variables if the degree in the last one is $e$.
Outside the zeros of this coefficient there are at most $e$
choices for the last variable. The exceptional choices of the
other variables contribute at most $(4-e)Q^{r-2}Q$ by induction,
starting at the univariate root bound and using the corresponding
bound for every smaller degree. Thus
\[
               -1\le Q^{1-r} Z_c(\kappa)-1\le3 ,
\]
which proves \eqref{mod:density}. The estimate still applies
when the field has fewer than four elements.
\end{proof}

\begin{corollary}[Local density product]\label{mod:product}
Take $Y$ over $\mathcal O_L$ as in
Theorem~\ref{mod:construction}\textup{(iv)}. For every finite prime
$\mathfrak p$ with $\kappa=\mathcal O_L/\mathfrak p$ of cardinality
$Q$ and every $e\ge1$ one has
\[
       \frac{\#Y(\mathcal O_L/\mathfrak p^e)}{Q^{en}}
                =\frac{\#Y(\kappa)}{Q^n}
                =:\sigma_{\mathfrak p}(Y).
\]
The product $\prod_{\mathfrak p}\sigma_{\mathfrak p}(Y)$
converges absolutely and is bounded above and below by positive
constants depending only on $L$. The same bounds hold for
$\#Y(\mathcal O_L/\mathfrak a)/|\mathcal O_L/\mathfrak a|^n$
for all nonzero proper ideals $\mathfrak a$.
\end{corollary}
\begin{proof}
At every solution modulo $\mathfrak p$ a partial derivative in a
fiber coordinate is a unit. Given any lift to level $e$, the
possible changes in the coordinates at the next level form a
vector space over $\kappa$ with $n+1$ coordinates, each in the
one-dimensional space $\mathfrak p^e/\mathfrak p^{e+1}$.
The equation imposes one affine linear condition with nonzero
linear part. Thus precisely $Q^n$ lifts satisfy the equation at
the next level. Induction proves the equality, and the Chinese
remainder theorem gives a finite product for each $\mathfrak a$.

Let $d_L=[L:\mathbb Q]$. The dyadic factors are one. Since
there are at most $d_L$ primes over a rational prime $\ell$,
the estimates of Proposition~\ref{mod:pointcount} give
\[
 \prod_{\ell\ \mathrm{odd\ prime}}(1-3\ell^{-3})^{d_L}
     \ \le\ \prod_{\mathfrak p}\sigma_{\mathfrak p}(Y)\
     \le\ \prod_{\ell\ \mathrm{odd\ prime}}(1+3\ell^{-3})^{d_L}.
\]
These bounds first hold for every finite partial product, with
the infinite products on the outside. The sum of the absolute
values of the deviations from one is bounded by
$3d_L\sum_{\ell\ge3}\ell^{-3}$. Each deviation is at most $1/9$,
so taking logarithms proves absolute convergence and strict
positivity of the lower product.
\end{proof}

The local densities here use the hypersurface model with the
equation in \eqref{mod:model} normalized integrally, including
at two. There is no limiting argument in the dimension or in
the parameter, and the finite levels already give the limiting
local densities. This computation only concerns the finite places.

\subsection{The real hypersurface}

At a real place the form $q$ is positive definite. For a fixed
parameter $\xi$ the set of real points is bounded in some of the
coordinates without any size bound on $\xi$. In fact this
boundedness and local positivity occur together.

\begin{proposition}\label{mod:real}
At every real point of the model,
\[
        |u|\le1,\qquad |v_\ell|,\ |h|\le 1/\sqrt8
                             \quad(h\in H),\qquad
        |b|\le1+1/\sqrt8 .
\]
For every real parameter $\xi$ the real fiber has a smooth open
patch of positive hypersurface measure on which $c>0$. For $\xi$
in a fixed compact set the patch may be taken inside a common
box with a common positive lower bound for the measure, for a
fixed presentation.
\end{proposition}
\begin{proof}
Use $u^4+8\sum h^2+8q(v)=1$ and the entry $b-u^2$. At the
constant point with $t=-1/2$, $y=w=b=0$, $v_1=v_2=1/4$ and
the other $v_i$ zero, one has $c=1/8$. In a neighborhood of
all coordinates except $v_1$ use the chart
\[
               v_1=\left(c-\sum_{\ell=2}^6 v_\ell^2\right)^{1/2}.
\]
At the center the radicand is $1/16$, independently of $\xi$.
By continuity on a compact parameter set there is a common open
box for the free coordinates on which the radicand stays
between $1/32$ and $3/32$. The graph has Euclidean hypersurface
measure at least the volume of that box. If one uses instead the
measure obtained by dividing the coordinate volume in this chart
by $|2v_1|$, the same bounds give a uniform positive lower
estimate as well.
\end{proof}

Taking the example of an empty projected set, one thus has
positive finite local densities with a positive product and
a real patch at every integral parameter. A prediction of
global solubility from these facts alone would fail. In
particular the product calculation is not a circle-method
asymptotic for the number of integral points in growing boxes.
The bounded coordinates in Proposition~\ref{mod:real} indicate
one reason that simply adding variables with positive squares
does not give such an asymptotic.

\section{Divisors, Brauer classes and finite covers}\label{mod:invariants}

We fix the partially specialized model $Y$ over $\mathcal O_L$
as in Theorem~\ref{mod:construction}. In this section put
$V=Y_L$ and $\bar V=V_{\overline L}$. The notation
$\operatorname{Br}$ denotes the cohomological Brauer group,
the torsion in \'etale $H^2$ with coefficients in $\mathbb G_m$.
We use the standard results on the Brauer group of regular schemes,
homotopy invariance in characteristic zero, and the
Hochschild--Serre spectral sequence as in \cite{QMCTS}.
The distinction between the open variety and the integral model
will be maintained throughout.

\subsection{The generic fiber over the ring of integers}

\begin{proposition}\label{mod:brauer}
For every $V$ as above the pullbacks of constants induce
\[
 \begin{split}
    \mathcal O(V)^\times&=L^\times,\qquad
                         \operatorname{Pic}(V)=0,\\
    \operatorname{Br} L&\ \xrightarrow{\;\sim\;}\ \operatorname{Br} V,
                 \qquad \operatorname{Br}\bar V=0 .
 \end{split}
\]
The same assertions hold over any characteristic-zero ground field
in place of $L$, with parameters in that field and $\bar V$ taken
over its algebraic closure.
\end{proposition}
\begin{proof}
Over the algebraic closure use Corollary~\ref{mod:geom}. The
units are constants and the Picard group vanishes. For the Brauer
group, restriction from the smooth integral $\bar V$ to the open
set $A\ne0$ of \eqref{mod:split} is injective. Indeed restriction
to the function field is injective for a regular integral scheme
and factors through that open set. By \eqref{mod:laurent},
homotopy invariance identifies the Brauer group of the open set
with that of $\mathbb G_m$ over the algebraic closure. The latter
injects into the Brauer group of the rational function field in
one variable, which vanishes by Tsen's theorem. The same argument
with an affine open of greater torus rank would not follow
merely from rationality.

The units over $L$ are constants by descent. To spell out the
remaining descent, use the spectral sequence
\[
 H^p\big(L,H^q_{\mathrm{\acute et}}(\bar V,\mathbb G_m)\big)
          \ \Longrightarrow\ H^{p+q}_{\mathrm{\acute et}}(V,\mathbb G_m).
\]
The row $q=0$ comes from $\overline L^\times$ and the row $q=1$
vanishes. In total degree one, Hilbert's theorem 90 thus gives
$\operatorname{Pic} V=0$. In degree two the kernel of restriction
to the geometric fiber comes from $H^2(L,\overline L^\times)$:
the other possible term of positive filtration is from the
zero row $q=1$, and the incoming transgression from geometric
line bundles is zero. Every Brauer class restricts to zero by
the geometric assertion. This proves surjectivity, and evaluating
at the rational point in Proposition~\ref{mod:smooth} gives a
left inverse to pullback. Nothing in this calculation requires
$L$ to be a number field.
\end{proof}

One consequence of this argument is that $V$ itself has factorial
coordinate ring. It is smooth and integral, so its Weil divisor
class group equals its Picard group. The descent from the
algebraic closure used above is important here. Factoriality of
a coordinate ring over one field by itself gives no information
about possible new divisors over a field extension.

\begin{corollary}\label{mod:BM}
On the adelic points of $V$ over a number field $L$ the
Brauer--Manin pairing with every element of $\operatorname{Br} V$
is zero. In particular the adelic subset given by integrality
at all finite places is nonempty and is unchanged by imposing
Brauer--Manin orthogonality.
\end{corollary}
\begin{proof}
Every class is pulled back from $L$, and its local evaluation
at any point is the restriction of that same class. The sum
of local invariants is zero by global reciprocity. The set of
local points with the stated integrality is nonempty by
Proposition~\ref{mod:local}, after specializing free parameters
to zero if needed.
\end{proof}

Over $\mathbb Z$ we may in particular take a parameter outside
any chosen projected set. The resulting variety has a rational
point and no integral point, and the failure cannot be explained
by the Brauer--Manin pairing of the affine variety. On the other
hand, the quadrics that will be used to find points after omitting
a place are homogeneous spaces. The arithmetic of those auxiliary
varieties is a different issue from applying a sufficiency theorem
for homogeneous spaces directly to $V$. For the former theory see
for example \cite{QMCTX}.

\subsection{Arithmetic divisor and Brauer groups}

We can carry the calculation through the finite primes. Two
features of the model enter at this stage. Each special fiber is
integral and reduced, and points exist over every completed local
ring. A rational section of the integral model over the whole
integer ring is unnecessary.

\begin{theorem}\label{mod:arithmetic}
Let $S$ be any finite set of finite places of $L$ and
$B=\mathcal O_{L,S}$ the ring of elements integral outside $S$.
Write $Y_B=Y\times_{\mathcal O_L} B$. The following morphisms
induced by the structure map are isomorphisms:
\[
       B^\times\longrightarrow\mathcal O(Y_B)^\times,\qquad
       \operatorname{Pic} B\longrightarrow\operatorname{Pic}Y_B,
          \qquad
       \operatorname{Br} B\longrightarrow\operatorname{Br}Y_B .
\]
\end{theorem}
\begin{proof}
First $Y_B$ is regular by smoothness over a regular base. It
is integral since it is affine and flat over $B$ with integral
generic fiber: the coordinate ring embeds into its localization
at $B\setminus\{0\}$, a domain. Weil divisor classes and line
bundles agree on this regular scheme. Any divisor restricts to
a principal divisor on $V$ by Proposition~\ref{mod:brauer}.
Subtract the divisor on $Y_B$ of the same rational function.
The result is a vertical divisor. Such a divisor is an integral
combination of whole fibers over finite primes outside $S$.
Indeed by Corollary~\ref{mod:geom} there is only one component
over each prime, and it is a prime divisor since its local
equation is a uniformizer on the base. Its multiplicity in the
pullback of the prime is one by reducedness of the special fiber.
This proves surjectivity on Picard groups.

If a vertical divisor is principal, the defining rational function
has neither zeros nor poles in codimension one on the normal
scheme $V$. It is therefore a unit on $V$, hence an element of
$L^\times$. The vertical divisor is exactly the pullback of the
divisor of that element on $\operatorname{Spec} B$. Pullback on
the free groups of vertical divisors is injective by the description
just given. This proves injectivity on Picard groups. It also
proves the assertion on units, since the elements of $L^\times$
with valuation zero at all primes outside $S$ are exactly $B^\times$.

For the Brauer assertion use the unramified description for a
Dedekind ring with finite residue fields
\cite{QMCTS,QMMilne}. In the present notation it gives exactness
at the first two terms of
\begin{equation}\label{mod:dedekind}
       0\longrightarrow\operatorname{Br} B
         \longrightarrow\operatorname{Br} L
         \xrightarrow{(\operatorname{inv}_\mathfrak p)}
          \bigoplus_{\mathfrak p\notin S,\ \mathrm{finite}}\mathbb Q/\mathbb Z .
\end{equation}
Here local invariants detect the classes at the finite completions,
and the Brauer group of a completed local ring with finite residue
field is zero. This form of the theorem includes primes over two.
In particular one cannot prove the needed assertion just by using
a residue sequence away from the primes dividing the order of a
Brauer class.

Given $\beta\in\operatorname{Br} Y_B$, its restriction to $V$ is
the pullback of some $\alpha\in\operatorname{Br} L$. For every
finite $\mathfrak p\notin S$ choose a point over the completed
local ring by Proposition~\ref{mod:local}. Evaluating $\beta$ there
and restricting to the completion gives the image of $\alpha$
in $\operatorname{Br} L_{\mathfrak p}$. This image is zero since
the evaluation is defined over the completed local ring. Thus
\eqref{mod:dedekind} gives a lift of $\alpha$ to
$\operatorname{Br} B$. Its pullback agrees with $\beta$ because
restriction to the function field of the regular integral $Y_B$
is injective. Injectivity of pullback from $\operatorname{Br} B$
follows from \eqref{mod:dedekind} and the generic-fiber injection
in Proposition~\ref{mod:brauer}.
\end{proof}

\begin{corollary}\label{mod:ufd}
The coordinate ring of $Y_B$ is factorial precisely when $B$ is
a principal ideal domain. For $L=\mathbb Q$ one has
$\operatorname{Br}Y=0$ over the ordinary integers.
\end{corollary}
\begin{proof}
For each of the two regular affine integral schemes, factoriality
is equivalent to vanishing of its divisor class group, hence of
its Picard group. The Dedekind domain $B$ is factorial precisely
when it is a principal ideal domain. For the last assertion a
Brauer class over $\mathbb Z$ has zero invariant at every finite
place by \eqref{mod:dedekind}. Reciprocity then forces the real
invariant to vanish, so the class is zero by the
Brauer--Hasse--Noether theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mod:construction}]
Equation \eqref{mod:model} uses $a+m+8$ fiber coordinates.
Proposition~\ref{mod:smooth} and Corollary~\ref{mod:geom} give
the relative and geometric statements, including those for free
parameters. Lemma~\ref{mod:trace} gives the integral bijection.
Propositions~\ref{mod:local} and \ref{mod:brauer}, followed by
Theorem~\ref{mod:arithmetic} with $S$ empty, give the point and
cohomology assertions.
\end{proof}

\subsection{Finite \'etale covers also descend}

The simple open chart \eqref{mod:laurent} controls more than
divisor classes. It suffices that the single invertible coordinate
on this chart becomes an unrestricted coordinate along a line in
the variety. We give the argument both over a number field and
over the integral model. For the standard comparison and descent
facts about finite \'etale covers we use \cite{QMSGA}.

\begin{proposition}\label{mod:fundamental}
The geometric generic fiber $\bar V$ has trivial \'etale fundamental
group. Pullback along $V\to\operatorname{Spec} L$ induces an
equivalence on the categories of finite \'etale covers.
\end{proposition}
\begin{proof}
Fix an embedding of $\overline L$ into $\mathbb C$ and consider
the complex variety in the split coordinates \eqref{mod:split}.
A finite \'etale cover restricts on $A\ne0$ to a finite covering
of the complex manifold $\mathbb C^\times\times\mathbb C^{n-1}$.
Its topological fundamental group is generated by the loop in
the first coordinate with all other chart coordinates fixed.
There is a convenient choice of these other coordinates. Fix
$z=z_0$, put
\[
       B=0,\qquad C=1,\qquad D'=c(z_0),\qquad E=F=0,
\]
and let $A$ vary freely. This affine line lies in $V_{\mathbb C}$
and its punctured line carries the indicated generator. Any
covering of the full affine line is topologically trivial, so
the monodromy on the open chart is trivial.

For precision, a connected finite \'etale cover of $\bar V$
is integral by regularity, and remains integral on extension
between algebraically closed fields. Its restriction to the
nonempty open chart therefore has connected complex analytification.
The finite covering just discussed must consequently have degree
one. This proves the geometric assertion. The homotopy exact
sequence of a geometrically connected variety over a field now
identifies the arithmetic \'etale fundamental group with the
absolute Galois group of $L$, proving the equivalence.
\end{proof}

The argument uses the characteristic-zero geometric generic
fiber. For example, the affine space in residue characteristic
two has nontrivial Artin--Schreier covers. Geometric triviality
of covers on that special fiber does not enter the following
extension statement.

\begin{theorem}[Integral finite covers]\label{mod:covers}
With the notation of Theorem~\ref{mod:arithmetic}, pullback gives
an equivalence from finite \'etale covers of $\operatorname{Spec} B$
to finite \'etale covers of $Y_B$.
\end{theorem}
\begin{proof}
Let $Z\to Y_B$ be finite \'etale. By Proposition~\ref{mod:fundamental}
the restriction above $V$ is obtained by base change from a finite
\'etale $L$-algebra $D_0$. For any finite prime
$\mathfrak p\notin S$ choose an integral local point of $Y_B$
and pull back the cover to the completed local ring at
$\mathfrak p$. Its generic algebra is
$D_0\otimes_L L_{\mathfrak p}$ and it is finite \'etale over
the completed local ring. This shows precisely that every
field factor of $D_0$ is unramified at every prime above
$\mathfrak p$. Thus the integral closure $B'$ of $B$ in
$D_0$ is finite \'etale over $B$, by the usual unramified
criterion for number rings.

The base change $Y_B\times_B B'$ is finite \'etale and has
the same generic cover as $Z$. Both schemes are normal,
being \'etale over a regular scheme, and their generic
identification extends uniquely. Indeed on an affine open of
$Y_B$ they both give the integral closure of its coordinate
ring in the same generic product of fields. To see this, any
element integral over the base coordinate ring is integral
over either finite algebra and hence lies in it by normality.
The reverse inclusion holds by finiteness. The identifications
glue by uniqueness.

Finally a morphism of two such covers restricts over $V$ to
a map descending uniquely to the two generic $L$-algebras by
Proposition~\ref{mod:fundamental}. The map on algebras preserves
integral elements and so extends over $B$. Equality of the
resulting morphisms can be tested generically by flatness and
separatedness. This proves full faithfulness as well as essential
surjectivity.
\end{proof}

\begin{corollary}\label{mod:etale}
Suppose the ground ring is $\mathbb Z$. Every finite \'etale cover
of $Y$ is a disjoint union of copies of $Y$. More generally,
over any of the number fields $L$ above, the finite \'etale
descent condition together with Brauer--Manin orthogonality on
$V$ excludes no adelic points, including those integral at all
finite places.
\end{corollary}
\begin{proof}
For $\mathbb Z$ a connected finite \'etale cover of the base
would give a number field of absolute discriminant one, hence
$\mathbb Q$ by Minkowski's discriminant bound \cite{QMNeukirch}.
The assertion follows from Theorem~\ref{mod:covers}.

For the second assertion, let a torsor over $V$ under a finite
\'etale $L$-group be given. The equivalence of
Proposition~\ref{mod:fundamental} descends its underlying finite
cover and its action maps. The torsor identity descends as well,
so the torsor is the pullback of a torsor over $L$. Twisting by
the class of the latter gives a torsor with a section, as can
also be seen by taking the scheme of equivariant isomorphisms
from that pulled-back torsor to the given one. Every adelic
point lifts via the section. For each Brauer class on the twist
its evaluation on this lift is evaluation of the pullback class
on $V$, which is orthogonal by Corollary~\ref{mod:BM}. Thus
the union over twists contains the given adelic point for
each torsor, as claimed.
\end{proof}

Finite \'etale descent here is performed on the variety over
the field and then restricted to local integral conditions.
An arbitrary generically finite map can have a branch divisor,
and the preceding argument does not control such a map. Avoidance
of thin images in approximation problems needs an additional
argument dealing with covers on smaller open sets.

\section{Approximation with one omitted place}\label{app:sec}

Fix a finite extension $L/K$ of the number field used to construct
\eqref{mod:model}. All absolute values below are places of $L$.
A complex place means one conjugate pair of nonreal embeddings.
For a finite place $\mathfrak p$ write $\mathcal O_{\mathfrak p}$
for the integers of the completed field, and put
\[
 \mathcal O_{L,S}=\{z\in L:z\in\mathcal O_{\mathfrak p}
             \text{ for every finite }\mathfrak p\notin S\}.
\]
We will allow a single place in $S$, even if it is archimedean.
In particular, $\mathcal O_{L,\{p\}}=\mathcal O_L$ when $p$ is
complex. The ring defined this way does not require a principal
prime ideal.

\subsection{The varieties to which the proof applies}

For an affine variety $V$ with a fixed integral model $\mathcal V$
let $V(\mathbb A_L^S)$ be its restricted product of local point
spaces away from $S$. At finite places the reference sets are
$\mathcal V(\mathcal O_{\mathfrak p})$. A basic open prescribes
open conditions at finitely many places, including all remaining
archimedean places, and integrality at \emph{every} other place
outside $S$. The definition is unchanged by changing the model
at finitely many places, although a particular basic open may
then have a different description. Strong approximation away from
$S$ means density of the diagonal image of $V(L)$ in this space.

The following version of the argument will be useful. Let $z$
denote an arbitrary tuple of $h\ge1$ affine variables and consider
\begin{equation}\label{app:family}
        \mathcal V:\quad q(v)=c(z),\qquad
        q(v)=v_1^2+\cdots+v_6^2,\qquad
        c\in\mathcal O_L[z],\quad c\ne0 .
\end{equation}
Write $V$ for the generic fiber over $L$. We require $V$ to be
smooth and geometrically integral. For the application $z$
consists of $t,y,w,b$ after fixing the parameter $x$. We may keep
some $x_i$ free, or set $b=0$ and omit $x$ entirely. In all these
examples $t=-1/2$, $y=w=b=0$ gives $c=1/8$ in characteristic zero.
With $b=0$ the expression is independent of $x$. In this last
case smoothness follows again from the weighted Euler identity
with $b$ omitted. Geometric integrality follows by writing the
six squares as three hyperbolic pairs. These verifications concern
the whole affine variety, including the locus $c=0$.

\begin{theorem}[One-place approximation]\label{app:main}
For \eqref{app:family} as above, let $p$ be any finite place or
any complex place of $L$. Then $V$ satisfies strong approximation
away from $\{p\}$. In particular this holds on every fiber of
\eqref{mod:model} over an integral parameter, on the total space,
and on the family obtained by fixing any subset of the parameters
at integral values. It holds as well on the variety of constant
solutions obtained by setting $b=0$ and omitting $x$.
\end{theorem}

In the statement about constant solutions, the phrase refers to
the variable tuple that can be used for every $x$ at once. The
remaining $z$ and $v$ coordinates are free to vary on that variety.
The statement for a general $c$ is understood whenever there is
a nonempty adelic open to approximate. We prove local nonemptiness
for the constant solutions separately.

The method is a special case of approximation by fibration in which
we can control all but finitely many local problems directly. See
\cite{APQuad,APFam} for the broader method, and \cite{QMCTX} for
the interpretation of quadratic representation problems by
homogeneous spaces. We give the group argument since the choice
of the omitted place is crucial in this example.

\subsection{Approximation on the six-square quadric}

We use three classical inputs. The first is additive strong
approximation for a number field away from any single place
\cite{APWeil,QMNeukirch}. The second consists of the local
classification and the Hasse--Minkowski theorem for quadratic
forms \cite{APOM,APLam}. Over a nonarchimedean completion of a
number field a nondegenerate form of dimension at least five is
isotropic, including at places above two. The third is strong
approximation for simply connected groups in the Kneser--Platonov
form \cite[Theorem~7.12]{APPR}, see also
\cite[Theorem~1.1]{APCH}. For a connected simply connected
absolutely almost simple group it suffices that its group of points
at the omitted place be noncompact.

\begin{lemma}\label{app:q}
Let $c_0\in L^\times$ be positive at every real embedding of $L$.
The affine quadric $Q_{c_0}:q(v)=c_0$ has an $L$-point and
satisfies strong approximation off any one finite or complex place.
\end{lemma}
\begin{proof}
At each finite place $q$ contains a hyperbolic plane, so represents
every element of the local field. The remaining local conditions
are precisely positivity at real places. The Hasse--Minkowski
theorem applied to $q\perp\langle-c_0\rangle$ gives a nonzero
isotropic vector. If its last coordinate is nonzero, divide by
that coordinate. Otherwise $q$ itself is isotropic over $L$, and
a hyperbolic plane again represents $c_0$. Write $v_0$ for the
resulting rational point.

We claim that $G=\operatorname{Spin}(q)$ is transitive on the
local points of $Q_{c_0}$ at every place. Here the action is through
$\operatorname{SO}(q)$. Write $F$ for the completion and take
$v,v'\in Q_{c_0}(F)$. The isometry $Fv\to Fv'$ sending $v$ to
$v'$ extends by Witt's theorem. If needed, compose with a reflection
in a nonisotropic vector perpendicular to $v'$ to arrange determinant
one. The spinor norm on $\operatorname{SO}(q)(F)$ takes values in
$F^\times/F^{\times 2}$, with kernel the image of $G(F)$. The
spinor norm of a product of two reflections is the product of the
two represented values modulo squares. These facts follow from
the Clifford description of the double cover
\cite{APOM,APPR}.

At a finite place, the form on $(v')^\perp$ has dimension five and
is nondegenerate. It contains a hyperbolic plane. Reflecting in two
vectors in this plane of respective norms $1$ and $\alpha$ realizes
any prescribed square class while fixing $v'$. This allows us to
cancel the spinor norm. At a complex place all elements are squares.
At a real place the form $q$ is positive definite and the spinor
norm of every rotation is trivial by the reflection description.
The desired local element of $G$ now exists.

The spin group of a nondegenerate form in six variables is connected,
simply connected and absolutely almost simple of type $D_3=A_3$.
At the omitted place $p$ it is noncompact, by isotropy at finite
places and the structure of the complex group at a complex place.
Apply the group approximation theorem. To make explicit the passage
to the quadric, let an open box in $Q_{c_0}(\mathbb A_L^{\{p\}})$
be given. Enlarge its list of prescribed places away from $p$ to
include all denominators of $v_0$ and every bad place for an integral
model of $G$ and its vector representation. At each place newly
included the given condition is still integrality. The box is
nonempty, so local transitivity gives an element carrying $v_0$
into the prescribed open at each listed place. The inverse images
of these opens under the orbit map are open. At all other places
away from $p$ take integral group elements for the chosen model.
They preserve the lattice containing $v_0$ there. This is a
nonempty adelic open of $G$ away from $p$. A global element in
it carries $v_0$ into the original box, as required.
\end{proof}

This is also the special case of the affine quadric theorem in
\cite[Proposition~3.2]{APQuad} needed here. The use of six
coordinates has the advantage that even the perpendicular form
is automatically isotropic at every finite place. No restriction
on dyadic ramification enters the group argument.

\subsection{Prescribing the remaining coordinates}

\begin{lemma}\label{app:adjust}
At any completion $F$ of $L$, a nonempty local open in $V(F)$
contains a point with $c(z)\ne0$. At such a point the projection
to $z$ maps every sufficiently small open neighborhood onto a
set containing a neighborhood of $z$.
\end{lemma}
\begin{proof}
The locus $c\ne0$ is dense open in $V$ since the quadric projection
is dominant and $c$ is a nonzero polynomial. A proper closed subset
of a smooth geometrically integral variety has empty interior on the
local points. Indeed at a smooth local point one can choose algebraic
coordinates giving an analytic isomorphism of a neighborhood onto
an open in affine space by the inverse function theorem. The image
of a smaller dimensional algebraic subset has Zariski closure of
smaller dimension there, while an analytic open in affine space
is Zariski dense. This argument also works inside a prescribed
integral residue neighborhood. At a point with $c(z)\ne0$ some
$v_i\ne0$. The derivative $2v_i$ is nonzero in $F$. Solve locally
for this coordinate, leaving $z$ and the other five coordinates
free. At a dyadic place this step takes place over the field,
so we can shrink the neighborhood to retain integrality without
requiring $2v_i$ to be a unit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{app:main}]
Take a nonempty basic open away from $p$ and enlarge the finite
list of prescribed places to include all remaining dyadic and
archimedean places. At each such place choose a point as in
Lemma~\ref{app:adjust}. Keep small neighborhoods of its base
coordinates over which there are lifts inside the desired open.
At the real places we can insist that $c$ be positive. If necessary
add one more place with an integral condition, so that there is
at least one place at which $c\ne0$ is imposed.

By additive strong approximation in the $z$ coordinates, choose
$z_0\in L^h$ in these neighborhoods and integral at every unlisted
finite place other than $p$. Put $c_0=c(z_0)$. It is nonzero and
positive at every real place, as $p$ is not real. At all listed
places the allowable lifts to $Q_{c_0}$ form nonempty local opens.
At any unlisted finite place away from $p$ the residue characteristic
is odd and $c_0$ is integral. To solve $q(v)=c_0$ there take $v_3=1$
modulo the maximal ideal, set the last three coordinates zero and
write $\bar c_0-1$ as two squares. In an odd residue field of size
$Q$ the squares and any translate of the negatives of the squares
both have cardinality $(Q+1)/2$, so they meet. The derivative in
$v_3$ is a unit and we have an integral lift. This includes primes
where $c_0$ reduces to zero. We now have a nonempty adelic box on
the \emph{single} quadric $Q_{c_0}$. Lemma~\ref{app:q} supplies a
global point in it. Together with $z_0$ it lies in the original box.
\end{proof}

The construction uses the smooth locus of the projection only at
the finitely many prescribed places. Requiring $c(z_0)$ to be a
unit at the other places would turn an additive approximation
problem into a substantially different one. For a one-dimensional
base compare \cite[Proposition~3.4]{APQuad}.

\begin{corollary}\label{app:integer}
Let $X_\xi$ be the fiber over any $\xi\in\mathcal O_L^a$ in
\eqref{mod:model}, and let $p$ be finite or complex. The
$\mathcal O_{L,\{p\}}$-points are dense in
\[
 \prod_{\substack{w\mid\infty\\ w\ne p}}X_\xi(L_w)
       \ \times\
 \prod_{\substack{w\nmid\infty\\ w\ne p}}
                      X_\xi(\mathcal O_w).
\]
When $L$ has a complex place, every integral parameter has an
integral point.
\end{corollary}
\begin{proof}
All local sets here are nonempty by the local calculation for the
model. In the restricted product, a basic open of the displayed
product is open since it imposes integrality outside a finite
set. Apply Theorem~\ref{app:main}. Omission of a complex place
allows no denominators.
\end{proof}

\section{Avoiding a closed set at almost all primes}\label{pur:sec}

Removing a closed subset can change strong approximation even
though it has empty interior at each individual place. For an open
complement, integrality at a prime demands that the \emph{reduction}
lie in the open complement. This imposes conditions at infinitely
many primes. We now verify this stronger assertion for the families
used here.

We use a theorem of Cao, Huang and Zhang
\cite[Theorem~1.2]{APCHZ}. For a nondegenerate quadratic form of
dimension at least four over a number field, an affine quadric of
nonzero level satisfies arithmetic purity of strong approximation
off a single place where the form is isotropic. In particular,
on the quadric of Lemma~\ref{app:q} one can remove any closed
subset of codimension at least two and retain strong approximation
off $p$. The earlier result of Cao and Huang
\cite[Theorem~1.6]{APCH} treats omission of all archimedean places
under an archimedean isotropy hypothesis. The individual-place
version is important when the aim is to keep every real condition
and omit a single finite prime. For other instances of the purity
problem see \cite{APCLX}. Our proof of Theorem~\ref{app:main}
does not use arithmetic purity.

\begin{theorem}[Purity for the family]\label{pur:main}
Under the hypotheses of Theorem~\ref{app:main}, let $Z\subset V$
be closed of codimension at least two. Then $V\setminus Z$ satisfies
strong approximation off $p$.
\end{theorem}

There are two exceptional loci in the base of the projection to
$z$. Where $Z$ has codimension only one in the quadric, we must
avoid that base value over the number field. Where $Z$ contains
an entire quadric, we need avoidance even on reduction modulo almost
all primes. The latter locus is small enough for an elementary
argument on affine space.

\begin{lemma}\label{pur:affine}
If $B\subset\mathbb A^h_L$ is closed of codimension at least two,
then $\mathbb A^h_L\setminus B$ satisfies strong approximation
away from any one place.
\end{lemma}
\begin{proof}
If $B$ is empty, use additive strong approximation. Otherwise
$h\ge2$. Choose a nonzero polynomial $f$ vanishing on $B$. A
linear change of coordinates and multiplication by a scalar make
$f$ monic in the last coordinate $s$. Indeed take the last direction
outside the vanishing locus of the highest homogeneous part. Denote
the first $h-1$ coordinates by $u$. Projection on $u$ is finite
on $B$ since it is finite on $f=0$. Thus its image is a proper
closed subset of $\mathbb A^{h-1}_L$. Choose a nonzero polynomial
$g(u)$ vanishing on the image.

Start with a nonempty open box in the adeles of the complement.
Enlarge the list of prescribed places to include the places away
from the omitted one with bad denominators, all remaining
archimedean places, and the finite places of residue size at most
$\deg_s f$. At the new places choose points satisfying the original
conditions. Outside the list and the omitted place take integral
models in the chosen coordinates, with the closure of $B$ contained
in $f=g=0$. This is possible after adding finitely many places by
clearing denominators of the equations. Inside each listed open
choose a product of local neighborhoods in $u$ and $s$, shrinking
so $g(u)$ is nonzero at one listed place. A further place can be
added for this purpose. Choose global $u_0$ by additive strong
approximation, integral outside the list and the omitted place.
Thus $g(u_0)\ne0$.

Only finitely many unlisted primes away from the omitted place can
divide $g(u_0)$. At each of these choose a residue for $s$ outside
the roots of the monic polynomial $f(u_0,s)$, possible by the size
condition. A second additive approximation produces $s_0$ satisfying
these residue conditions, the original neighborhoods and integrality
everywhere else required. At each unlisted prime one of $f,g$ now
excludes the reduction from $B$. This proves the lemma.
\end{proof}

\begin{lemma}[Bad base values]\label{pur:bad}
Write $\pi:V\to\mathbb A^h_L$ for projection. There are a dense
open $D$ and a closed subset $B$ of codimension at least two in
$\mathbb A^h_L$ such that the following hold.
\begin{enumerate}
\item On $D$ the level $c$ is nonzero and the part of $Z$ on each
geometric quadric has dimension at most three.
\item After choosing models and discarding finitely many primes,
at each remaining prime every integral base point whose reduction
avoids $B$ lifts to an integral point of $\mathcal V$ whose
reduction avoids $Z$.
\end{enumerate}
\end{lemma}
\begin{proof}
All geometric fibers have dimension five and are integral, even
at level zero. The latter assertion follows since the homogeneous
part of degree two has rank six and cannot be a product of linear
forms. The dimension of $Z$ is at most $h+3$. By fiber dimension
on its components dominating the base and removal of the closures
of the other images we obtain the first assertion.

Let $B$ be the closure of the locus where the geometric fiber of
$Z$ has dimension five. The locus is constructible by the fiber
dimension theorem for morphisms of finite type. A locally closed
piece of dimension $j$ in it has inverse image in $Z$ of dimension
at least $j+5$, so $j\le h-2$. Spread out the equations and $B$
over the integers with finitely many primes inverted. The locus
outside the closure of $B$ where the dimension exceeds four has
constructible image in the integer base and misses its generic
point. Hence it occurs at only finitely many primes. This argument
uses constructibility for the affine morphism, without assuming
that its fiber dimension is upper semicontinuous on the base.

Here is a direct uniform count at the other primes of odd residue
size $Q$. A fiber of $Z$ of dimension at most four has at most
$C Q^4$ points, with $C$ independent of the residue characteristic
and base point. One proof takes the equations of a fixed integral
model and bounds the sum of degrees of the geometric components by
successive intersection with these hypersurfaces. At a step keep
a component contained in the hypersurface, and otherwise apply
the degree inequality for proper hypersurface intersection to its
projective closure, discarding components at infinity. This bounds
the sum by a product of the fixed degree bounds, with each bound
at least one. A component of dimension $j$ and degree $e$ contains
at most $eQ^j$ points with all coordinates in the residue field.
For $j=0$ this is immediate. Otherwise slice at the $Q$ values of
a nonconstant coordinate and use induction and the same degree
inequality. The components themselves need not be rational over
the residue field.

Over that field a nondegenerate form of dimension six contains
a hyperbolic plane. For the sum of squares, a nonzero isotropic
vector is obtained already by representing $-1$ by two squares
and appending $1$. In coordinates $AB+q'(v')$ one may take $A$
nonzero and choose the remaining four coordinates $v'$ freely.
There are thus at least $(Q-1)Q^4$ smooth points on every level.
Once $Q>C+1$ at least one of these is outside the reduction of $Z$.
It lifts at the prescribed base point by Hensel's lemma in the
quadric coordinates. Removing the remaining finitely many small
primes proves the second assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pur:main}]
Take a basic adelic open of $V\setminus Z$. Include in the finite
list all remaining archimedean places, the dyadic places and the
exceptional primes from Lemma~\ref{pur:bad}, always omitting $p$.
At each listed place choose a point over $D\setminus B$, using
local density as in Lemma~\ref{app:adjust}. Shrink the local base
neighborhoods so that a lift satisfying the open condition is
possible, and ensure at least one place is listed. Apply
Lemma~\ref{pur:affine} to choose the global base point $z_0$.
To do this one needs nonempty local integral opens outside $B$
at the remaining primes. They exist for all sufficiently large
primes by the same degree count, and any exceptions can be added
to the list before the choice.

The point $z_0$ belongs to $D(L)$ and $c(z_0)$ is positive at
every real place. On the corresponding smooth quadric the removed
set has codimension at least two. The prescribed local neighborhoods
lift to nonempty opens on its complement. At every other place
away from $p$, the second part of Lemma~\ref{pur:bad} supplies a
point satisfying the open integral condition. Together they define
a nonempty adelic box on the punctured quadric, since the model
obtained by specializing at $z_0$ is integral outside finitely many
places. Apply \cite[Theorem~1.2]{APCHZ} there. The resulting global
point lies in the original open.
\end{proof}

\section{Nonthin approximation and integral residue conditions}
\label{thin:start}

Let $k$ be a number field. A polynomial section of a family is a
choice of a point by polynomial functions on the base. Varying the
point separately over each parameter is a different problem. To
measure how much freedom remains in the latter problem we ask to
satisfy prescribed local conditions and simultaneously escape the
images of rational points on finitely many covers. Both requirements
will hold even in situations where all the polynomial sections are
confined to a proper closed subset.

Throughout these sections a variety over a field is a separated
scheme of finite type over that field, and integrality will be
specified explicitly. We write $V$ for a smooth geometrically
integral affine $k$-variety of positive dimension $d$. For a finite
place $v$ of $k$ write $\mathcal O_v$ for the valuation ring in
$k_v$, $\kappa_v$ for its residue field and $q_v$ for the cardinality
of $\kappa_v$. Use a fixed affine model $\mathcal V$ over the ring
of integers with finitely many primes inverted. We call the places
where the model has not been specified exceptional, and always
include them in the finite lists at which we impose individual
conditions, unless omitted entirely.

\begin{definition}\label{thin:def}
A set $A\subseteq V(k)$ is \emph{thin} if it is contained in a union
\begin{equation}\label{thin:union}
           Z(k)\ \cup\ \bigcup_{i=1}^{h} f_i(Y_i(k)),
\end{equation}
where $Z$ is a proper closed subvariety and each $Y_i$ is integral,
with $f_i:Y_i\to V$ dominant and generically finite of degree
$n_i=[k(Y_i):k(V)]\ge2$. Nonthin means that no such finite list
suffices. A finite union of thin sets is thin, since a finite union
of proper closed subsets is proper in an irreducible variety.
\end{definition}

We permit covers that are \'etale everywhere on their domain.
Consequently the nonthin conclusion below is for the usual Hilbert
property, including tests by \'etale covers.
No uniform bound on the degrees $n_i$ is imposed. The list must be
finite. Every individual rational point lies in a proper closed subset,
so countable unions would already cover $V(k)$.

\subsection{The approximation principle}

Let $S$ be a nonempty finite set of places, not necessarily containing
the archimedean ones. Write $V(\mathbb A_k^S)$ for the restricted
product of $V(k_v)$ away from $S$, with respect to
$\mathcal V(\mathcal O_v)$ outside the exceptional and archimedean
places. At a finite place of definition this subset is open. For
example, choose a closed affine embedding of the model and require
that every coordinate be integral. We use basic open sets of the
form
\begin{equation}\label{thin:box}
        B=\prod_{v\in T}B_v
           \ \times\!
           \prod_{v\notin S\cup T}\mathcal V(\mathcal O_v)
                    \ \subseteq\ V(\mathbb A_k^S),
\end{equation}
where $T$ is finite, disjoint from $S$, and contains all remaining
exceptional and archimedean places. Each $B_v$ is a nonempty open
subset of $V(k_v)$. In using a box we assume the whole product is
nonempty. Write $B(k)$ for the set of rational points whose diagonal
images belong to $B$. The notation also applies to an arbitrary
adelic open $\Omega$. Two models agree after inverting finitely
many more primes because the isomorphism of the generic fibers
and its inverse involve only finitely many coefficients and
relations. Thus the adelic topology is independent of the model.

\begin{theorem}[Integral avoidance under strong approximation]
\label{thin:principle}
Assume $V(k)$ is dense in $V(\mathbb A_k^S)$. Then
$\Omega(k)$ is nonthin for every nonempty open
$\Omega\subseteq V(\mathbb A_k^S)$. More precisely, fix a box
$B$ as in \eqref{thin:box}, a thin set $A$ and a finite list
$T'$ of additional places which must be left untouched. There is
a nonempty subbox $B'\subseteq B$ with $B'(k)\cap A=\varnothing$,
obtained by prescribing reductions modulo distinct primes outside
$S\cup T\cup T'$. These primes can all be required to split
completely in any given finite extension of $k$.
\end{theorem}

The subbox assertion itself only uses geometry and local arithmetic.
The strong approximation hypothesis is used to put a rational point
in the subbox. In particular, for each fixed thin set $A$, the
diagonal image of $V(k)\setminus A$ is dense. Also
$\Omega(k)\setminus A$ is nonthin, since otherwise $\Omega(k)$
would be thin. In contrast, knowing that $V(k)$ is nonthin without
a local argument does not tell us which of the points satisfy
conditions at all but finitely many places.

The passage from approximation to the Hilbert property has a long
history. See Ekedahl \cite{THEke} and Serre
\cite[Theorems~3.5.3 and 3.5.7 and \S3.6]{THSerre} for the
avoidance argument and the implication from weak weak approximation
attributed to Colliot-Th\'el\`ene and Ekedahl. For related results
with integrality conditions see Nakahara and Streeter
\cite[Theorem~1.1]{THNS} on Campana points, Moerman
\cite[Theorem~1.1]{THMoer} on $M$-points, and Luger
\cite[Lemma~4.2 and Proposition~4.3]{THLuger} on integral points.
Theorem~\ref{thin:principle} is a version of this method for
restricted products. We detail the argument because in the present
application one may omit only one place, sometimes a complex place.
In that case even one unintended new denominator would change the
conclusion. The local obstructions used in the proof will all be
\emph{inside} the prescribed integral sets.

\subsection{Preparing a cover}

First consider a dominant generically finite morphism
$f:Y\to V$ of degree $n\ge2$ with $Y$ integral. There are two
cases according to the constants of $k(Y)$. In characteristic zero
the distinction between integral and geometrically integral sources
can be resolved before any counting over finite fields.

\begin{lemma}\label{thin:nong}
If $Y$ is not geometrically integral, $f(Y(k))$ is contained in
a proper closed subset of $V$.
\end{lemma}
\begin{proof}
The base field is perfect, so the geometric source is reduced.
Its irreducible components form a transitive Galois set. Indeed,
a proper nonempty union of orbits of components and the union of
the remaining orbits would descend to two proper closed subsets
covering $Y$, contradicting irreducibility. If a rational point
lies on one geometric component it lies on every conjugate
component. There are at least two, so the intersection is proper
and has dimension less than $\dim Y$. It descends to a closed
subset of $Y$, and its image has closure of dimension strictly
less than $\dim V=\dim Y$.
\end{proof}

\begin{lemma}\label{thin:shrink}
For a geometrically integral $Y$ there is a nonempty affine open
$U\subseteq V$ for which $Y_U=f^{-1}(U)\to U$ is finite \'etale of
degree $n$. A nonempty principal affine open can be used. Given
finitely many covers, one can make this choice simultaneously
and also avoid a prescribed proper closed subset of $V$.
\end{lemma}
\begin{proof}
Take a nonempty affine open $Y_0$ in $Y$. The closure of the image
of $Y\setminus Y_0$ has dimension less than $d$, so it can be
deleted from $V$. On an affine principal open in what remains,
the coordinate ring of the inverse image is a finitely generated
algebra over the base ring with finite extension of fraction
fields. Each algebra generator satisfies a monic equation over
the fraction field of the base. Invert the finitely many denominators
of these equations to get a finite morphism. The generic extension
is separable. One may localize further to make the module free of
rank $n$ and its trace discriminant a unit. This gives the finite
\'etale morphism. Intersect finitely many of the resulting opens,
remove the indicated closed set, and take a smaller principal open.
\end{proof}

There is a similar reduction for a dominant rational map, if the
image of rational points is taken only on its domain of definition.
One applies the lemma to that domain. Shrinking the target removes
all exceptional images, including the image of any discarded
proper closed subset of a source of dimension $d$. This dimension
condition is essential. A dominant family of positive relative
dimension could have sections over the entire target, and its
rational image is not a thin-set test of the kind in
Definition~\ref{thin:def}.

\subsection{Integral models for the finite diagrams}

We specify what is needed when a parameter, a cover and finitely many
local conditions have already been chosen. Take $U$ as above and
write $Y^\circ=Y_U$. For $1\le j\le n$ let
\[
       D_j=\{(y_1,\ldots,y_j)\in(Y^\circ)^j_U:
                               y_i\ne y_l\text{ for }i\ne l\}.
\]
Here the product is taken over $U$, and the indicated open is
obtained by removing all the pairwise diagonals. Each $D_j$ is
finite \'etale over $U$ of degree $n(n-1)\cdots(n-j+1)$.
Indeed, diagonals of separated \'etale morphisms are both open
and closed, and this degree is the count on a geometric fiber.
In particular $D_n$ is the scheme of orderings of the sheets.
We will use only $D_1,D_2$ for the first proof and the fixed
finite list $D_1,\ldots,D_n$ for the more precise calculation.

\begin{lemma}[Good simultaneous reductions]\label{thin:spread}
There is a finite Galois extension $E/k$ and a finite set $T_0$
of places of $k$ with the following properties.
\begin{enumerate}
\item The principal open $U$ extends to an open $\mathcal U$ of
$\mathcal V$ over the integers outside $T_0$. The morphism
$Y^\circ\to U$ extends to a finite \'etale morphism
$\mathcal Y^\circ\to\mathcal U$ of degree $n$. Each $D_j$ has
the same description by distinct tuples on these models.
\item For every finite $v\notin T_0$ splitting completely in $E$,
the reductions of $\mathcal U$ and $\mathcal Y^\circ$ are smooth
geometrically integral of dimension $d$. If $D_j$ has $c_j$
geometric connected components, then its reduction is the
disjoint union of $c_j$ smooth geometrically integral varieties
over $\kappa_v$ of dimension $d$.
\item The reductions of the components in part two admit affine
presentations of bounded complexity, meaning fixed bounds on the
number of variables, equations and their degrees independent of $v$.
\end{enumerate}
One may enlarge $E$ by any finite extension and take the Galois
closure, or enlarge $T_0$ by a finite set.
\end{lemma}
\begin{proof}
The equation defining the principal open has only finitely many
denominators. Use its nonvanishing to define $\mathcal U$.
If the finite algebra is free, as we may arrange when choosing
$U$ by Lemma~\ref{thin:shrink}, we argue as follows. Choose structure constants
of the algebra over its coordinate ring. The identities for
multiplication and unit, and the inverse of the determinant of the
trace pairing, extend after inverting finitely many primes. This
gives the requisite finite \'etale algebra. In general, choose a finite cover of $U$ by principal opens
trivializing the module. The same argument on each of them,
with the transition maps, inverses and cocycle identities included
among the finite data, gives the asserted model after localization. The configuration
spaces are constructed by the same fiber products and complements
of open and closed diagonals. These operations commute with base
change.

Over $\bar k$ each $D_j$ is smooth over $\bar k$, as it is \'etale
over a smooth variety. Its connected components are integral since
a regular local ring is a domain. Each component maps onto $U_{\bar k}$
because finite \'etale maps are open and closed and the base is
connected. The component idempotents in each coordinate algebra
involve finitely many algebraic coefficients. Take $E$ containing
them all, normal over $k$. Over $E$ the components are geometrically
integral, with a decomposition defined by the chosen idempotents.
All identities
\[
             e_\alpha^2=e_\alpha,\qquad
             e_\alpha e_\beta=0\quad(\alpha\ne\beta),\qquad
             \sum_\alpha e_\alpha=1
\]
hold over the integers of $E$ after discarding finitely many primes.
This gives disjoint model components defined over that ring.

For the finitely many schemes just chosen, smoothness and geometric
integrality of the generic fibers persist over a nonempty open of
the base. Here one uses finite presentation, openness of smoothness
and constructibility of the geometrically irreducible fiber locus,
or the spreading results of \cite[\S37.27]{THStacks}. More explicitly the nonsmooth locus has
constructible image missing the generic point, and this image is
finite on the one-dimensional arithmetic base. The fibers on the
remaining open are geometrically reduced. The constructible locus
of nonempty geometrically irreducible fibers contains the generic
point, so contains a nonempty open. One can enforce dimension $d$
on this open as well, by smoothness of relative dimension $d$.
These assertions apply both to $\mathcal U$ and to the components.
Include the places of $k$ under all discarded primes in $T_0$.
At a split place, taking any prime of $E$ above $v$ gives residue
field $\kappa_v$, so this decomposition is already defined over
the required field. Finally the chosen schemes are affine of finite
presentation, and one may realize passage to a principal open by
adjoining the inverse of a defining function as an extra variable.
Reduction of the finite presentations gives the asserted bounds.
\end{proof}

In particular the assertion $c_1=1$ needs geometric integrality
of $Y$. The constant $c_2$ is always at least one because the
morphism has degree at least two. There is no reason to expect
$c_2=1$. For instance, for an \'etale Galois cover with constant
deck group and geometrically connected source the ordered pairs of
distinct sheets are indexed, up to deck action, by nonidentity group
elements. This distinction enters the size of the local obstruction.

We use the Lang--Weil estimate \cite{THLW} in its bounded-complexity
form, cf.\ \cite{THTao}. For a geometrically integral affine
variety $D$ of dimension $d\ge1$ over $\mathbb F_q$ given with
bounded numbers of variables and equations of bounded degrees,
\begin{equation}\label{thin:LW}
          \#D(\mathbb F_q)=q^d+O(q^{d-1/2}),
\end{equation}
with constant bounded in terms of these complexity bounds. One
can also deduce this form by applying the projective degree estimate
to the closure and bounding the boundary. The degree of the closure
is bounded by the degree bounds on the defining equations, by the
B\'ezout inequality. Its intersection with the hyperplane at infinity
has dimension at most $d-1$ and bounded degree, and contributes
$O(q^{d-1})$ points. We use uniformity only with the variety over
$k$ and the original cover fixed. The implied constants may change
with the cover. All split-place assertions below are understood to
exclude the finitely many exceptions in Lemma~\ref{thin:spread}.

\subsection{A two-moment proof of local avoidance}

For $x\in\mathcal U(\kappa_v)$ put
\[
        m_x=\#\{y\in\mathcal Y^\circ(\kappa_v):f(y)=x\},
       \qquad N=\#\mathcal U(\kappa_v).
\]
We have $0\le m_x\le n$. A point in a fiber is counted only if
defined over the residue field. Let $N_0$ denote the number of
$x$ with $m_x=0$.

\begin{proposition}[Missing residue classes]\label{thin:moment}
For every sufficiently large $v$ splitting completely in $E$,
\[
        \frac{N_0}{N}\ \ge\ \frac{c_2}{n}-Cq_v^{-1/2}
                          \ \ge\ \frac{1}{2n}
\]
for a constant $C$ depending only on the fixed data.
\end{proposition}
\begin{proof}
Set $q=q_v$. The first and second factorial moments are point
counts on fixed schemes. We have
\begin{align*}
 N&=q^d+O(q^{d-1/2}),\\
 \sum_x m_x&=\#\mathcal Y^\circ(\kappa_v)=q^d+O(q^{d-1/2}),\\
 \sum_x m_x(m_x-1)&=\#D_{2,v}(\kappa_v)
                        =c_2q^d+O(q^{d-1/2}).
\end{align*}
Here $D_{2,v}$ denotes the reduction of the tuple model. The
second line uses geometric integrality of the source. The last
line uses the splitting of all the components of $D_2$.
Subtracting the number of covered classes from the number of
points above them gives
\[
        \sum_{m_x>0}(m_x-1)=\sum_x m_x-N+N_0 .
\]
On each nonempty fiber $m_x(m_x-1)\le n(m_x-1)$. Hence
\[
          N_0\ge N-\sum_x m_x+\frac1n\sum_x m_x(m_x-1)
              \ge \frac{c_2}n q^d-O(q^{d-1/2}).
\]
Divide by $N$ and use $c_2\ge1$.
\end{proof}

Thus one needs no choice of a twist to prove that residue classes
are missed. The first moment says on average there is one lift.
The second forces a positive proportion of pairs of lifts, and a
fiber can have at most $n$ points. The loss in the number of
covered classes is therefore of the same order as the number
of classes. This argument is useful independently of the exact
monodromy calculation below.

\begin{lemma}[From residues to open sets]\label{thin:local}
For each missed residue class $\bar x\in\mathcal U(\kappa_v)$
in Proposition~\ref{thin:moment}, the set
\[
     C_v(\bar x)=\{x\in\mathcal V(\mathcal O_v):
                          x\bmod v=\bar x\}
\]
is a nonempty open subset of $V(k_v)$ disjoint from $f(Y(k_v))$.
Every point of this set belongs to $\mathcal U(\mathcal O_v)$.
\end{lemma}
\begin{proof}
Smoothness of $\mathcal U$ at $\bar x$ and Hensel lifting give a
point of $\mathcal U(\mathcal O_v)$ reducing to $\bar x$. The
congruence conditions on affine coordinates are open. An integral
point reducing to $\mathcal U$ factors through that open, since
the inverse image of its complement in $\operatorname{Spec}\mathcal O_v$
is closed and omits the closed point. In particular its generic
point is in $U(k_v)$. If there were a lift to $Y(k_v)$, it would
belong to $Y^\circ(k_v)$. Pull $\mathcal Y^\circ$ back to
$\operatorname{Spec}\mathcal O_v$ along $x$. The pullback is
finite, hence proper, so the generic point of the putative lift
extends to an $\mathcal O_v$-point by the valuative criterion.
Reduction gives a lift of $\bar x$, a contradiction.
\end{proof}

The finiteness in this proof is needed over the integral model of
the chosen open. A lift to a general affine scheme over $k_v$
might have nonintegral coordinates even if its image is integral.
Here integrality follows from the finite algebra, equivalently
from monic equations over $\mathcal O_v$ and integral closedness
of the valuation ring. Also, the condition that the reduction
lies in $\mathcal U$ is stronger than the condition that the
generic point lies in $U$. It makes all denominators used to
prepare the finite cover into units.

\begin{proof}[Proof of Theorem~\ref{thin:principle}]
Write $A$ inside \eqref{thin:union}. Apply
Lemma~\ref{thin:nong} to absorb the non-geometrically integral
sources into $Z$ and choose a common $U$ by
Lemma~\ref{thin:shrink} disjoint from the enlarged $Z$. Prepare
all the covers over this open. Take a common Galois extension
containing the given auxiliary extension and the fields used
in Lemma~\ref{thin:spread}. By the Chebotarev theorem, for example
\cite[Chapter~VII]{QMNeukirch}, infinitely many primes split
completely in this extension. Choose one distinct sufficiently
large such prime outside $S\cup T\cup T'$ per remaining cover.
At each one replace the integral factor by one of the nonempty
open residue classes from Lemma~\ref{thin:local}. At one further
split prime make the reduction lie in $\mathcal U$, which is
possible by \eqref{thin:LW} and smooth lifting. The latter
condition alone excludes $Z(k)$, and works even when there are
no remaining covers.

All the replacements are made inside integral factors and the
resulting box is nonempty. Any rational point in it misses
\eqref{thin:union}. Strong approximation supplies at least one.
Since every nonempty $\Omega$ contains a box and the choice of
thin set was arbitrary, this gives the result.
\end{proof}

\begin{example}[The role of split primes]\label{thin:cube}
Take $V=\mathbb G_m$ over $\mathbb Q$ and the cube map on
$\mathbb G_m$. We use this only as a local example. At a prime
$p\equiv2\bmod 3$ the cube map on $\mathbb F_p^\times$ is a
bijection, so there is no missing residue. The two geometric
components of $D_2$ have equations $y_2=\zeta y_1$ with
$\zeta$ a primitive cube root of unity. Frobenius interchanges
them at these primes. If $p\equiv1\bmod3$, both components are
defined, the nonempty fibers have exactly three points and
precisely $2/3$ of the residues are missed. This equals $c_2/n$.
The example also shows why the primes for different covers are
chosen separately. Even when every individual cover misses many
residues, the missing sets need not intersect at a given prime.
\end{example}

\section{Geometric monodromy and the quantitative residue test}
\label{thin:mono}

The previous argument proves the required local avoidance without
a uniform estimate on twists. We now compute the actual proportion
of missed classes to first order. We give two calculations. The
first uses the tuple schemes already constructed and the second
keeps track of a prescribed Frobenius conjugacy class. This also
specifies the uniformity required when the ground residue field
varies. The results are instances of the geometry behind the
Chebotarev theorem over finite fields. See \cite[\S3.6]{THSerre}
and \cite{THFJ}.

\subsection{Orderings, orbits and the empty fiber}

Fix one of the geometrically integral covers of degree $n$.
Over $\bar k$ choose a connected component $P$ of $D_n$. It is a
finite \'etale cover of $U_{\bar k}$ and is geometrically integral.
Every point of a geometric fiber of $D_n$ is an ordering of
$n$ distinct sheets, so the symmetric group $\mathfrak S_n$ acts
on the right, freely and transitively on that fiber, by reordering.
For an ordering $(y_1,\ldots,y_n)$ use the convention that the
$i$th coordinate after applying $g$ is $y_{g(i)}$. Let
\[
            G=\{g\in\mathfrak S_n:P\cdot g=P\}.
\]
This group acts freely and transitively on each geometric fiber
of $P$. Indeed two orderings in the same fiber of $P$ differ by
a unique permutation, and that permutation maps the component
of the first ordering to the component of the second. This
construction gives the geometric monodromy group up to conjugacy
without any choice of a presentation of a splitting field.
The morphism
\[
      P\times G\longrightarrow P\times_{U_{\bar k}}P,
               \qquad (z,g)\longmapsto(z,z\cdot g)
\]
is an isomorphism since it is a bijection on geometric fibers of
finite \'etale schemes. The finite extension in
Lemma~\ref{thin:spread} can be taken to define $P$, this action
and the isomorphism. The permutation action on the component
idempotents persists on every good reduction after discarding
finitely many places. Hence the same assertions hold there.

For $0\le j\le n$, write $I_j$ for the set of injective ordered
$j$-tuples from $\{1,\ldots,n\}$, with $I_0$ consisting of a single
element. Put $D_0=U$ and $c_0=1$. The map assigning to an ordering
the subtuple selected by a given element of $I_j$ defines a
map from $P$ to $(D_j)_{\bar k}$. Its image is one connected
component. Indeed the image is nonempty and connected, and open and closed
since it is the image of a map between finite \'etale schemes
over a common base. These component images exhaust $(D_j)_{\bar k}$
since they exhaust each geometric fiber. Two subtuples give the
same component precisely when they are in the same $G$-orbit.
For the nontrivial direction, a common point of the two images
comes from two orderings in the same fiber of $P$. The permutation
relating them carries one tuple of indices to the other. Thus
\begin{equation}\label{thin:orbits}
                     c_j=\#(G\backslash I_j).
\end{equation}
In particular $G$ is transitive on the $n$ sheets since $c_1=1$.

For $g\in G$ denote the number of fixed sheets by $a(g)$, and for
an integer $m\ge0$ denote the falling factorial by
$(m)_j=m(m-1)\cdots(m-j+1)$, with $(m)_0=1$.
Double counting pairs consisting of a group element and an index
tuple fixed by that element gives
\begin{equation}\label{thin:burnside}
                  c_j=\frac1{|G|}\sum_{g\in G}(a(g))_j .
\end{equation}
Indeed on summing the stabilizer sizes within any one orbit
the contribution is $|G|$. In particular the mean of $a(g)$ is
one. The identity fixes all $n\ge2$ sheets, so some element fixes
none. Set
\[
                \delta(G)=\frac{\#\{g\in G:a(g)=0\}}{|G|}.
\]
An element with no fixed sheet is called a derangement in the
given action. The relevant quantity concerns this action, not
merely the abstract group.

\begin{proposition}[Proportion of empty fibers]\label{thin:density}
At the split primes of Lemma~\ref{thin:spread}, as $q=q_v$ grows,
\[
      \frac{N_0}{N}=\delta(G)+O(q^{-1/2}),
      \qquad
      \delta(G)=\sum_{j=0}^n\frac{(-1)^j c_j}{j!}
                   \ \ge\ \frac{c_2}{n}\ \ge\ \frac1n .
\]
The constants may depend on the chosen cover and open.
\end{proposition}
\begin{proof}
For every $0\le j\le n$ we have
\[
       \sum_{x\in\mathcal U(\kappa_v)} (m_x)_j
                      =c_jq^d+O(q^{d-1/2})
\]
by counting the points on $D_{j,v}$. For $0\le m\le n$ the
binomial theorem gives
\[
              {\bf1}_{m=0}=\sum_{j=0}^n(-1)^j(m)_j/j!.
\]
Apply this first to $m_x$ and sum over $x$, and then to $a(g)$
and average over $G$. Equation~\eqref{thin:burnside} gives the
same main term in both expressions after normalization. The lower
bound follows from Proposition~\ref{thin:moment} by taking the
limit, or from
\[
 \sum_{g\in G}a(g)(a(g)-1)
     \le n\sum_{a(g)>0}(a(g)-1)=n|G|\delta(G).
\]
\end{proof}

For example if $G=\mathfrak S_n$ in its natural action, every
$c_j=1$ and the proportion is asymptotic to
$\sum_{j=0}^n(-1)^j/j!$. If $G$ acts regularly, then $c_2=n-1$
and $\delta(G)=1-1/n$. The same proof by factorial moments yields
the frequency of every value of $m_x$. Indeed functions on
$\{0,\ldots,n\}$ are spanned over $\mathbb Q$ by the functions
$m\mapsto(m)_j$, because the evaluation matrix is triangular with
nonzero diagonal. Thus for any fixed function $H$ on this set
with real values we have
\[
       \frac1N\sum_x H(m_x)=
          \frac1{|G|}\sum_{g\in G}H(a(g))+O_H(q^{-1/2}).
\]
The implicit constant still depends on the cover. This calculation
uses the fixed models of tuple spaces, so there is no issue of
constants depending on an unspecified family of twists.

\subsection{Twisting with a specified Frobenius permutation}

The number $a(g)$ is insufficient to distinguish all conjugacy
classes. For instance on four letters a four-cycle and a product
of two disjoint transpositions both have no fixed letter, but
only the first is transitive as a cyclic group on the letters.
There is a local count with the conjugacy class itself specified.
We give a direct affine construction of the twists needed for that
count.

Fix a good split prime and abbreviate $\kappa_v=\mathbb F_q$.
Write $P_v$ for the reduced component from the preceding
construction. Let $\sigma$ denote the arithmetic Frobenius,
acting on coordinates of geometric points by $z\mapsto z^q$.
Above every $x\in\mathcal U(\mathbb F_q)$ choose
$z\in P_v(\overline{\mathbb F}_q)$ and define $g_z$ uniquely by
\[
                            \sigma z=z\cdot g_z .
\]
Replacing $z$ by $z\cdot h$ replaces $g_z$ by $h^{-1}g_z h$,
since the permutations are defined over $\mathbb F_q$. Thus $x$
determines a conjugacy class $\mathcal C_x\subset G$. In the
associated ordering the sheets defined over $\mathbb F_q$ are
precisely the indices fixed by $g_z$.

\begin{lemma}[A uniform model for a twist]\label{thin:twist}
For $g\in G$ of order $r$ the solutions in $P_v(\overline{\mathbb F}_q)$
of $\sigma z=z\cdot g$ are the rational points of a geometrically
integral affine $\mathbb F_q$-variety of dimension $d$ with
complexity bounded independently of the good split prime $v$.
\end{lemma}
\begin{proof}
Put $K=\mathbb F_{q^r}$. Iterating the equation $r$ times shows
that every solution lies in $P_v(K)$. Choose an affine embedding
of $P_v$ by reducing a fixed model over $E$. All the action maps
on the embedded variety can be represented by polynomial coordinate
maps of bounded degree. Choose representatives in its coordinate
ring before reduction for the finitely many permutations and
exclude primes in the denominators. Equivalently use the original
coordinates of the ordered sheets and their translates under $G$,
together with auxiliary affine coordinates for the open.

Choose an $\mathbb F_q$-basis $\omega_1,\ldots,\omega_r$ of $K$.
Replace each affine coordinate of $z$ by
$\sum_{i=1}^r z_i\omega_i$ in new scalar coordinates over
$\mathbb F_q$, with a separate block for each original coordinate.
Expand each equation for $P_v$ in this basis and set all scalar
coefficients to zero. This is the affine presentation of restriction
of scalars from $K$ to $\mathbb F_q$ applied to $(P_v)_K$.
Let $F$ be the $\mathbb F_q$-linear endomorphism of the coordinate
blocks given by the matrix of $\omega\mapsto\omega^q$ on $K$.
Impose in addition the coordinate equations
\begin{equation}\label{thin:descent}
                          Fz=z\cdot g .
\end{equation}
On $\mathbb F_q$-valued points these are exactly the required
equations. It is important here to use the linear matrix $F$ on the
blocks. The operation that raises the new scalar coordinates to the
$q$th power on arbitrary test algebras would be a different
operation and would give no uniform degree bound.

To check the variety geometrically, base change to
$\overline{\mathbb F}_q$. The identity
\[
          K\otimes_{\mathbb F_q}\overline{\mathbb F}_q
                  \simeq \prod_{i=0}^{r-1}\overline{\mathbb F}_q
\]
uses the embeddings $\sigma^i$ of $K$. In these factors $F$ acts
as a cyclic shift, so \eqref{thin:descent} takes the form
$z_{i+1}=z_i\cdot g$ with indices modulo $r$. Projection to the
first factor is now an isomorphism with
$(P_v)_{\overline{\mathbb F}_q}$. Its inverse takes a point to
its successively translated tuple, and the final compatibility
equation follows from $g^r=1$. This is a scheme isomorphism by
the very same formulas on test algebras. Geometric integrality
and dimension follow.

The number of new coordinates is $r$ times the original number.
Expansion using the multiplication constants of $K$ does not
increase polynomial degrees. Each original equation or coordinate
equality produces at most $r$ scalar equations. The order $r$
is at most $|G|$. These bounds are independent of $v$, proving
the required uniformity.
\end{proof}

\begin{proposition}[Split-prime Frobenius count]\label{thin:class}
For every conjugacy class $\mathcal C$ of $G$ and good split
prime $v$ one has
\[
       \#\{x\in\mathcal U(\kappa_v):\mathcal C_x=\mathcal C\}
            =\frac{|\mathcal C|}{|G|}\,q_v^d+O(q_v^{d-1/2}).
\]
\end{proposition}
\begin{proof}
Choose $g\in\mathcal C$. The point count on the twist in
Lemma~\ref{thin:twist} is $q_v^d+O(q_v^{d-1/2})$ by
\eqref{thin:LW}. Every point counted has image fixed by
Frobenius on the base. Above $x$ it contributes precisely the
orderings $z$ for which $g_z=g$. There are none if
$\mathcal C_x\ne\mathcal C$. Otherwise fix one such $z$.
Precisely its translates by the centralizer $C_G(g)$ give the
same element $g$. Thus the count of points on the twist is the
desired count multiplied by $|C_G(g)|=|G|/|\mathcal C|$.
\end{proof}

Summing over the classes without fixed sheets proves again the
asymptotic formula in Proposition~\ref{thin:density}. The argument
also explains why specifying a Frobenius element on the total
space without a choice of ordering would overcount. The choice of
a point in the ordering scheme is exactly what makes the element
well defined. If the convention for Frobenius is inverted, the
class is replaced by its inverse and the proportion of missing
sheets is unchanged.

\subsection{How many local conditions survive?}

We record a consequence which uses more than one missed residue
class. Write
\[
              H_v=\mathcal U(\kappa_v),\qquad
              M_v=\mathcal Y^\circ(\kappa_v) ,
\]
and put $R_v=H_v\setminus f(M_v)$.
For the chosen split primes
\[
                    \frac{|R_v|}{|H_v|}
                         =\delta(G)+O(q_v^{-1/2}).
\]
At any finite list of such primes, every tuple of residues in
the product of the $H_v$ gives a nonempty adelic condition inside
the integral factors, by smooth lifting in each coordinate.

\begin{corollary}\label{thin:many}
Fix a box $B$ as in \eqref{thin:box}, and assume strong approximation
off $S$. At distinct good split primes $v_1,\ldots,v_m$ outside
$S\cup T$ with sufficiently large norms, prescribe individual
residues in $H_{v_i}$. For at least the fraction
\[
                 1-\left(1-\frac{1}{2n}\right)^m
\]
of these tuples the resulting subbox contains no rational point
of $f(Y(k))$. Every tuple, including those that exclude the
cover, yields a nonthin set of rational points of $V$ in its
subbox.
\end{corollary}
\begin{proof}
A single coordinate in $R_{v_i}$ excludes the cover. The fraction
of tuples with no such coordinate is the product of the fractions
of covered classes. Proposition~\ref{thin:moment} bounds each
factor by $1-1/(2n)$. The final assertion follows by applying
Theorem~\ref{thin:principle} to each of the resulting nonempty
boxes.
\end{proof}

The same estimate applies to reductions modulo arbitrary powers
of these primes, provided we count lifts of classes from $H_v$.
Indeed for a smooth model of relative dimension $d$ each point
modulo $v^j$, $j\ge1$, has $q_v^d$ lifts modulo $v^{j+1}$. The set
of lifts is nonempty by smoothness, and differences of lifts are
derivations with values in the one-dimensional $\kappa_v$-space
$\mathfrak m_v^j/\mathfrak m_v^{j+1}$, giving an affine space over
the $d$-dimensional tangent space. Smooth lifting again gives
$\mathcal O_v$-points above those residue classes. Each class at
the first level therefore contributes an equal number of classes
at every higher level.

\begin{corollary}\label{thin:finiteunion}
Fix a finite collection of covers of geometrically integral
sources of degrees $n_1,\ldots,n_h$, a proper closed set $Z$,
and a box $B$ as above. After choosing the same $U$ for all covers
and excluding $Z$, assign $m_i\ge1$ distinct new split primes to
the $i$th cover, with no prime used twice. With all primes of
sufficiently large norm, the fraction of tuples of prescribed
residues on $\mathcal U$ that exclude all the covers and $Z$ is
at least
\[
          \prod_{i=1}^h
             \left(1-\left(1-\frac1{2n_i}\right)^{m_i}\right)
\]
when $h\ge1$. This fraction tends to one when each $m_i$ tends to
infinity.
\end{corollary}
\begin{proof}
Use the product of the sets of good tuples from
Corollary~\ref{thin:many}. Every rational point of a subbox
under consideration belongs to $U(k)$, since its local point
at a prescribed place belongs to $U(k_v)$, and so misses $Z$.
\end{proof}

This is a proportion of residue tuples, with counting measure on
each finite set. We have used independence only for a Cartesian
product of finite sets. Neither a density statement for points
of bounded height nor a probabilistic independence statement for
the reductions of one given rational point is used or implied.

\section{Hilbert specialization with the same local restrictions}
\label{thin:specialize}

A different use of the approximation principle forces irreducibility
of specializations. The full group involved in this conclusion is
the arithmetic monodromy group. The geometric group in the
split-prime calculation need not be the full group. We give a
separate argument that handles this distinction and the constants
of the covers.

\subsection{The arithmetic group at a rational point}

Let $U$ be a nonempty open in $V$ and let $W\to U$ be a connected
finite \'etale Galois cover with finite constant group $\Gamma$,
acting on the right. Thus $W\times\Gamma\to W\times_U W$ is an
isomorphism. We assume $W$ is connected over $k$, allowing
$W_{\bar k}$ to be disconnected. At a rational point $x$ of $U$
choose a geometric point $z$ of $W_x$. For
$\tau\in\operatorname{Gal}(\bar k/k)$ the equation
\[
                            \tau z=z\cdot\rho_x(\tau)
\]
defines a continuous homomorphism to $\Gamma$, since the action
commutes with Galois. Replacing $z$ conjugates this homomorphism.
Write $\Gamma_x$ for its image, up to conjugacy. It is called
the specialization group here.

\begin{lemma}\label{thin:maximal}
The set of $x\in U(k)$ with $\Gamma_x\ne\Gamma$ is thin in $V$.
\end{lemma}
\begin{proof}
If $\Gamma$ is trivial the set is empty. Otherwise choose
representatives $H$ of the conjugacy classes of proper maximal
subgroups of $\Gamma$. There are finitely many. The quotient
$W/H\to U$ is a finite \'etale cover of degree $[\Gamma:H]\ge2$.
For example it is obtained on affine opens from the invariant
subalgebra and has fiber $\Gamma/H$ in a trivialization by the
torsor. Since $W$ is connected and smooth, it is integral. The
quotient is also integral by connectedness and smoothness. It
need not be geometrically integral. A coset $gH$ in the fiber
over $x$ is fixed by Galois if and only if
$\Gamma_x\subseteq gHg^{-1}$. A fixed coset is equivalent to a
rational point of that fiber. Thus the exceptional set is the
union of images of rational points on these finitely many
quotients. Their compositions to $V$ are dominant and generically
finite of the indicated degrees, as required.
\end{proof}

\begin{theorem}[Simultaneous full specialization]\label{thin:full}
Assume strong approximation off $S$ and fix a nonempty open
$\Omega\subseteq V(\mathbb A_k^S)$. Given finitely many connected
finite \'etale Galois covers of nonempty opens of $V$, there is
a nonthin set in $\Omega(k)$ belonging to all the opens and
having full specialization group for every cover. More generally,
given finitely many dominant generically finite maps from integral
varieties to $V$, there is a nonthin set of such points for which
each fiber is the spectrum of a field of the generic degree.
\end{theorem}
\begin{proof}
Remove the complement of the intersection of the opens and all
the thin sets of Lemma~\ref{thin:maximal}. The remainder in
$\Omega(k)$ is nonthin by Theorem~\ref{thin:principle}. This proves
the first assertion. For the second, pass to a common open on
which all the maps are finite \'etale, by the argument of
Lemma~\ref{thin:shrink} (which does not require geometric
integrality for this step). Take the Galois closure of each
finite extension of function fields. A connected Galois cover
with this function field exists over a smaller common open.
For instance adjoin a primitive element, clear the denominators
of the monic polynomial and invert its discriminant. The formulas
for the conjugates, the group law and the torsor isomorphism
extend after further localization since they hold over the
function field. After shrinking, each original cover is the
appropriate subgroup quotient of its Galois closure. This last
identification follows by extending the isomorphism of the
generic finite algebras and its inverse over an open. Full
specialization in the closure then gives a transitive Galois
action on the sheets of the original cover. A finite \'etale
$k$-scheme with transitive Galois action on its geometric points
is the spectrum of a field, of degree the number of those points.
\end{proof}

The theorem does more than exclude rational lifts. For example
a degree-four fiber consisting of two quadratic fields has no
rational point but is reducible. Such a fiber is excluded by
Theorem~\ref{thin:full}. That conclusion cannot in general be
forced by requiring a single residue class on which Frobenius is
a cycle of length four. A transitive Klein four group in its
regular action has no such element. Instead one excludes proper
subgroups by separate tests. If a subgroup quotient has a
non-geometrically integral source, its rational images are
handled by Lemma~\ref{thin:nong}. Thus the use of completely
split primes in the geometric proof creates no conflict with
an arithmetic Galois group larger than the geometric group.

\begin{corollary}[Disjoint specializations]\label{thin:disjoint}
In the first assertion of Theorem~\ref{thin:full} suppose that
one of the covers $W\to U$ is geometrically integral, with group
$\Gamma$ of order greater than one. Fix a finite extension $L/k$
and a thin set $A$ in $V(k)$. There is a sequence of distinct
points in $\Omega(k)\setminus A$ with full specialization for
every indicated cover, for which the fields obtained from $W$
are successively linearly disjoint from the compositum of $L$
and all earlier fields.
\end{corollary}
\begin{proof}
At each finite step let $M/k$ be a finite Galois extension
containing $L$ and all earlier fields. Consider
\[
            W\times_k\operatorname{Spec} M\longrightarrow U .
\]
It is connected by geometric integrality of $W$, and is finite
\'etale Galois with group $\Gamma\times\operatorname{Gal}(M/k)$
by the product of the two torsor identities. Apply
Theorem~\ref{thin:full} with this added cover and exclude $A$
and the previously chosen points. The new specialization of
$W$ is a field $K_x$, and $K_x\otimes_k M$ is a field by
connectedness of the specialized product. This is the required
disjointness. Each step excludes only finitely many additional
points and tests one new finite cover.
\end{proof}

This conclusion concerns the fields arising from one geometrically
integral cover across different choices of points. Two different
covers in the original list may coincide or have a common quotient.
Full specialization in both does not by itself imply disjointness
between their fields at the same point.

\subsection{Images of nonthin sets}

For an integral variety $D$ we use Definition~\ref{thin:def}
with $D$ in place of $V$. This makes sense without smoothness
or affineness. If $D^\circ$ is a nonempty open of $D$, thinness
of a subset of $D^\circ(k)$ in that open agrees with thinness
in $D$. In one direction compose with the inclusion, taking
closures of the exceptional loci. In the other restrict the
covers to the open. Any nonthin set in $D(k)$ stays nonthin
on intersection with $D^\circ(k)$.

\begin{proposition}[Geometrically integral generic fiber]
\label{thin:pullback}
Let $\pi:D\to B$ be a dominant morphism of integral $k$-varieties
with geometrically integral generic fiber. If $A$ is thin in
$B(k)$, then $\pi^{-1}(A)\cap D(k)$ is thin in $D(k)$. Consequently
the image of a nonthin set in $D(k)$ is nonthin in $B(k)$.
The same conclusion holds for a dominant rational map on restriction
to its domain of definition.
\end{proposition}
\begin{proof}
The inverse image of a proper closed subset is proper by dominance.
It remains to consider a cover $Y\to B$ as in
Definition~\ref{thin:def}. Shrink $B$ so the morphism is finite
\'etale of degree $n\ge2$. For this step use the proof of
Lemma~\ref{thin:shrink} on an affine open. Shrinking changes
what must be proved only over a proper closed subset of $D$.
Let $K=k(B)$, $F=k(D)$ and $L=k(Y)$. The algebra
\[
                              F\otimes_K L
\]
is a domain by geometric integrality of the generic fiber of
$\pi$. Indeed take any nonempty affine open of that fiber. Its
coordinate ring stays a domain over $L$, and localizing by the
nonzero elements of the original ring gives the indicated tensor
product. This domain has dimension $n$ as an $F$-vector space
and hence is a field.

The finite \'etale pullback $D\times_B Y\to D$ therefore has
integral generic fiber of degree $n$. On each nonempty affine
open of $D$ its algebra injects into this generic field by
flatness, and thus is a domain. These integral affine inverse
images contain the same generic point. It follows that the
pullback is integral, and its rational points cover all
rational points of $D$ mapping into the image of $Y(k)$ in the
chosen open. This proves the first assertion. The contrapositive
gives the second, and the observation about dense opens gives
the last assertion.
\end{proof}

\begin{example}
The inclusion of a fixed subfield in a rational function field
with algebraically independent further variables meets the
field condition just used. Thus a dominant rational map which
becomes an ordinary projection in birational coordinates over
the target carries nonthin sets to nonthin sets on its domain.
For comparison, the squaring map on the affine line sends all
rational points into a thin set. It is dominant, and even
generically \'etale, but its geometric generic fiber consists of
two points. Merely checking dominance of an evaluation map
would miss this distinction.
\end{example}

\section{Nonthin sets on the quartic families}\label{thin:quartics}

Return to the model \eqref{mod:model}. In this section $k$ is
any number field over which we use the model, $\mathcal O_k$ its
integer ring, and $p$ a single place, finite or complex. Write
\[
       \mathcal O_{k,\{p\}}=
       \{z\in k:z\in\mathcal O_v
                          \text{ for every finite }v\ne p\}.
\]
For $p$ complex this is just $\mathcal O_k$. For $p$ finite this
definition works without a choice of a generator of the prime ideal.

\begin{theorem}[Nonthin approximation on a quartic fiber]
\label{thin:main}
Fix any integral parameter $x$ of \eqref{mod:model} and let $V$
be the $k$-variety of the fiber $X_x$. In every nonempty open
of $V(\mathbb A_k^{\{p\}})$ the set of rational points satisfying
the open condition is nonthin in $V(k)$. In particular the set
$X_x(\mathcal O_{k,\{p\}})$ is nonthin. This remains so after any
finite collection of mutually compatible open conditions at places
away from $p$ inside those local factors, including congruences
modulo prime powers. Here compatible means that the corresponding
product of local open sets is nonempty.
\end{theorem}
\begin{proof}
Smoothness and geometric integrality follow from
Theorem~\ref{mod:construction}. The fiber has positive dimension.
The strong approximation assertion in Theorem~\ref{app:main} and
Theorem~\ref{thin:principle} give the first statement. For the
second, require integrality at every finite place other than $p$,
and leave the remaining archimedean places unrestricted.
The resulting box is nonempty. At odd finite places keep the
base coordinates integral and use two squares in the residue
field after setting a third coordinate to one. At dyadic places
the affine-space description of the reduction gives a point and
smoothness lifts it. At real places one may set $u=y=w=b=0$,
giving $c=1/8$ and a point of the six-square quadric. This also
gives a point at each complex place. Thus every factor required
is nonempty. A rational point in the box is exactly a point
over $\mathcal O_{k,\{p\}}$, by the coordinate description of
the affine model. Further compatible open conditions just give
a smaller nonempty open.
\end{proof}

There are two issues in applying this theorem. First, a box which
allows integral points only away from $p$ does not impose
integrality at $p$ when $p$ is finite. The entire construction is
consistent with $X_x(\mathcal O_k)=\varnothing$ for a totally real
$k$. Second, thinness is tested in the $k$-variety of a fixed fiber.
It does not concern a thin subset of the parameter affine space.
We next give the version on the total space that also permits
some of the parameters to vary.

\begin{corollary}[Fixing only some parameters]\label{thin:partial}
Let $\mathcal D$ be the scheme obtained from the model
\eqref{mod:model} by fixing any subset of the base coordinates
to elements of $\mathcal O_k$ and leaving the remaining coordinates
free. This includes the total space. For $D=\mathcal D_k$ and
every nonempty open $\Omega\subseteq D(\mathbb A_k^{\{p\}})$
the set $\Omega(k)$ is nonthin in $D(k)$. In particular
$\mathcal D(\mathcal O_{k,\{p\}})$ is nonthin.
\end{corollary}
\begin{proof}
The case of no free parameters is Theorem~\ref{thin:main}.
Suppose there are $j>0$ free coordinates. The projection
$\pi:\mathcal D\to\mathbb A^j_{\mathcal O_k}$ is smooth with
geometrically integral nonempty fibers. Its generic total space
$D$ is smooth and geometrically integral. Indeed over $\bar k$
smoothness gives disjoint open irreducible components, each
mapping to a nonempty open of the irreducible base. Two such
opens would meet, contradicting connectedness of the fibers.

After adjoining the free parameters to the tuple of variables
$z$, the scheme $\mathcal D$ has the form \eqref{app:family}.
The choice $t=-1/2$, $y=w=b=0$ still gives $c=1/8$ independently
of those parameters. Thus Theorem~\ref{app:main} gives strong
approximation directly on $D$. This way of applying the theorem
avoids any assumption that a projection of an adelic box to the
free parameters must contain a globally integral tuple. Such an
assumption would fail for a box prescribing a denominator at even
one nonomitted place.

Apply Theorem~\ref{thin:principle} to $D$. For the last assertion,
nonemptiness of the integral box follows by taking any integral
tuple of free parameters, for example zero, and using the local
existence from Theorem~\ref{thin:main}.
\end{proof}

\subsection{Simultaneous tests on several prescribed fibers}

Take integral parameters $x^{(1)},\ldots,x^{(s)}$, possibly with
repetitions. Write $V_i=(X_{x^{(i)}})_k$. A point of their product
can satisfy polynomial relations or lift to a cover involving
several factors at once. Separate nonthinness of the chosen
coordinates would not suffice to exclude these possibilities.

\begin{corollary}\label{thin:product}
For $s\ge1$, in every nonempty open of
$\left(\prod_i V_i\right)(\mathbb A_k^{\{p\}})$ the rational
points are nonthin in the product. One can simultaneously require
full specialization as in Theorem~\ref{thin:full} for any finite
collection of connected finite \'etale Galois covers of nonempty
opens of the product. In particular this holds with integrality
in every coordinate away from $p$ and arbitrary compatible
additional local open conditions.
\end{corollary}
\begin{proof}
The product is smooth and geometrically integral. Its adelic
space off $p$ is the product of the adelic spaces, with the
product topology. To see this, choose product models and use the union of
the finitely many exceptional lists. The product of the dense
sets of rational points is dense by Theorem~\ref{app:main}. The result
follows from Theorems~\ref{thin:principle} and \ref{thin:full}.
\end{proof}

For instance, on the product of two copies of the same fiber
the diagonal is a proper closed subset and so can be avoided.
If $h$ is a rational function on the product which is not a
square in its function field, the requirement that $h$ specialize
to a nonzero nonsquare is likewise permissible. Work on the
open where $h$ is defined and invertible and use the connected
cover $z^2=h$. The function can involve both points. More generally
if $h_1,\ldots,h_j$ are independent modulo squares in the function
field, one can require that the classes of the values remain
independent in $k^\times/k^{\times2}$. Apply the preceding test
to the finitely many products over nonempty subsets of the indices.
All those tests can be applied inside a single prescribed open,
subject only to its nonemptiness. Indeed, being a square in some
particular local field need not force an element of $k$ to be a
square in $k$.

\subsection{A distinction for mixed signature}

Suppose now that $k$ has a complex place $p$ and a real place, and
consider the model with the sign tests on the first parameter.
By the result on sections all polynomial sections over
$\mathcal O_k$ take values in the locus $b=0$. On each fixed
integral fiber this is a proper closed subset. For example over
$\bar k$ one can take $b=1$ and choose an appropriate square root
for the right side of \eqref{mod:model} in one of the six
coordinates. Consequently, for every such $x$ and every nonempty
box of local integral conditions away from $p$, there is a
nonthin set of integral points of $X_x$ which are not the
evaluation at $x$ of \emph{any} polynomial section over
$\mathcal O_k$. To see this, take the nonthin set from
Theorem~\ref{thin:main} and remove the proper closed subset.
This conclusion is unchanged by further exclusion of any
prescribed thin subset.

This use of a single proper closed subset matters. The set of
polynomial sections over a number ring is countable, and their
values at one parameter form a countable union of singletons.
Countability gives no thinness assertion over a number field.
The obstruction is the simultaneous algebraic constraint on all
their values at once. The same reasoning with
Corollary~\ref{thin:product} allows exclusion of the evaluations
of sections in each of a finite list of fibers, even after
imposing the joint cover tests just described.

\begin{remark}
In this application omitting the complex place still imposes
integrality at every finite place. For a totally real field and
omitted finite place the conclusion is about points over
$\mathcal O_{k,\{p\}}$. An assertion about thinness in a given
open cannot be transferred between these two sets merely by
picking additional primes in the proof. That proof keeps the
omitted set fixed throughout.
\end{remark}

\subsection{Integral avoidance after deleting a closed subset}

The theorem on purity permits a further conclusion in which
infinitely many congruence conditions remain in force while the
finite set of cover tests varies. We first spell out the
quasi-affine variant of the argument.

\begin{lemma}\label{thin:quasi}
Let $V^\circ$ be a nonempty open of a smooth geometrically integral
affine variety $V$ of positive dimension over a number field $k$.
If $V^\circ$ satisfies strong approximation off $S$, then the
rational points of each nonempty open in
$V^\circ(\mathbb A_k^S)$ are nonthin in $V(k)$.
\end{lemma}
\begin{proof}
Fix a box in the adelic space of $V^\circ$, with integral model
obtained by removing the closure of $V\setminus V^\circ$ from
an affine model of $V$ outside finitely many places. The integral
factors require reduction into the open. This box need not
contain any adelic open in $V(\mathbb A_k^S)$.

Given a thin set of $V(k)$, choose the common principal affine
open $U$ in Lemma~\ref{thin:shrink} to lie in $V^\circ$ and to
avoid the closed part of the thin set. Outside finitely many
places the integral model $\mathcal U$ lies in the chosen open
model of $V^\circ$, by spreading out the inclusion. Indeed the
complement of the latter in $\mathcal U$ has empty generic fiber
and constructible image in the arithmetic base, hence meets only
finitely many fibers. At new split primes the good residue classes
of Lemma~\ref{thin:local} now lie inside the integral factors
of the open model. All other factors remain untouched. Applying
strong approximation on $V^\circ$ to the refined box proves the
assertion.
\end{proof}

\begin{corollary}\label{thin:puncture}
For the varieties $V$ of \eqref{app:family}, let $Z\subset V$ be a
closed subset of codimension at least two. For any nonempty adelic
open on $V\setminus Z$ away from one finite or complex place the
rational points satisfying it are nonthin in $V(k)$. One can in
addition impose simultaneous full specialization as in
Theorem~\ref{thin:full}.
\end{corollary}
\begin{proof}
Use Theorem~\ref{pur:main} and Lemma~\ref{thin:quasi}. The bad
specializations lie in a thin set of $V(k)$ by
Lemma~\ref{thin:maximal} and the finite-union argument, so may
also be excluded.
\end{proof}

For example, let $g_1,\ldots,g_s$ be regular functions on a fixed
integral model of a quartic fiber. Suppose their common zero
locus on the generic fiber has codimension at least two.
Remove the closed subscheme cut out by the $g_i$ on the model
itself. In the corresponding integral box every remaining finite
place requires at least one $g_i$ to be a unit at that place.
Assuming that these local conditions are everywhere satisfiable
away from $p$, and taking compatible open conditions at the
remaining archimedean places, we obtain a nonthin set of points
$P\in X_x(\mathcal O_{k,\{p\}})$ such that
\[
        (g_1(P),\ldots,g_s(P))=\mathcal O_{k,\{p\}}.
\]
Indeed the ideal on the left is contained in no maximal ideal.
Vertical components of the removed subscheme may change the
open condition at a finite list of primes, so the local
solubility proviso includes those primes. The common unit condition
is stronger than asking that the $g_i(P)$ do not all vanish in
$k$. At every prime there must be a nonvanishing reduction,
although the index witnessing that nonvanishing can vary with the
prime. Corollary~\ref{thin:puncture} retains all these conditions
even in the presence of the separate tests for full specialization.

\section{The signature of the coefficient field}\label{sec:section}

We specialize to the signed presentation over $\mathbb Z$. Write
$\pi:X\to\mathbb A^a_{\mathbb Z}$ for \eqref{mod:model}, with
$a\ge1$. In particular the following three polynomials occur among
the residuals $h\in H$:
\begin{equation}\label{sec:sign}
             s(u-s),\qquad uD-\sum_{i=1}^4 d_i^2,\qquad
                       u y_1-(u-2s)D .
\end{equation}
The letters $s,D,d_i$ are now the coordinates after homogenization,
included among $w$. The additional residuals $b-u^2$ and
$uy_i-x_i b$ also occur. Set $z=(t,y,w,b)$ and continue to write
the equation as $q(v)=c(x,z)$.

A section over an integral domain $B$ containing $\mathbb Z$ is
a tuple $z(x),v(x)$ in $B[x_1,\ldots,x_a]$ satisfying the equation
as a polynomial identity. It is constant when all of these
coordinates are constants. The base coordinates of the graph
of a constant section are of course still variable. We distinguish
the following two loci:
\[
     Y=\{(t,y,w,v):q(v)=c(0,t,y,w,0)\},\qquad
     B_X=X\cap\{b=0\}.
\]
Since $x$ occurs only in the expressions $uy_i-x_i b$, one has
\begin{equation}\label{sec:product}
                 B_X=\mathbb A^a_{\mathbb Z}\times Y .
\end{equation}
The scheme $Y$ is obtained by dropping $x$ and setting $b=0$.
The projection $X_L\to\mathbb A^a_L$ is smooth for every number
field $L$ and its fibers are geometrically integral. The same
weighted calculation with $b$ omitted proves that $Y_L$ is
smooth and geometrically integral. The divisor $(B_X)_L$ is
proper: already above $b=1$, over an algebraically closed field,
the equation in $v$ can be solved for arbitrary other coordinates.

\begin{lemma}\label{sec:const}
For every such domain $B$, the set of constant sections is
naturally $Y(B)$.
\end{lemma}
\begin{proof}
For constant coordinates, the coefficient of $x_1^2$ in
$q(v)-c(x,z)$ is $b^2$. It vanishes only when $b=0$. Conversely
\eqref{sec:product} gives a constant section for any element of
$Y(B)$.
\end{proof}

\subsection{Integral constant sections after omitting one place}

The rational solution with $t=-1/2$ makes the geometry transparent
but cannot be used at places above two. To construct constant
sections we may work on a still smaller subvariety. Put
\[
                 c_*(t)=c(0,t,0,0,0),\qquad
                 Y_*=\{(t,v):q(v)=c_*(t)\}.
\]
Every original homogenized equation here is a constant multiple
of $u^2$, where $u=1+2t$. Thus for an integer $A\ge1$ (the term
$b-u^2$ already contributes one) we have
\begin{equation}\label{sec:star}
               c_*(t)=\frac{1-(1+8A)(1+2t)^4}{8}\in\mathbb Z[t].
\end{equation}
In particular $c_*(-1/2)=1/8$. The polynomial has only simple
roots over a field of characteristic zero. Hence $Y_*$ is smooth
over $L$: a singular point would require $v=0$ and a multiple
root of $c_*$. As in \eqref{app:family} it is geometrically integral.

\begin{lemma}\label{sec:local}
For every number field $L$, $Y_*$ has an integral local point
at every finite place and a local point at every infinite place.
For $p$ finite or complex, the set $Y_*(\mathcal O_{L,\{p\}})$
is nonthin in $(Y_*)_L$. Its subset on which $c_*(t)\ne0$ is
also nonthin.
\end{lemma}
\begin{proof}
At an infinite place take $t=-1/2$, $v_1=v_2=1/4$ and the other
$v_i=0$. At an odd finite place use the two-square residue argument
and a unit derivative in a third coordinate. At a place over two
set $t=0$ modulo the maximal ideal and represent the prescribed
residue by one square in the finite residue field. The derivative
$c_*'(t)=-(1+8A)(1+2t)^3$ is a unit. Lift in $t$ with $v$ fixed.
Theorem~\ref{app:main} and Theorem~\ref{thin:principle} apply to
the nonempty adelic box imposing integrality at every finite place
except possibly $p$. Removing the proper closed subset $c_*=0$
preserves nonthinness.
\end{proof}

\begin{proposition}\label{sec:constants}
For every number field $L$ and every finite or complex place $p$,
there is a constant section with coordinates in
$\mathcal O_{L,\{p\}}$. In fact $Y(\mathcal O_{L,\{p\}})$ is
nonthin in $Y_L$. Both statements hold over $\mathcal O_L$
whenever $L$ has a complex place.
\end{proposition}
\begin{proof}
Use Lemma~\ref{sec:local} for existence, by the inclusion
$Y_*\subset Y$. It supplies local points on $Y$ in all required
integer rings and completions. Apply Theorem~\ref{app:main} and
Theorem~\ref{thin:principle} to $Y$ itself for nonthinness.
The inclusion alone would give no such conclusion, since $Y_*$
has positive codimension in $Y$. For a complex $p$ the integer
ring is unchanged.
\end{proof}

\subsection{A real embedding confines every section}

A real embedding imposes a restriction even when the trace argument
over the whole number field is unavailable. The following assertion
isolates which part of the argument requires integrality.

\begin{proposition}\label{sec:real}
Let $L$ have a real embedding. Every polynomial section over $L$
has $b=0$. If its coordinates are integral, then $u$ is a nonzero
constant, and $y,s,D,d_1,\ldots,d_4,v$ are all constant.
\end{proposition}
\begin{proof}
Apply the embedding to the identity
\begin{equation}\label{sec:bounded}
                  u^4+8\sum_{h\in H}h^2+8q(v)=1
\end{equation}
in $\mathbb R[x_1,\ldots,x_a]$. Each $h$, each $v_i$ and $u$
are bounded on the whole real affine space. A bounded polynomial
there is constant: restrict to a line on which its highest nonzero
homogeneous part does not vanish identically. Since the embedding
is injective, constancy holds in $L[x]$. Hence $t$ and $b$ are
constant by $u=1+2t$ and the presence of $b-u^2$.

If $u=0$, then $uy_1-x_1 b=-x_1 b$ is constant, so $b=0$.
For integral coefficients $u=0$ would imply $t=-1/2$, impossible
in $\mathcal O_L$. Suppose now that $u\ne0$. The first residual
of \eqref{sec:sign} is constant, so $s$ is constant by degrees.
The other two residuals together with $uy_1-x_1 b$ give
\begin{equation}\label{sec:rigid}
           b x_1=C+\frac{u-2s}{u}\sum_{i=1}^4 d_i^2
                       \qquad(C\in L).
\end{equation}
If $b\ne0$, the left side takes arbitrarily large positive and
negative values in the real embedding. The right side is bounded
on at least one side, a contradiction. Thus $b=0$. Now $uy_i$
is constant for all $i$, giving constancy of $y$. For integral
coefficients $u-2s=1+2(t-s)$ cannot vanish. Equation
\eqref{sec:rigid} gives constancy of the sum of squares, hence of
the four $d_i$ separately, and $uD-\sum d_i^2$ then gives
constancy of $D$.
\end{proof}

\begin{remark}
The conclusion about $b$ holds even over $L$ with no integrality
restriction. The existence of a rational constant section with
$t=-1/2$ is consistent with it. We do not need to classify the
remaining polynomial witness coordinates of a section with $b=0$.
\end{remark}

\begin{theorem}[Existence and the mixed-signature closure]\label{sec:signature}
For the signed model and any number field $L$ the following are
equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a polynomial section over $\mathcal O_L$.
\item There is a constant section over $\mathcal O_L$.
\item The field $L$ has a complex place.
\end{enumerate}
If $L$ has both a real and a complex place, the Zariski closure of
the union of the images of integral sections in $X_L$ is exactly
$(B_X)_L$. At each fixed $\xi\in L^a$ the set of values of such
sections is nonthin in $(B_X)_{\xi,L}\simeq Y_L$.
\end{theorem}
\begin{proof}
The implication (iii) to (ii) is Proposition~\ref{sec:constants},
and (ii) implies (i). If $L$ is totally real, evaluate a proposed
integral section at the origin. Proposition~\ref{sec:real} gives
$b=0$ there. But the integral rigidity in the construction gives
$b=1$ at every integral point over a totally real ring. Equivalently
in \eqref{sec:bounded}, the summand for $b-u^2$ would give
$9u^4\le1$ in each embedding for a nonzero algebraic integer $u$.
Its norm could not be a nonzero integer.

In mixed signature the inclusion in $(B_X)_L$ is
Proposition~\ref{sec:real}. At any $\xi$ the values of the constant
sections already include $Y(\mathcal O_L)$, nonthin and in
particular Zariski dense in $Y_L$. Equation~\eqref{sec:product}
now gives equality of the closure. For instance a regular function
on the product vanishing on every constant graph is a polynomial
in $x$ whose coefficients vanish on $Y(\mathcal O_L)$, hence
vanish identically.
\end{proof}

\begin{corollary}[Section values and unrestricted integral points]
\label{sec:mixed}
In mixed signature let $\xi\in\mathcal O_L^a$. Then the integral
points of the fiber which are values of integral polynomial sections
are exactly those with $b=0$. The subset with $b\ne0$ is nonthin
in the whole fiber. Moreover, for any complex place $p$, any
nonempty open condition on integral points away from $p$ and any
given thin subset of the fiber, one can find an integral point
satisfying the condition, missing the thin set and unattainable
by an integral polynomial section.
\end{corollary}
\begin{proof}
An integral point with $b=0$ gives a constant section by
Lemma~\ref{sec:const}. No other point is a section value by
Proposition~\ref{sec:real}. The $b=0$ locus in the fiber is proper
closed. Add it to the prescribed thin set and apply the nonthin
approximation theorem off $p$ with integrality imposed at every
finite place.
\end{proof}

Here arbitrary precision in the open condition cannot enforce
the algebraic equality $b=0$. For instance one may start with the
values of a constant section, require agreement modulo a large
ideal and arbitrarily close agreement at every archimedean place
other than $p$, and still obtain points that cannot come from
\emph{any} section.

\subsection{A sharp choice of the omitted place}

Omitting a real place gives a different answer for constant sections
from omitting a finite or complex place.

\begin{proposition}\label{sec:realoff}
For any real place $p$ of $L$, strong approximation off $p$ fails
on $Y_L$, as well as on the total space $X_L$ and every fiber
above $\xi\in\mathcal O_L^a$.
\end{proposition}
\begin{proof}
At every real place including the omitted one, identity
\eqref{sec:bounded} gives $|u|\le1$ at every rational point.
Choose a basic open off $p$ imposing integrality at every finite
place and bounded open conditions on $u$ at every remaining
archimedean place. Such a nonempty open exists by the point
with $t=-1/2$ at infinity and the local constructions at finite
places. For a rational point satisfying the open, $u$ is an
algebraic integer bounded in absolute value in every embedding.
There are finitely many such $u$ since $\mathcal O_L$ is a lattice
in $L\otimes_\mathbb Q\mathbb R$.
At a single odd finite place one can choose an integral local
solution for every integral value of $t$, by the same two-square
calculation as before, setting any unused free coordinates to
zero. Since $2$ is a unit there, shrink the condition on $u$
to a nonempty residue ball missing the finite list. This leaves
a nonempty adelic open without a rational point.
\end{proof}

Thus the classification of single omitted places is exact. An
omitted finite place releases denominators and an omitted complex
place removes a bound on one conjugate. An omitted real place
still leaves the bound $|u|\le1$ there by the equation itself.

\section{Simultaneous values and jets of integral sections}\label{jet:sec}

Suppose now that $L$ is totally imaginary. For \emph{every} finite
subscheme of the affine base over $L$, restrictions of integral
sections form a nonthin set in the space of possible restrictions.
The sections can even be chosen of bounded degree in terms of the
length of the test. This formulation allows several evaluation
points and several orders of derivatives at once. The points need
not be rational or integral.

\subsection{The space of restrictions}

Let $D\subset\mathbb A^a_L$ be a nonempty finite closed subscheme,
let $A=\mathcal O(D)$ and let $d=\dim_L A$. We use $D$ in this
section for the test scheme, with the variable of the sign equations
included in $w$. Define $J_D$ by its functor on $L$-algebras:
\begin{equation}\label{jet:functor}
       J_D(C)=
       \left\{(z,v)\text{ over }A\otimes_L C:
                        q(v)=c(\bar x,z)\right\},
\end{equation}
where $\bar x$ denotes the tuple of images of the coordinate
functions in $A$. This is the Weil restriction of
$X_L\times_{\mathbb A^a_L}D$ along $D\to\operatorname{Spec}L$.
It is affine of finite type by choosing a basis of $A$ and equating
the $d$ coefficients in the displayed identity. This definition
imposes the equation even in nilpotent directions. The point of
$J_D(L)$ obtained by restricting a section $\sigma$ is denoted by
$\operatorname{ev}_D(\sigma)$.

\begin{theorem}[Integral sections on finite tests]\label{jet:main}
Let $L$ be totally imaginary. For every $D$ as above the variety
$J_D$ is smooth and geometrically integral. The set
\[
 \left\{\operatorname{ev}_D(\sigma):
       \ \sigma\text{ a section over }\mathcal O_L,\
       \deg\sigma\le 6\max(1,d-1)\right\}
\]
is nonthin in $J_D(L)$. Degree means the largest total degree of
the polynomial fiber coordinates in the given presentation.
\end{theorem}

First, the geometry of $J_D$ is elementary since the original map
is smooth. Second, an isotropic line gives polynomial sections with
a scalar fixed throughout the base. This already settles the
one-point density problem. For simultaneous evaluations the common
scalar is a constraint. Polynomial orthogonal transformations
remove it. The last step checks the geometric generic fiber, since
a dominant parametrization alone could have thin image on rational
points.

\begin{lemma}\label{jet:geometry}
Let $k$ be a field of characteristic zero, $B$ a nonzero finite
$k$-algebra and $\mathcal V$ a smooth affine scheme over $B$ of
constant relative dimension $n$ with nonempty geometrically integral
fibers. Its restriction of scalars to $k$ is smooth and geometrically
integral of dimension $n\dim_k B$.
\end{lemma}
\begin{proof}
Work over an algebraic closure $\bar k$. The algebra
$B\otimes_k\bar k$ is a finite product of local Artin algebras
with residue field $\bar k$. The restriction is the product of
the restrictions for these factors. For one factor $B_0$ with
maximal ideal $\mathfrak m$, use the quotients
$B_0/\mathfrak m^i$. The first stage is the geometric fiber.
At each further step the kernel is a square-zero vector space
$I=\mathfrak m^i/\mathfrak m^{i+1}$ killed by $\mathfrak m$.
Above an open admitting an \'etale coordinate map to affine
$n$-space over $B_0$, a lift of a point through that step amounts
to an arbitrary lift of the coordinates. Indeed the \'etale
lifting property gives a unique point with those lifted coordinates.
Choosing a vector-space splitting for the quotient identifies the
map on this open with projection from a product with
$\mathbb A^{n\dim_{\bar k} I}$. This description works on test
algebras over $\bar k$, so it proves local triviality as schemes.
The opens cover because all lifts have the same underlying
support as the reduction. Successive locally trivial affine-space
bundles over a smooth integral base are smooth and integral.
Summing the dimensions and then taking the product proves the lemma.
\end{proof}

Applied with $B=A$ this proves the geometric assertion in
Theorem~\ref{jet:main}, and gives dimension $d(\dim z+5)$, where
$\dim z$ denotes the number of coordinates in $z$.

\begin{lemma}\label{jet:degrees}
There are $d$ monomials $P_i$ in $x$ of total degree at most $d-1$
whose images form a basis of $A$. We may take $P_1=1$.
\end{lemma}
\begin{proof}
The images of polynomials of degree at most $j$ give an increasing
filtration starting in dimension one. Equality at two successive
steps makes the previous step stable under multiplication by all
$\bar x_i$, so it must be $A$. Hence the space is all of $A$ by
step $d-1$. Extract a basis from the monomials.
\end{proof}

\subsection{Sections with a fixed linear coordinate}

Choose $t_0\in\mathcal O_L$ with $c_0=c_*(t_0)\ne0$ and
$q(v_0)=c_0$ for some integral vector $v_0$. This is possible by
Lemma~\ref{sec:local}, using a complex place. Put
$z_0=(t_0,0,0,0)$, so $c(x,z_0)=c_0$ identically. In what follows
$t_0$ is fixed and $v_0$ varies on $Q_{c_0}$.

Write $(v,w)=\sum_i v_iw_i$, so $q(v)=(v,v)$. Since $L$ is
totally imaginary, $q$ is isotropic at every completion, hence over
$L$ by Hasse--Minkowski. Choose a nonzero isotropic vector $e$
and clear denominators to make it integral. There is an isotropic
$f$ over $L$ with $(e,f)=1$: take $f_0$ with $(e,f_0)=1$ and set
$f=f_0-q(f_0)e/2$. Put $W=\langle e,f\rangle^\perp$. This gives
coordinates
\[
             v=\alpha e+\beta f+w,\qquad
             q(v)=2\alpha\beta+q_W(w),\qquad \dim W=4 .
\]
Here $q_W$ is nondegenerate and $w$ in this decomposition denotes
only a vector in $W$, unrelated to the tuple of witnesses inside
$z$. Take a basis of $W$ consisting of integral vectors. We do not
require the basis change on $L^6$ to be integral unimodular.

Let $m=2(e,v_0)=2\beta_0$. We use the dense open $m\ne0$ on
$Q_{c_0}$ and choose $v_0$ integral there. For an arbitrary tuple
of integral polynomials $H_0(x)$ of the size of $z$ and an arbitrary
$W$-valued polynomial $H_1(x)$ with integral coefficients in the
chosen basis, set
\begin{equation}\label{jet:build}
 \begin{aligned}
       z(x)&=z_0+mH_0(x),& V(x)&=v_0+mH_1(x),\\
       v(x)&=V(x)+e\,\frac{c(x,z(x))-q(V(x))}{m}.
 \end{aligned}
\end{equation}
All coordinates are integral polynomials. Indeed both terms of
the numerator reduce coefficientwise to $c_0$ modulo $(m)$.
The identity $2(e,V)=m$ and isotropy of $e$ prove
$q(v)=c(x,z(x))$. The coordinate $\beta$ is identically $m/2$.

There is a useful interpretation over $L$ of the same formulas
restricted to $D$. Let $H_0,H_1$ range over the $L$-linear spans
of the $P_i$ in the corresponding coordinates. For fixed $v_0$
with $m\ne0$, \eqref{jet:build} parametrizes \emph{isomorphically}
the locus in $J_D$ with $\beta=m/2$ in $A$. Indeed the tuple $z$
and the $W$-part of $v$ are arbitrary, with unique coefficients
obtained by subtraction and division by $m$. The remaining
coordinate $\alpha$ is forced by the equation since $2\beta=m$
is a unit in $A$. These inverses commute with extension to any
$L$-algebra.

\begin{corollary}[One evaluation]\label{jet:one}
For every $\xi\in L^a$ the values at $\xi$ of integral sections
of degree at most two are nonthin in the fiber $(X_L)_\xi$.
\end{corollary}
\begin{proof}
Take $D$ to be the single point. The maps $H_i$ in the preceding
paragraph are constants. In $c(x,z)$ at fixed $z$ the only
dependence on $x$ comes from squares of affine functions, so $v$
has degree at most two. On the open $m\ne0$ the quadric of $v_0$
has free coordinates $m\in\mathbb G_m$ and $w_0\in W$, since
$\alpha_0=(c_0-q_W(w_0))/m$. Thus the parameter map to the
fiber over $\xi$ covers the open $\beta\ne0$ and has affine
four-space fibers there, with $w_0$ free.

The set of integral parameters is nonthin in the product of
$Q_{c_0}$ with the affine coefficient space by strong approximation
of the two factors off a complex place and
Theorem~\ref{thin:principle}. The required integral box is nonempty
by the choice of $t_0$. We can discard $m=0$. Nonthinness passes
to the image under a dominant map with geometrically integral
generic fiber, as in the pullback argument for thin sets. Thus
\eqref{jet:build} gives the assertion.
\end{proof}

In particular even sections of degree at most two have graphs
whose union is dense in $X_L$. A closed subset containing the
union would contain the entire fiber above every rational point
of the base. The projection is smooth and open, so the image of
its nonempty open complement would meet the rational base points.
For two evaluations the same argument with constant $m$ would
force equality of the two $\beta$ coordinates, a proper closed
condition.

\subsection{Removing the common-coordinate constraint}

We use an orthogonal transformation in the other isotropic
direction. For $r\in W$ set
\begin{equation}\label{jet:trans}
 U_r(\alpha,\beta,w)=
 \left(\alpha,\ \beta-(w,r)-\tfrac12\alpha q_W(r),\
                      w+\alpha r\right).
\end{equation}
Expansion gives $q(U_r v)=q(v)$ and $U_r U_{r'}=U_{r+r'}$.
This is the usual unipotent orthogonal transformation fixing $f$.
It can be used over the polynomial ring $L[x]$ or over $A$. In the
original coordinates its entries consist of the identity matrix
plus terms linear and quadratic in the four coordinates of $r$,
with fixed coefficients in $L$. Choose $0\ne\lambda\in\mathcal O_L$
clearing all these denominators. If $r=\lambda H_2(x)$ with
integral coefficient polynomials in the chosen basis, then the
matrix and its inverse have entries in $\mathcal O_L[x]$.
This includes all primes over two. Applying it to \eqref{jet:build}
therefore yields another integral section.

Let the three polynomial tuples $H_0,H_1,H_2$ have independent
coefficients on the $P_i$ of Lemma~\ref{jet:degrees}. Denote
their affine coefficient space by $E$. Define
\begin{equation}\label{jet:map}
 \Psi:(Q_{c_0})_{m\ne0}\times E\longrightarrow J_D,\qquad
       (v_0,H_0,H_1,H_2)\longmapsto
          (z,U_{\lambda H_2}v)|_D .
\end{equation}
Here $(z,v)$ is computed by \eqref{jet:build}. The map is regular
where indicated since only $m$ is inverted. The source is a product
of a dense open of a smooth quadric and an affine space, hence is
geometrically integral.

\begin{lemma}\label{jet:dominant}
The morphism \eqref{jet:map} is dominant and its geometric generic
fiber is integral.
\end{lemma}
\begin{proof}
Use the chart on $J_D$ on which the desired output coordinate
$\alpha'$ is a unit of $A$ after scalar extension. This is open
by the determinant of multiplication by $\alpha'$. The chart is
nonempty since we can set $\alpha'=1$, choose $z',w'$ freely and
solve for $\beta'$. In particular it contains the generic point.
Over an algebraic closure $F$ of the function field of $J_D$
write the generic data as $z',\alpha',\beta',w'$ with entries
in $A_F=A\otimes_L F$. Set $c'=c(\bar x,z')$.

The quadric point $v_0$ is described by $m\in F^\times$ and the
four coordinates of $w_0$. Since $\lambda\ne0$, the coefficients
of $H_2$ are equivalent to the choice of $r\in W\otimes_L A_F$.
Apply $U_{-r}$ to the desired output. By the isomorphism following
\eqref{jet:build}, the remaining coefficients $H_0,H_1$ exist and
are unique exactly when
\[
            \beta'+(w',r)-\frac{\alpha'}2 q_W(r)=\frac m2 .
\]
Completing the square and using $2\alpha'\beta'+q_W(w')=c'$
gives the equation
\begin{equation}\label{jet:inverse}
      q_W(r-w'/\alpha')=\frac{c'-m\alpha'}{(\alpha')^2}.
\end{equation}
This elimination is valid as an isomorphism of schemes over $F$:
all changes use polynomial operations and division by units,
including the inverse coefficient maps for the basis $(P_i)$.

In the variable $m$ exclude zero and the finitely many values for
which $c'-m\alpha'$ is a nonunit of $A_F$. There are only finitely
many since the image of $\alpha'$ in every residue field is
nonzero. For every other $m$, \eqref{jet:inverse} describes the
restriction of scalars of a smooth affine quadric of relative
dimension three with geometrically integral fibers. The four
coordinates of $w_0$ are unrestricted. Lemma~\ref{jet:geometry}
therefore gives a nonempty geometric fiber for these values of
$m$. In particular $\Psi$ is dominant and the map on adjoining
the coordinate $m$ to its output is also dominant. Over an
algebraic closure of $F(m)$ the same argument gives an integral
fiber.

We justify that nothing supported at an exceptional value of $m$
contributes a component. Let $K'$ be the function field of $J_D$.
The generic fiber before extending $K'$ to $F$ has a domain as
coordinate ring $B$, since the source of the dominant morphism
is integral and affine. By the second dominance assertion,
$K'[m]\to B$ is injective. Consequently $B$ is torsion-free over
this principal ideal domain, hence flat. After base change,
$B\otimes_{K'}F$ is flat over $F[m]$ and injects into its
localization over $F(m)$. The latter ring is a domain by the
geometric calculation above. This proves integrality of the
entire geometric generic fiber over $J_D$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{jet:main}]
The geometric assertion follows from Lemma~\ref{jet:geometry}.
The product $Q_{c_0}\times E$ satisfies strong approximation away
from a complex place by Lemma~\ref{app:q} and additive strong
approximation. It has an integral point. Its integral points are
nonthin by Theorem~\ref{thin:principle}, and those with $m\ne0$
remain nonthin on that open. Apply Lemma~\ref{jet:dominant} and
the pullback criterion \ref{thin:pullback}. Explicitly, a generically
finite cover of degree at least two of $J_D$ stays integral at the
generic point after pullback, with the same degree, by geometric
integrality of the generic fiber in characteristic zero. Any locus
discarded in passing to finite covers lies over a proper closed
subset. Thus a thin image would imply a thin set of parameters.

Finally, put $j=\max(1,d-1)$. All entries of $z,V$ in
\eqref{jet:build} have degree at most $j$, so $c(x,z(x))$ has
degree at most $4j$ by the total degree bound on the defining
equation. Division by the scalar $m$ adds no degree. The entries
of $U_{\lambda H_2}$ have degree at most $2j$, giving degree
at most $6j$ after multiplication. All these sections are integral
by construction. This proves the theorem.
\end{proof}

\subsection{Local variation, and a lower bound on degrees}

For a finite set of places we can supplement nonthinness by a
local assertion. This is an interior statement, without a claim
that the attainable values are dense in the entire adelic space.

\begin{corollary}\label{jet:local}
For any given finite list of finite places of $L$ there are nonempty
local opens in $J_D$ at these places such that the products of
the opens have the following property. For every nonempty open
subbox, the restrictions in Theorem~\ref{jet:main} lying in the
subbox are nonthin over $L$.
\end{corollary}
\begin{proof}
Use the map $\Psi$ of \eqref{jet:map}. In characteristic zero,
a dominant map between smooth varieties is smooth on a dense open
of the source. In this case one can also see it in
\eqref{jet:inverse}, where on the open with nonzero right side
at each residue field the quadratic equations are submersions,
including after restriction of scalars by the lifting argument
of Lemma~\ref{jet:geometry}. Choose an integral parameter in the
smooth open with $m\ne0$. Such parameters exist by the nonthinness
proved in Theorem~\ref{jet:main} for the parameter space. At each
listed place take a small neighborhood of this parameter consisting
of local integral parameters, with $m$ nonzero in the local field.
The local submersion theorem gives an open neighborhood of its
image inside the image of that neighborhood.

For any smaller nonempty open box take nonempty open preimages
in the chosen parameter neighborhoods. At every other finite
place retain integrality on the full parameter space. Use
Theorem~\ref{thin:principle} on $Q_{c_0}\times E$ off one complex
place and discard $m=0$. The remaining set is nonthin.
Proposition~\ref{thin:pullback} gives a nonthin image in the
prescribed subbox.
\end{proof}

\begin{proposition}[Linear dependence on length is necessary]
\label{jet:lower}
For each $d\ge2$ there is a length-$d$ test for which the values
of all sections of degree less than $d-1$ lie in a proper closed
subset of $J_D$, even if coefficients are allowed in $L$.
One can take $d$ distinct points of a line or the order-$(d-1)$
jet at one point along that line.
\end{proposition}
\begin{proof}
Take the first coordinate axis and the quotient
$A=L[x_1]/(P)$ for a monic polynomial $P$ of degree $d$, setting
the other coordinates to zero. Use $P$ with distinct rational
roots or take $P=x_1^d$. The $t$ coordinate of a section of degree
less than $d-1$ lies in the span of $1,x_1,\ldots,x_1^{d-2}$
in $A$. The corresponding linear condition on $J_D$ is proper,
since $t$ can be arbitrary on the chart with $\alpha=1$:
choose the remaining $z$ and $w$ freely and solve for $\beta$.
\end{proof}

Thus the factor six in Theorem~\ref{jet:main} may admit improvement,
but sublinear degree would fail for these tests. Even for reduced
tests, exact interpolation by integral polynomials may fail for
unrelated reasons. Take two points of the integer line congruent
modulo a proper nonzero ideal. Every integral polynomial takes
congruent values there. In the product of fibers one can choose
local solutions with different residues of $t$ at a common odd
prime of congruence by the two-square argument. No section can
realize those local conditions simultaneously. This explains why
the open neighborhoods in Corollary~\ref{jet:local} are obtained
from the parametrization.

\section{The finite-fold input and its precise role}\label{fin:start}

We now ask for control of \emph{all} integral points of a fiber. There
are three different finiteness issues here. In the original
Diophantine relation, a parameter may have only finitely many
admissible values of a designated coordinate. Each such value might
still have infinitely many lifts to the witnessing equation. Even if
all these sets are finite, there need be no algorithm to determine
when their enumeration is complete. We will separate the first two
issues by a representation theorem and exploit the last one in the
examples.

Throughout this part $K$ is a fixed totally real number field,
$R=\mathcal O_K$, and $d=[K:\mathbb Q]$. We include $R=\mathbb Z$.
We use $\mathbb N=\{0,1,\ldots\}$. Choose an integral basis of $R$.
The resulting integer coordinates give an enumeration of $R$ without
repetitions, with computable equality, addition and multiplication.
For multiplication one needs just the fixed integral table of products
of basis elements. Positive or negative signs refer to coordinates
when we use this presentation. They refer to a real embedding only
when such an embedding is specified. A subset of $R^a$ is
\emph{computably enumerable}, abbreviated c.e., when its coded
tuples can be listed by a machine, with repetitions allowed. A
unimodular change of basis and its inverse act computably, so the
choice of basis does not affect this notion.

\subsection{Three representation assertions}

For a relation $E\subseteq R^a$ a polynomial representation is a
polynomial $P\in R[X_1,\ldots,X_a,W_1,\ldots,W_m]$ satisfying
\[
        x\in E\quad\Longleftrightarrow\quad
        \mathcal W_P(x):=\{w\in R^m:P(x,w)=0\}\ne\varnothing.
\]
We say it is finite-fold if every $\mathcal W_P(x)$ is finite, and
single-fold if every $\mathcal W_P(x)$ has at most one point. Use the
same definitions over $\mathbb N$ with $P$ an integer polynomial
evaluated on nonnegative tuples. There the quantifiers over both
parameters and witnesses are restricted to $\mathbb N$. The distinction
of domains is essential. An integer polynomial with one nonnegative
solution can have infinitely many integral solutions.

The classical representation theorem of Davis, Putnam, Robinson and
Matiyasevich \cite{FFDPR,FFMRDP,FFJones} supplies ordinary
representations over $\mathbb N$. Over $\mathbb Z$ one uses signed
coordinates for inputs and four squares for nonnegativity. This
suffices for prescribing the integral image of \eqref{mod:model}
over $\mathbb Z$, including in the presence of the sign test.
The classical theorem alone gives no finiteness guarantee on the
witnesses. The history of the stronger problem includes the
exponential setting and the analysis of the number of auxiliary
tuples by Matiyasevich \cite{FFbound,FFtoward}. For related
finite-fold questions over other rings see Miller and Shlapentokh
\cite{FFMS}. In particular one should distinguish the existence of
an existential definition of the ordinary integers from having such
a definition with finite auxiliary sets.

We use two more recent inputs. We give exact references because
there is a further distinction between the natural-number and
number-ring statements.

\begin{theorem}[External single-fold theorem, OpenAI
\cite{FFsingle}]\label{fin:single}
For every integer $n\ge1$ and every c.e.\ set $S\subseteq\mathbb N^n$
there exist $m\ge1$ and $P\in\mathbb Z[A_1,\ldots,A_n,W_1,\ldots,W_m]$
such that for each $a\in\mathbb N^n$ the number of
$w\in\mathbb N^m$ solving $P(a,w)=0$ is $\mathbf 1_S(a)$.
\end{theorem}

\begin{theorem}[External finite-fold theorem, Truth Mines
\cite{FF404}]\label{fin:input}
Let $R$ be as above. Every c.e.\ $E\subseteq R^a$ has a finite-fold
polynomial representation over $R$.
\end{theorem}

We invoke these as external results. The second uses the
natural-number single-fold input in its proof, so their use does
not provide independent confirmations of that input. Below we give
the reduction for $\mathbb Z$ directly from Theorem~\ref{fin:single}.
For other totally real fields we describe precisely the added
number-theoretic assertion needed and verify how the formulation of
\cite{FF404} transfers to the one used here. Our arguments do not
purport to reprove the single-fold theorem or the finite-fold
arithmetic test for the ordinary naturals in every totally real ring.

\subsection{Coding with no unbounded choice of representatives}

Write $\beta=(\beta_j)_{1\le j\le d}$ for our integral basis. Put
\[
 \begin{split}
 D:\mathbb N^{2ad}&\longrightarrow R^a,\\
 D(z)_i&=\sum_{j=1}^{d}\beta_j(z_{ij}^+-z_{ij}^-).
 \end{split}
\]
Let $C(x)$ denote the tuple of positive and negative parts of the
integer coordinates of $x$, so $D(C(x))=x$. In particular the set
$D^{-1}(E)$ is c.e.\ whenever $E$ is c.e. To recognize one tuple,
compute its image and wait for it to occur in the enumeration.
Conversely a semidecision procedure for $D^{-1}(E)$ applied to
$C(x)$ semidecides $E$. This equivalence pertains to the
\emph{full} inverse image and uses no prior restriction to preferred
names.

For each coordinate require
\begin{equation}\label{fin:reduced}
                           z_{ij}^+ z_{ij}^-=0 .
\end{equation}
The only $z\in\mathbb N^{2ad}$ satisfying \eqref{fin:reduced} and
$D(z)=x$ is $C(x)$. Indeed the difference in each coordinate is
determined by basis independence, and its two nonnegative terms
cannot both be positive. Omitting \eqref{fin:reduced} would generally
make a finite-fold assertion false in this construction. For each
accepted input and each coordinate we could then add the same
arbitrary natural number to both representatives and obtain another
accepted name.

\begin{lemma}[Finite projection]\label{fin:proj}
Suppose $B\subseteq R^a\times R^b$ has a finite-fold representation.
If $B_x=\{y:(x,y)\in B\}$ is finite for every $x$, the image on
the first $a$ coordinates has a finite-fold representation.
More precisely, keeping $y$ as part of the witness gives the
disjoint union of the original witness sets indexed by $y\in B_x$.
\end{lemma}
\begin{proof}
Use the same polynomial and regard the last $b$ parameters as
additional variables. Its full witness set over $x$ is
$\coprod_{y\in B_x}\{y\}\times\mathcal W_P(x,y)$.
Each summand is nonempty and finite. Thus the new witness set is
finite exactly when $B_x$ is finite, which also proves the more
precise assertion without any assumption of a common bound.
\end{proof}

A finite collection of equations over $R$ can be replaced by the
sum of their squares equal to zero without altering the set of
$R$-solutions. It suffices here to use a single real embedding. In
particular a finite conjunction of finite-fold conditions on the
same fixed inputs is finite-fold. Take disjoint auxiliary variables
for each condition and use the product of their finite sets of
witnesses. This operation concerns points over $R$. Taking the sum
of squares does not generally preserve the scheme defined by a list
of equations, nor even the set of complex points.

\begin{proposition}[Transfer from a test for natural numbers]
\label{fin:test}
Assume Theorem~\ref{fin:single}. For a fixed totally real ring $R$
the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every c.e.\ subset of every positive finite power of $R$ has
a finite-fold representation over $R$.
\item The subset $\{n1_R:n\in\mathbb N\}$ of $R$ has a finite-fold
representation over $R$.
\end{enumerate}
\end{proposition}
\begin{proof}
The forward implication uses the c.e.\ enumeration of the indicated
subset. Conversely apply Theorem~\ref{fin:single} to
$D^{-1}(E)$ to obtain a polynomial $P(z,w)$. For an input
$x\in R^a$ impose the following three conditions over $R$.
\begin{enumerate}
\item $D(z)=x$, with $D$ interpreted by its displayed linear forms,
and \eqref{fin:reduced},
\item the test of (ii) on \emph{each} entry of $z$ and of $w$,
with separate witnesses,
\item $P(z,w)=0$.
\end{enumerate}
The second line puts the variables in the copy of the natural
numbers, where the first line forces $z=C(x)$. Evaluation of $P$
there gives the same vanishing condition as in $\mathbb Z$, since
$\mathbb Z\to R$ is injective. The tuple $w$ now exists exactly
when $x\in E$ and is unique if it exists. Each test in the second
line has only finitely many witnesses at these fixed values. A
finite product and Lemma~\ref{fin:proj} finish the proof. For
existence one could weaken single-fold to finite-fold over
$\mathbb N$ by taking a further finite union over $w$.
\end{proof}

Over $R=\mathbb Z$ the test of (ii) is simply
\[
                     v=h_1^2+h_2^2+h_3^2+h_4^2.
\]
Existence follows from Lagrange's four-square theorem, and every
$|h_i|$ is at most $\sqrt v$ for a fixed nonnegative $v$. Over larger
totally real rings the same equation would allow, for example,
the square of an algebraic integer outside $\mathbb Q$ when that
square is irrational. To see that such a square occurs, take an
irrational $\alpha\in R$. The difference of $(\alpha+1)^2$ and
$\alpha^2$ is irrational, so at least one of these squares is
irrational. Thus replacing (ii) by this equation in a general
totally real ring would not justify the use of the uniqueness
assertion in Theorem~\ref{fin:single}.

\subsection{The number-ring source and the witness convention}

Here is the interface with \cite{FF404} in more detail. The result
called \texttt{finite\_fold} there quantifies over a totally real
number field, an integral basis, the arity, and a subset of the
corresponding power of the integer ring. Its recursive enumerability
hypothesis is on tuples of $a(d\cdot2)$ natural coordinates under
the decoding just described. Reindexing a finite product does not
change the condition. The final object is one multivariate polynomial
whose indices split into input positions and witness positions.
The finiteness conclusion is on the full zero set of the witness
tuple with the inputs substituted. In particular there is no
residual projection for which we would have to prove a separate
finite-fiber estimate.

For the actual use of this statement, three issues about its
intermediate steps bear emphasis.
\begin{enumerate}
\item The natural-number single-fold input counts all the entries
of $w$. In \cite[Theorem~1.1 and Appendix~B]{FFsingle} the
uniqueness applies after the complete compilation to a polynomial.
The corresponding natural-number result used in \cite{FF404}
is in the \texttt{SingleFold} part of its core. In that statement
the evaluation of an integer polynomial is in the integers while
the input and witness tuples are natural. This is exactly the
combination required in Proposition~\ref{fin:test}.
\item The arithmetic step for $R$ is the finite-fold test in
Proposition~\ref{fin:test}(ii). In \cite{FF404} see
\texttt{NaturalTest} and \texttt{NaturalPolynomial} in the
\texttt{TotallyRealFiniteFold} development. The needed condition
has existential witnesses in $R$ with finite fibers. Merely
recognizing a congruence class of rational integers, or testing
positivity at every real place, would leave a gap here. The
transfer to a polynomial on natural tuples in the module
\texttt{Transfer} imposes the test on the input coordinates and
on the machine witnesses. The auxiliary variables introduced by
these tests account for the possible loss of uniqueness.
\item The final coordinate step in \texttt{Coordinates} and
\texttt{Main} uses the reduced lift. In our terminology
\eqref{fin:reduced} ensures that the last projection meets the
hypothesis of Lemma~\ref{fin:proj}. The use of an integral basis
requires no existential choices of basis vectors inside the
equation. They are coefficients. This assertion is for each
fixed ring. It does not give a universal polynomial with the
number field itself as input.
\end{enumerate}

This identifies the external input and verifies the changes of
domain and quantifier order used here. It also gives an alternative
to invoking the entire number-ring assertion for the examples
over $\mathbb Z$. We will explicitly use the latter alternative
when a procedure for finding \emph{all} lifts of a known positive
input is needed.

\subsection{A stronger property over the ordinary integers}

A finite-fold representation can have an extra property useful in
computability arguments. We say that its witnesses are
\emph{effectively listable on members} if there is a partial
algorithm on $x$ which for every $x\in E$ halts with the entire
finite list $\mathcal W_P(x)$, including a signal of completion.
There is no condition on the algorithm outside $E$. The analogous
definition applies to systems of equations. One may arrange
divergence off $E$ by first waiting for $x$ to enter the enumeration.
Ordinary enumeration of the individual witnesses would give no
signal of completion.

\begin{proposition}\label{fin:list}
Under Theorem~\ref{fin:single}, every c.e.\ $E\subseteq\mathbb Z^a$
has a finite-fold representation whose witnesses are effectively
listable on members. It may be chosen to be a system of equations
of degree at most two.
\end{proposition}
\begin{proof}
Use the construction in Proposition~\ref{fin:test}, with the
four-square test. Given $x\in E$, compute $C(x)$ and search in
$\mathbb N^m$ for the first solution of $P(C(x),w)=0$, in order
of increasing maximum coordinate and then lexicographically.
This search terminates, and the uniqueness in
Theorem~\ref{fin:single} tells us that the resulting tuple exhausts
the possible $w$. For each nonnegative coordinate $v$ in $(C(x),w)$
list the four-square representations by searching the box of radius
$\lfloor\sqrt v\rfloor$. Their product is an exhaustive list.

To reduce degrees, keep the input and all witness coordinates and
append the values of the internal gates of a fixed expression
for each equation. An addition or multiplication has a linear
or quadratic defining equation, respectively. For each old
tuple an ordered evaluation gives the only possible new
coordinates. Requiring the final value to be zero imposes the
original equation. Thus this replacement is a computable bijection
on witness sets, in both directions, and the list operation is
preserved.
\end{proof}

In particular existence of such a partial algorithm does not imply
decidability of $E$. If the algorithm has not terminated, one cannot
tell from a finite computation whether the input lies outside $E$.
By contrast, if the membership problem is decidable, the algorithm
can first test membership and output the empty list on a negative
input. For the representation just constructed, evaluating the
finite set of witnesses on \emph{all} inputs has exactly the
Turing degree of $E$.

\begin{remark}\label{fin:uniformity}
No inference of uniform construction of the polynomial from an
arbitrary index is needed for the index problems below. We apply
a representation theorem once to a universal c.e.\ relation, keeping
its enumeration index as a parameter. The resulting polynomial and
the number of variables are then fixed. A reduction only substitutes
an integer for the parameter. This is effective even when the
existence of the fixed polynomial has been proved nonconstructively,
since its finite coefficient list can be built into a program. This
distinction also applies to the fixed multiplication table of $R$.
\end{remark}

\section{Finite integral sets on a smooth quartic}\label{fin:models}

We first record exactly how many integral points the arithmetic
construction introduces. Then we change the parameter space to
separate the question of finding one point from that of finding
all points.

\subsection{The multiplicity of a witness}

For $x=(x_1,\ldots,x_a)\in R^a$ put
\[
 G_R(x_1)=
 \{(s,d_1,\ldots,d_4)\in R^5:
       s(1-s)=0,\quad x_1=(1-2s)\textstyle\sum_i d_i^2\}.
\]
The intermediate value $D=\sum_i d_i^2$ is uniquely determined
and is omitted from this notation. At a fixed input the set is
finite. Indeed $s$ is zero or one, and for every real embedding $\sigma$
the inequality
\[
                       |\sigma(d_i)|^2\le|\sigma(x_1)|
\]
bounds each $d_i$ in a bounded box under the full embedding of
$R$ as a lattice. For $R=\mathbb Z$ the set is always nonempty,
including when $x_1=0$. In fact if $r_4(n)$ counts ordered signed
four-square representations of $n\in\mathbb N$, we have
\begin{equation}\label{fin:sign}
   |G_{\mathbb Z}(x_1)|=
     \begin{cases}
        r_4(|x_1|),&x_1\ne0,\\
        2,&x_1=0.
     \end{cases}
\end{equation}
The second case has the all-zero vector for each choice of $s$.
For a general totally real ring the sign condition alone can fail
when $x_1$ has conjugates of different signs. We therefore use the
unsigned model when prescribing arbitrary relations over that ring.

\begin{theorem}[Finite integral images]\label{fin:transfer}
Assume Theorem~\ref{fin:input} for $R$, or just
Theorem~\ref{fin:single} when $R=\mathbb Z$.
Given $a\ge1$ and a c.e.\ relation $E\subseteq R^a$, there is a
smooth surjective morphism
\[
                       X\longrightarrow \mathbb A^a_R
\]
given by one equation of total degree at most four, with
geometrically integral fibers, such that $X_x(R)$ is finite for
each $x\in R^a$ and is nonempty exactly on $E$. The geometric
and local properties of the unsigned quartic construction apply.
If $P$ is the chosen finite-fold polynomial for $E$, then
\[
                         |X_x(R)|=2|\mathcal W_P(x)|.
\]
For $R=\mathbb Z$ one may instead use the signed family, with
\begin{equation}\label{fin:signedcount}
               |X_x(\mathbb Z)|=
                 2|G_{\mathbb Z}(x_1)|\,|\mathcal W_P(x)|.
\end{equation}
For either choice over $\mathbb Z$, under the single-fold input
one can require that all the points be effectively listable
on members.
\end{theorem}
\begin{proof}
Replace $P$ by its equations for ordered gate values as in the
proof of Proposition~\ref{fin:list}. The argument that gate values
are unique uses only the ring operations. In the signed case adjoin
the sign test before reducing degrees, with the additional variable
$D$. The possible extensions of a witness are then indexed precisely
by $G_R(x_1)$. Use the quartic \eqref{mod:model}. Its trace
calculation in Lemma~\ref{mod:trace} identifies the full integral
solution set with the disjoint union of two copies of the
solutions of the chosen system. In detail, $u=1+2t$ is $1$ or $-1$,
the marked variable $b$ equals one, the six square coordinates
are zero, and dividing the homogeneous witness and parameter-copy
coordinates by $u$ recovers the original solution. Both choices
of $u$ occur, with different values of $t$. The two asserted
counts follow. For \eqref{fin:signedcount} use also
\eqref{fin:sign} to deduce that the image has not changed.

The smoothness and fiber assertions are those of the model, as
are the local points and Brauer statements in
Propositions~\ref{mod:local} and \ref{mod:brauer}. Finally, in the integer case
choose the representation as in Proposition~\ref{fin:list}. For
each listed witness all gate values can be computed, all sign
choices enumerated within the stated boxes, and both lifts written
down. There are no other integral points to enumerate.
\end{proof}

The assertion concerns the set of sections of the integral model
over $\operatorname{Spec}R$ at each fixed integral parameter. The
scheme morphism has positive-dimensional fibers. Neither geometric
quasi-finiteness nor finiteness of rational points is an implication
of this result. In particular the rational section with $u=0$ of
the construction does not contradict even an empty integral fiber.
There $t=-1/2$.

\subsection{Changing which coordinates are parameters}

From now on $y$ denotes a parameter that will be moved into the fiber. We rename the parameter-copy variables in \eqref{mod:list} to $\eta$. Write a tuple of parameters as $(x,y)$ with $x\in R^a$, $y\in R^\ell$.
Let $X$ be the model over $\mathbb A^{a+\ell}_R$ and let
\[
        Y=X\xrightarrow{\ \ } \mathbb A^{a+\ell}_R
                   \xrightarrow{\ \operatorname{pr}_1\ }\mathbb A^a_R
\]
denote its total space viewed over the smaller base. Thus the $y$
coordinates are retained as variables of the equation. Use $X_{x,y}$
for a fiber of the first map and $Y_x$ for a fiber of the composite.

\begin{lemma}[Forgetting parameters]\label{fin:forget}
The morphism $Y\to\mathbb A^a_R$ is smooth and surjective, of the
same total degree bound in the given presentation. Its geometric
fibers are integral, factorial and have only constant units.
The number-field variety obtained by fixing an integral $x$ and
passing to $K$ has a rational point and Brauer group
$\operatorname{Br}K$. The local integral solubility and
approximation assertions for fixed parameters persist with these
free coordinates. On integral points there is a decomposition
\begin{equation}\label{fin:disjoint}
                       Y_x(R)=
           \coprod_{y\in R^\ell}\{y\}\times X_{x,y}(R),
\end{equation}
where the right side records the free coordinate only once.
\end{lemma}
\begin{proof}
Smooth surjections compose, and no substitution increasing degrees
has been made. To see the geometric assertions directly, in
characteristic two the affine-space calculation still eliminates
$t$. In other characteristics the splitting of the six squares
still gives an equation
\[
                  AB+CD+EF=G
\]
where the polynomial on the right now includes $y$ among its
variables, independently of $A,B,C,D,E,F$. The equation is
primitive linear in $B$ and remains irreducible after setting
$A=0$ by the same argument in $D$. Thus the coordinate ring is a
domain, $A$ is prime, and inverting $A$ leaves a Laurent polynomial
ring with polynomial variables. The factoriality and units
argument applies unchanged. The rational section used for fixed
parameters may be evaluated at $y=0$, and the open with $A$
inverted over the algebraic closure has the same Brauer vanishing
as before. The argument of Proposition~\ref{mod:brauer} applies to this
geometric fiber as well. At each completion one may fix $y=0$
for solubility. For approximation with open conditions on $y$,
one uses additive approximation for these coordinates along with
the other unconstrained coordinates before solving the six-square
equation, as in Corollary~\ref{thin:partial}. Finally the coordinates $y$
of an integral point are themselves integral, and every point
over these values gives a point of the composite fiber. This proves
\eqref{fin:disjoint}.
\end{proof}

\begin{corollary}[Sections after changing the base]\label{fin:sections}
In the signed construction over $\mathbb Z$, suppose the parameter
used for the sign test is among the retained coordinates and
$a\ge1$. After forgetting any of the other coordinates, a polynomial
section over the integers of a number field exists if and only if
the field has a complex place.
\end{corollary}
\begin{proof}
If the field has a complex place, use the section over the original
base and set the forgotten coordinates equal to zero. If the field
is totally real, evaluate any proposed section at all rational
integer values of the retained coordinates. The other base values
supplied by that section are integral. Thus the trace argument
forces $u=\pm1$, $b=1$, all residuals zero and the square variables
zero pointwise. Since the integer lattice is Zariski dense, these
are polynomial identities, with $u^2=1$ and hence $u$ constant.
The sign variable after division by $u$ is an idempotent in a
polynomial domain, hence zero or one throughout. This would express
the retained sign parameter as an everywhere nonnegative or an
everywhere nonpositive real polynomial after choosing a real
embedding. Taking that parameter successively equal to $1,-1$
is a contradiction.
\end{proof}

Turning a forgotten coordinate into a constant, as in this
proof, would not alone prove density of the sections in the enlarged
fibers.

\subsection{Counting the fibers of a fixed relation}

For any $E\subseteq R^{a+\ell}$ write $E_x=\{y:(x,y)\in E\}$. By
Theorem~\ref{fin:transfer} and Lemma~\ref{fin:forget} we have
\begin{equation}\label{fin:image}
   \operatorname{pr}_y(Y_x(R))=E_x,\qquad
         |Y_x(R)|=\sum_{y\in E_x} m(x,y),
\end{equation}
where each $m(x,y)$ is a positive finite integer. In the unsigned
construction it is exactly $2|\mathcal W_P(x,y)|$. When the test
is signed on the first retained coordinate over the ordinary
integers, this last expression is multiplied by
$|G_{\mathbb Z}(x_1)|$, independently of $y$. In particular
\begin{equation}\label{fin:equiv}
         |Y_x(R)|<\infty\quad\Longleftrightarrow\quad
                            |E_x|<\infty.
\end{equation}
The corresponding criterion for nonemptiness needs only the
ordinary representation, with no assertion that $m(x,y)$ be
finite. The direction from left to right in \eqref{fin:equiv}
also needs only the projection. The reverse direction is where
the new arithmetic input enters.

For $\ell=1$, the projection of $Y_x(R)$ to the marked affine line
is Zariski dense in $\mathbb A^1_K$ exactly when $E_x$ is infinite.
Indeed a nonzero polynomial in one variable over $K$ has only
finitely many roots. If the question is posed solely in terms of
density of that projection over $\mathbb Z$, ordinary MRDP already
suffices. The finite-fold input makes density on this line and
infinitude on the original fiber coincide. Density in the whole
fiber is a much stronger requirement.

\section{Infinitude and uniform finiteness on a fixed family}
\label{fin:hierarchy}

These consequences use a fixed equation even when the input
instances range over codes for arbitrary computations. The number
of ambient variables is fixed for each construction. All the
equations below retain the geometric and approximation properties
of Lemma~\ref{fin:forget}. Over $\mathbb Z$ they can be signed on
the first retained coordinate so that
Corollary~\ref{fin:sections} also applies.

\subsection{Index sets}

For terminology on computability see \cite{FFRogers,FFSoare}.
A set is $\Pi^0_2$ if membership has the form $\forall j\,\exists t\,P$
with a computable predicate $P$ and quantifiers over $\mathbb N$.
The class $\Sigma^0_2$ is its complementary class and $\Pi^0_3$
allows a universal natural quantifier in front of a $\Sigma^0_2$
predicate. We use computable many-one reductions for these
completeness assertions. For ring parameters the fixed coding
above is understood. Each assertion below of hardness over $R$
will already hold on the parameters in the copy of $\mathbb N$
under $n\mapsto n1_R$. This copy is decidable from the integral
coordinates, by testing whether the tuple is a nonnegative
integer multiple of the coordinate tuple of $1_R$.

Let $W_e\subseteq\mathbb N$ be the set listed by the program of
index $e$ in a standard effective enumeration. We recall the
underlying index argument to make explicit the order of the
quantifiers.

\begin{lemma}\label{fin:idx}
The index set $\{e:W_e\text{ is infinite}\}$ is $\Pi^0_2$-complete
and its complement is $\Sigma^0_2$-complete. The set
\[
   \{e:\text{for every }j,\ \{i:\langle j,i\rangle\in W_e\}
                                               \text{ is finite}\}
\]
is $\Pi^0_3$-complete for any fixed effective pairing with effective
inverse.
\end{lemma}
\begin{proof}
Infinitude means that for every $b$ some stage of the enumeration
contains at least $b$ distinct elements. Conversely, for any given
predicate $\forall j\,\exists t\,P(n,j,t)$ with decidable matrix,
enumerate $m$ as soon as witnesses have been found for all $j<m$.
This can be done by stage $s$ tests with $m,t\le s$, allowing
repetitions. If the predicate holds all $m$ eventually occur,
and otherwise the least failing $j$ bounds the enumeration.
A program for this enumeration can be written effectively from
$n$ by inserting $n$ as a constant in the fixed algorithm. This
proves the first assertion and its complement.

For the final index set the stated upper bound follows by
prefixing the universal quantifier to finiteness of one column.
Given a predicate $\forall j\,Q(n,j)$ with $Q$ of class
$\Sigma^0_2$, apply the previous construction uniformly to the
complement of $Q(n,j)$ and dovetail the column enumerations.
The column of index $j$ is finite exactly when $Q(n,j)$ holds.
Combining them by the chosen pairing gives the required effective
map from $n$ to an index.
\end{proof}

\begin{theorem}[Soluble fibers with complete infinitude test]
\label{fin:inf}
Under the input of Theorem~\ref{fin:transfer} there is one
smooth quartic family over $\mathbb A^1_R$ such that every
$R$-parameter has an integral point, and
\[
                \{x\in R: |Y_x(R)|=\infty\}
\]
is $\Pi^0_2$-complete. This set is also the locus where the
projection of the integral points to one fixed affine coordinate
line is Zariski dense. A point of each fiber is computable from
the parameter.
\end{theorem}
\begin{proof}
Apply \eqref{fin:image} to
\[
   E=(R\times\{0\})\ \cup\
        \{(e1_R,(i+1)1_R): e,i\in\mathbb N,\ i\in W_e\}.
\]
The initial set is decidable and the second can be enumerated
by simultaneous simulation. Over a natural index $e$ the
presence of $0$ ensures solubility independently of $W_e$, and
infinitude is precisely infinitude of $W_e$ by
\eqref{fin:equiv}. The predicate on all $R$-parameters is
$\Pi^0_2$ directly. For each $b$ require a code for $b$ distinct
solutions to the fixed equation. The coding and the checks are
computable, since equality and the ring operations are computable.
The projection assertion follows from the one-dimensional density
criterion. Finally a search over the integral tuples until a first
point appears always halts. It may even require that the marked
coordinate be zero.
\end{proof}

The computed choice of a point in the last proof is an arbitrary
function on the discrete parameter set. For the signed family over
$\mathbb Z$ no polynomial choice exists even over the integers of
a totally real extension. Thus the obstruction to a section in this
example is compatible with a uniform algorithm for finding a point
that uses no oracle.

\begin{theorem}[Whole subfamilies]\label{fin:whole}
With the same representation input there is a smooth family
$Y\to\mathbb A^2_R$ as in Lemma~\ref{fin:forget} such that
every integral parameter has a point and
\[
          \{x\in R:\text{for every }z\in R,\
                                 |Y_{x,z}(R)|<\infty\}
\]
is $\Pi^0_3$-complete. In particular deciding whether a family is
finite-fold over its entire integral parameter line has this
hardness even for the lines obtained by specializing the first
parameter of one fixed polynomial. Over $\mathbb Z$ these lines can
all satisfy the conclusion of Corollary~\ref{fin:sections}.
\end{theorem}
\begin{proof}
Use the three-coordinate relation
\[
 R^2\times\{0\}\ \cup\
 \{(e1_R,j1_R,(i+1)1_R): e,j,i\in\mathbb N,\
                                \langle j,i\rangle\in W_e\}.
\]
Project only the last coordinate away from the base. At $x=e1_R$,
$z=j1_R$ the integral fiber is finite exactly when the $j$th
column of $W_e$ is finite. At parameters outside the indicated
copy of $\mathbb N^2$ the marked value is restricted to zero,
so the fiber is finite. The lower bound follows from
Lemma~\ref{fin:idx}, while the upper bound holds by quantifying
universally over $z$ in the $\Sigma^0_2$ test for finiteness of a
single fiber. For the last assertion sign the variable $z$ by
ordering it first in the construction. At any fixed integer $x$
the resulting constant sections over non-totally-real rings may
be restricted to the line. The real sign obstruction still applies
to the free parameter $z$.
\end{proof}

Compare the finite-fold hypothesis in the discussion of infinitude
in \cite[\S11, especially Remark~11.11]{FFGanz}. The quantifier
calculation for columns is classical. The restrictions retained
here are the single smooth quartic, the freedom to require points
everywhere over the original ring, and the geometric properties
already proved for it. These conclusions use the finiteness of the
\emph{whole} witness set. An assertion that a particular coordinate
has only finitely many admissible values would give the wrong
implication in the column test.

\subsection{No computable bound even in a fixed finite family}

The distinction between the eventual finiteness of each enumeration
and an effective stopping rule has a quantitative manifestation.
Use absolute logarithmic height $h$ normalized so that for a
positive rational integer $j$, $h(j)=\log j$. We set $h(0)=0$.
The designated coordinate in the next result always has values
in the ordinary nonnegative integers in $R$. Thus no choice of
extension of an absolute value is involved.

\begin{theorem}[Eventual domination]\label{fin:fast}
Under the input of Theorem~\ref{fin:transfer} there is a smooth
quartic family $Y\to\mathbb A^1_R$ as in
Lemma~\ref{fin:forget} such that all its sets of integral points
$Y_x(R)$ are nonempty and finite. There is a coordinate $y$ such
that, for $x=n1_R$, each of
\[
    |Y_x(R)|,\qquad
    \max_{P\in Y_x(R)} |y(P)|,\qquad
    \max_{P\in Y_x(R)} h(y(P))
\]
eventually exceeds every total computable function
$g:\mathbb N\to\mathbb N$ of $n$. The coordinate image is an
initial interval of the ordinary natural numbers.
\end{theorem}
\begin{proof}
Fix a standard enumeration $\varphi_i:\mathbb N\rightharpoonup
\mathbb N$ of the partial computable functions. Form the relation
\begin{align*}
 E={}&R\times\{0\}\\
 &{}\cup\{(n1_R,j1_R):n,j\in\mathbb N,\ 
     \exists i\le n\ \big(\varphi_i(n)\text{ halts with output }
                                                \ge j\big)\}.
\end{align*}
This is c.e.\ by simultaneous enumeration of the halting
computations and printing the finite initial interval up to each
reported value. At fixed $n$, at most $n+1$ computations are used
and each halting one has a finite output. The marked values
therefore make up the ordinary interval $[0,H(n)]\cap\mathbb N$,
where
\[
       H(n)=\max\big(\{0\}\cup
          \{\varphi_i(n): i\le n,\ \varphi_i(n)\text{ defined}\}\big).
\]
There is no requirement of knowing which of these computations
terminate. At the other parameters the only marked value is zero.
By \eqref{fin:image} and \eqref{fin:equiv} all the asserted
finiteness and nonemptiness properties follow.

Given $g$, take one index $i$ for the total function
$n\mapsto 2^{2g(n)+2}$. For every $n\ge i$ we have
\[
        |Y_{n1_R}(R)|\ge H(n)+1,\qquad
        H(n)\ge 2^{2g(n)+2},\qquad
        \log H(n)\ge (2g(n)+2)\log 2>g(n).
\]
These prove the three simultaneous bounds with the same threshold.
\end{proof}

This diagonal argument is related to non-effective estimates for
exponential Diophantine equations \cite{FFbound}. Here one fixes
the total degree and the number of variables in advance, and only
one parameter of one equation varies. Even an upper estimate
depending on the whole equation after specialization, provided
that it were computable and always valid on finite soluble
instances of this family, would give a computable function of $n$
by substitution.

\begin{remark}
Replacing the integer input $n$ by its bit length in such a proposed
bound cannot help. The bit length itself is a total computable
function of $n$. The result concerns maxima and counts. A point
can still be found uniformly at every input, and its height is
bounded by a computable function of the input by the guaranteed
termination of that search. Uniformly computable data attached to
a selected point need not bound the other points of the same
fiber.
\end{remark}

\subsection{The information content of cardinality}

We use Turing reducibility of total functions, allowing queries
for exact function values. A finite list of tuples is coded as
one integer, in a fixed computable order without repetitions.
Its degree is the ordinary Turing degree of this integer-valued
function. For every finite subset of $R^b$ use the maximum absolute
value of any integral-basis coordinate as a radius, with radius
zero for the empty set.

\begin{lemma}[Three exhaustive descriptions]\label{fin:count}
Let a family of finite sets $S_x\subset R^b$ have a uniformly
decidable membership relation. Then the functions giving the full
list, the cardinality and the radius of $S_x$ have the same Turing
degree. This degree is c.e.
\end{lemma}
\begin{proof}
From the list obtain the cardinality and radius directly. From the
cardinality search the increasing finite coordinate boxes until
the required number of distinct elements has been found. The zero
case returns the empty list immediately. From the radius test the
whole finite box in that radius. For the degree assertion the
predicate
\[
                           |S_x|\ge j
\]
is c.e.\ uniformly in $(x,j)$ by search for distinct tuples.
Queries to this set recover the cardinality by looking for the
first failed test, which exists by finiteness. In the reverse
direction a cardinality query answers a threshold question.
\end{proof}

In particular this lemma applies to all integral points of each
finite fiber in the given affine coordinates. It also applies
to finite coordinate images when their membership is decidable,
a qualification that cannot simply be removed from the equivalence
with radius.

\begin{proposition}\label{fin:fastdegree}
The family in Theorem~\ref{fin:fast} can be taken to have full-list
degree exactly the halting degree, denoted by $\mathbf 0'$.
In the displayed construction even the function $H$ alone has
that degree.
\end{proposition}
\begin{proof}
The upper bound for the list is Lemma~\ref{fin:count}, and
projection gives the upper bound for $H$. Given a machine and
input, form an index $i$ for the partial function which ignores
its argument, simulates that machine on the specified input, and,
if it halts, returns the number of simulated steps. At input $i$
this computation contributes to the maximum defining $H(i)$ if
it halts. Therefore it suffices to simulate the specified machine
for $H(i)$ steps, testing also the initial state. This decides
halting with one query, proving both lower bounds.
\end{proof}

\section{Independent computational degrees in coordinate projections}
\label{fin:coordinates}

We now prescribe which information survives forgetting selected
coordinates. We work over $\mathbb Z$ so that
Proposition~\ref{fin:list} is available, and assume
Theorem~\ref{fin:single}. For a fixed smooth quartic family over a
line with nonempty finite sets of integer points, distinguish $m$
fiber coordinates $y_1,\ldots,y_m$. Write $[m]=\{1,\ldots,m\}$.
For $T\subseteq[m]$ let
\[
         L_T(n)=\{(y_i(P))_{i\in T}:P\in Y_n(\mathbb Z)\}.
\]
We regard $L_T$ as a function on all $n\in\mathbb Z$ with values
coded as finite lists. In particular $L_\varnothing$ always consists
of the empty tuple. The full list of points includes all the
auxiliary coordinates of the quartic, not just $y_1,\ldots,y_m$.

There are immediate necessary conditions on the Turing degrees of
the $L_T$.
\begin{enumerate}
\item Each $\deg_T L_T$ is a c.e.\ degree. Indeed the sets are
uniformly enumerable by projecting enumerated points. Their
cardinalities are computable from the lists, and conversely a
cardinality gives a stopping test for enumeration of distinct
images. The cardinality thresholds are again c.e.
\item If $S\subseteq T$ then $\deg_T L_S\le\deg_T L_T$, since the
smaller list is obtained by projection and deletion of repetitions.
\item $\deg_T L_\varnothing=\mathbf 0$. Every projected list has
degree at most that of the full list of points.
\end{enumerate}
Here the subscript in the notation $\deg_T$ stands for Turing
degree independently of the choice of subset. These conditions
turn out to suffice.

\begin{theorem}[All monotone diagrams]\label{fin:spectrum}
Fix $m\ge1$ and assign a c.e.\ Turing degree $\mathbf a_S$ to each
$S\subseteq[m]$, with $\mathbf a_\varnothing=\mathbf 0$ and
$\mathbf a_S\le\mathbf a_T$ whenever $S\subseteq T$. Let $\mathbf b$
be any c.e.\ degree with $\mathbf b\ge\mathbf a_{[m]}$. Under
Theorem~\ref{fin:single} there is a smooth quartic family
$Y\to\mathbb A^1_{\mathbb Z}$ with the conclusions of
Lemma~\ref{fin:forget} and Corollary~\ref{fin:sections}, whose
integer fibers have the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each $Y_n(\mathbb Z)$ is nonempty and finite. The full list,
its cardinality and its radius all have degree $\mathbf b$.
\item For each $S$, the list $L_S$ and its cardinality have degree
$\mathbf a_S$. In fact the relation of membership in $L_S(n)$ as
a function of $n$ and a proposed projected tuple has that degree.
\item The marked coordinates take values in a fixed finite box
depending only on $m$. The all-zero marked tuple belongs to
$L_{[m]}(n)$ for every $n$.
\end{enumerate}
\end{theorem}

\subsection{The finite relation underlying the construction}

We first describe a relation on a fixed finite alphabet. For each
nonempty $S\subseteq[m]$ choose a c.e.\ set $A_S\subseteq\mathbb N$
of degree $\mathbf a_S$, and a c.e.\ set $B\subseteq\mathbb N$
of degree $\mathbf b$. View all these as subsets of $\mathbb Z$
by taking the indicator to be zero at negative integers. For every
nonempty $S$ introduce a block of bits
\[
                         (z_{S,i})_{i\in S}.
\]
A block is allowed at $n$ when it has even parity, or when
$n\in A_S$. Write $P_S(n)$ for the set of allowed blocks.
Its cardinality is $2^{|S|-1}$ in the first, restricted case
$n\notin A_S$, and $2^{|S|}$ when $n\in A_S$. There are no
constraints between different blocks. In addition introduce one
bit $h$, with allowed values $0$ and, if $n\in B$, also $1$.

For each $i$ fix an ordering of the $2^{m-1}$ nonempty subsets
containing $i$. Put the bits $z_{S,i}$ in that order in the binary
expansion of $y_i$, using exactly $2^{m-1}$ positions, including
any leading zeros. Thus
\[
           0\le y_i<2^{\,2^{m-1}}.
\]
Knowledge of $y_i$ gives precisely one bit from each block
containing $i$. Denote by $D_n$ the set of $(y_1,\ldots,y_m,h)$
obtained from all permitted simultaneous choices. The relation
$D=\{(n,y,h):(y,h)\in D_n\}$ is c.e. Indeed, check the finite box,
decode, and for every odd block wait for $n$ to enter its designated
set. Also wait for $n$ to enter $B$ if $h=1$. There are only
finitely many such requirements for a given tuple, so simultaneous
enumeration semidecides all of them. All the sets $D_n$ include
the all-zero tuple and are finite.

\begin{lemma}[Reading a projection]\label{fin:parity}
Let $D_{n,T}$ be the projection of $D_n$ to $(y_i)_{i\in T}$.
Then the list $D_{n,T}$ is computable from the finitely many
bits $\mathbf 1_{A_S}(n)$ for nonempty $S\subseteq T$, and
determines all those bits. More explicitly,
\begin{equation}\label{fin:parcount}
 |D_{n,T}|=
 2^{\,|T|2^{m-1}-(2^{|T|}-1)
               +\sum_{\varnothing\ne S\subseteq T}\mathbf 1_{A_S}(n)} .
\end{equation}
\end{lemma}
\begin{proof}
In a block indexed by $S\not\subseteq T$ any assignment of the
observed bits extends to even parity by choosing one unobserved
bit. The choice $h=0$ is always allowed. Hence the only restrictions
on the projection are the parity constraints on complete blocks
$S\subseteq T$. They are independent, as their bit positions are
disjoint. Among the $|T|2^{m-1}$ observed bits, each of the
$2^{|T|}-1$ possible complete nonempty blocks removes one bit of
freedom exactly when the corresponding membership fails. This
gives the count and the upper bound on the information needed.

Conversely for any fixed nonempty $S\subseteq T$, set one bit of
its block equal to one and all the other observed bits equal to
zero. The resulting tuple belongs to $D_{n,T}$ if and only if
$n\in A_S$. All other blocks accept zero, so this is a direct test
even when several complete blocks are present.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fin:spectrum}]
Apply Theorem~\ref{fin:transfer} in its signed form with the
effective list property to the parameters $(n,y,h)$ and the c.e.\
relation $D$. Use the sign test on $n$. Keep only $n$ as a base
coordinate by Lemma~\ref{fin:forget}. The other parameters become
marked coordinates, with $h$ retained in the fiber but excluded
from the lists $L_T$. We obtain
\[
                      L_T(n)=D_{n,T}
\]
by \eqref{fin:image}. This proves nonemptiness, finiteness and the
box and zero assertions, as well as the claimed geometric properties.
Lemma~\ref{fin:parity} gives, for each nonempty $T$,
\[
                    \deg_T L_T=
            \bigvee_{\varnothing\ne S\subseteq T}\mathbf a_S
                         =\mathbf a_T.
\]
Here the join of finitely many degrees is the degree of their
tagged union, obtainable by asking all of the finitely many
membership questions. The last equality uses monotonicity and
the presence of $T$ itself. Testing membership has the same degree
since the box is known. The list and count equivalence follows by
enumerating distinct projected tuples until the given number has
been reached. In particular one need not invert the sum of bits
in \eqref{fin:parcount} by knowing the other bits in advance.

The full list reveals membership in $B$ by the occurrence of $h=1$.
Conversely an oracle for $B$ can determine $D_n$ exhaustively,
since it computes membership in every $A_S$ and these reductions
are needed for only finitely many fixed sets. For each tuple in
$D_n$, use the algorithm listing all witnesses on a known member
as in Theorem~\ref{fin:transfer}. Concatenation gives the full
list of points, exhaustively by \eqref{fin:disjoint}. This is where
a bare finite-fold property would be insufficient for the desired
upper bound. Lemma~\ref{fin:count} gives the two further assertions
of (i).
\end{proof}

\subsection{Separation of proper projections from the full list}

\begin{corollary}\label{fin:joint}
For every $m\ge2$ and c.e.\ degree $\mathbf c$ the same type of
smooth quartic can be chosen with $m$ marked bits such that
every proper subset of the marked bits realizes its entire cube
at every integer parameter, whereas the full marked list has
degree $\mathbf c$. The full list of points and its cardinality
can simultaneously have degree $\mathbf c$.
\end{corollary}
\begin{proof}
Use only the block for $S=[m]$, omitting the others, and omit
$h$. Accept every even assignment and also the odd ones if $n$
belongs to a chosen c.e.\ set $A$ of degree $\mathbf c$.
A projection onto fewer than $m$ positions always has a missing
bit available to correct the parity. The full marked list has
cardinality $2^{m-1}$ off $A$ and $2^m$ on $A$, and the proof
of Theorem~\ref{fin:spectrum} gives the assertion for the entire
solution set.
\end{proof}

In this example all binary observations taken one at a time have
constant support. Even knowing all the supports obtained by omitting
a single observation need not allow one to compute the support of
the joint observation. This concerns supports of projections. We
are not asserting uniformity of the numbers of lifts of different
tuples in a support.

\begin{example}[A three-coordinate choice]
Take c.e.\ sets $A,B$ and let the first two coordinates contain
a parity block released on $A$, the last two another block released
on $B$. The middle coordinate can store its two bits as an integer
between zero and three. Every one-coordinate list is fixed, and so
is the list on the outer pair. The two successive pairs have
degrees $\deg_T A$ and $\deg_T B$, respectively, while the complete
marked list has their join. This follows by applying the two
parity tests independently. For instance the pair of conditions
on the four bits $u,v,w,z$ before packing reads
\[
             (u=v\ \text{or}\ n\in A),\qquad
             (w=z\ \text{or}\ n\in B),
            \qquad (y_1,y_2,y_3)=(u,v+2w,z).
\]
By adding a block released only on a set of higher degree and
involving all three coordinates one can increase the joint degree
without changing the degrees of any of the three pairs.
\end{example}

\begin{corollary}[Finite partially ordered systems]\label{fin:poset}
Given a finite nonempty partially ordered set $J$ and an
order-preserving map $j\mapsto\mathbf d_j$ to the c.e.\ degrees,
one can realize the map by projections of a single family in
Theorem~\ref{fin:spectrum}. Whenever $i\le j$, the $i$th projection
can be read by coordinate deletion from the $j$th projection.
The coordinate inclusion relation can be taken to be exactly the
given partial order, including when different indices have the same
assigned degree.
\end{corollary}
\begin{proof}
Use $J$ for the set of coordinate labels. Assign the degree
$\bigvee_{i\in S}\mathbf d_i$ to each subset $S$, with the empty
join equal to $\mathbf 0$. These are c.e.\ degrees because the
joins are finite. Use the subset $S_j=\{i:i\le j\}$ to observe
$j$. The join on $S_j$ equals $\mathbf d_j$ by monotonicity, and
$S_i\subseteq S_j$ is equivalent to $i\le j$.
\end{proof}

\subsection{What requires effective listing?}

If one is concerned only with the projected lists in
Theorem~\ref{fin:spectrum}, one may omit the demand on $\mathbf b$.
Then the same projection argument works over any totally real $R$
under Theorem~\ref{fin:input}, using the unsigned model, encoding
each bit string by a rational integer, and declaring the sets
$A_S$ empty at parameters outside the ordinary natural numbers.
Only the lower and upper tests on the marked tuples are needed,
since the integral image on those coordinates is exactly $D_n$.
No listing on members is used for this version. In particular all
proper marked lists in Corollary~\ref{fin:joint} can still be kept
constant.

Over $\mathbb Z$ even the finite cardinality of the \emph{whole}
fiber can be dropped from the hypotheses if one asks only for
the projection diagram. The finite box and the c.e.\ test for the
allowed marked tuples are already enough for ordinary MRDP to
produce the same projections. This observation isolates three
levels of the argument.
\begin{enumerate}
\item Ordinary representation suffices for the information in the
marked lists and the visible decidability distinctions.
\item Finite-fold representation is sufficient to impose
finiteness of the entire lift as well.
\item Effective listing on members of the prescribed relation is
what allows the separate exact upper degree bound on the full
solution list. Proposition~\ref{fin:list} obtains this from the
single-fold input over the naturals.
\end{enumerate}

For clarity, the third condition is stronger than the second as a
property of a given presentation. Indeed let $A$ be a noncomputable
c.e.\ set and consider the relation of pairs
\[
                 \{(n,0):n\in\mathbb Z\}
                        \ \cup\ \{(n,1):n\in A\}.
\]
Present it by the signed finite-fold quartic and move the second
parameter into the fiber. The resulting relation on $n$ is the
entire integer line, and every fiber is finite. A procedure
exhaustively listing its points on members would be total, and the
occurrence of marked value $1$ would decide $A$. The effective
listing used above takes as input the \emph{marked tuple} as well
as $n$, before this projection. It does not survive arbitrary
finite projections. None of these computability statements
bounds the time required even on those inputs on which the
procedures are guaranteed to terminate.

\section{Deciding whether a polynomial choice exists}\label{choice:sec}

The signed model has no sections over $\mathbb Z$, independently of
its image. We now vary the sign test to encode a given c.e.\ condition
in the existence of a section itself. The pointwise integral image
will be the whole base. We keep two coordinates on the base, an
index $n$ and a freely varying input $x$. A question concerning
sections for a given $n$ always refers to the map over the entire
$x$-line.

\begin{theorem}[A section problem with all pointwise answers positive]
\label{choice:main}
For every c.e.\ set $E\subseteq\mathbb Z$ there exists a smooth
surjection
\[
               \mathcal X\longrightarrow\mathbb A^2_{\mathbb Z}
\]
given by a single equation of total degree four, with the following
properties. Write $\pi_n$ for the family over the $x$-line at an
integer $n$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each $(n,x)\in\mathbb Z^2$ has an integral lift. Such a lift
can be computed without a membership oracle.
\item For every integer $n$ there is a constant section of $\pi_n$
over $\mathbb Q$, over $\mathbb R$, over every $\mathbb Z_p$, and
over $\mathbb Z[1/p]$ for each prime $p$. Over the integers of
any number field with a complex place there is a constant section
as well.
\item For every integer $n$ the following are equivalent:
\[
 \begin{aligned}
 n\in E
 &\ \Longleftrightarrow\ \pi_n\text{ has a section over }\mathbb Z\\
 &\ \Longleftrightarrow\ \pi_n\text{ has a section over }\mathbb Z
                      \text{ of degree at most one}.
 \end{aligned}
\]
There is no constant section over $\mathbb Z$.
\item The fibers over integral pairs have the geometric, local
and approximation properties of Theorem~\ref{main:point}.
\end{enumerate}
If the finite-fold input over $\mathbb Z$ is used, the construction
also makes every set $\mathcal X_{n,x}(\mathbb Z)$ finite. For each
$n$ the set of all integral polynomial sections of $\pi_n$ is then
finite, and every such section has degree one.
\end{theorem}

\subsection{A selector in the quadratic system}

Take a system of equations $g_j(N,W)=0$ of total degree at most
two representing $E$ over the integers. Here $N$ is a copy of
$n$, and $W$ includes the intermediate variables of the quadratic
presentation. The equations can be chosen with finite sets of
$W$ if we start with a finite-fold representation. Denote the set
of solutions at $n$ by $G_n$. Denote a copy of the variable $x$
by $X'$. Put $U=(s,D,d_1,d_2,d_3,d_4)$ and define
\[
         p_1=s(1-s),\qquad
         p_2=D-\sum_{i=1}^4 d_i^2,\qquad
         p_3=X'-(1-2s)D.
\]
Use a variable $\epsilon$ and fresh variables $G'_j,P'_i$. Take
the following quadratic system:
\begin{equation}\label{choice:list}
\begin{aligned}
 &\epsilon(1-\epsilon)=0,\\
 &G'_j=g_j(N,W),\qquad \epsilon G'_j=0,\qquad
              (1-\epsilon) W=0,\\
 &P'_i=p_i(X',U),\qquad (1-\epsilon)P'_i=0,\qquad
               \epsilon U=0 .
\end{aligned}
\end{equation}
Vector equations are imposed coordinate by coordinate. The prime
on a variable means a fresh coordinate, not a derivative. In
particular neither row contains a product of three variables.
Defining $G'_j,P'_i$ even when the corresponding equation is
inactive prevents free choices in the unused branch.

For fixed $N=n$ and $X'=x$ there are two disjoint possibilities.
If $\epsilon=0$ then $W=0$ and $U$ solves the sign equations at
$x$. There are $\nu(x)$ possibilities as in Lemma~\ref{mod:sign},
always at least one. To find one, choose the sign of $x$ and search
the finite box $|d_i|\le\sqrt{|x|}$ for a representation by four
squares. If $\epsilon=1$ then $U=0$ and $W\in G_n$, independently
of $x$. In either case all primed coordinates are forced.

\subsection{Computation of the section set}

\begin{proof}[Proof of Theorem~\ref{choice:main}]
Apply \eqref{mod:model} to \eqref{choice:list}, taking $(N,X')$
as the two parameter copies. Do not add another unconditional
sign test. The construction is of degree exactly four: the term
$t^4$ has a strictly positive coefficient after setting the other
coordinates to zero. The integral correspondence gives, in the
finite case,
\begin{equation}\label{choice:count}
          \#\mathcal X_{n,x}(\mathbb Z)=2\nu(x)+2\#G_n .
\end{equation}
In general one has the same disjoint union with two choices of
$u$. The branch $\epsilon=0$, with $u=1$, gives the pointwise
procedure in (i). All proofs of the geometric and approximation
assertions of Theorem~\ref{main:point} concerned arbitrary initial
quadrics. This gives (iv).

The constant-section construction of Lemma~\ref{sec:local} uses
only the form of the residuals in \eqref{mod:model}, so still
applies. At $b=0$ all parameters disappear, giving a constant
section simultaneously in $n$ and $x$ over each of the rings in
(ii). For the rational solution take $t=-1/2$ and all $y,w,b$
zero with two of the six $v_i$ equal to $1/4$ and the others zero.

Now let a polynomial section over $\mathbb Z$ be given at $n$.
At every integer $x$, integral rigidity gives $u^2=1$, $b=1$,
$v=0$ and vanishing of the residuals. These are polynomial
identities since the set of integers is infinite. Thus $u$ is
identically one or minus one. Dividing the homogenized coordinates
of weight one by this unit gives an integral polynomial solution of
\eqref{choice:list} with $N=n$, $X'=x$. The recovered selector
$\epsilon$ is idempotent in $\mathbb Z[x]$ and so constant. If it
is zero, then $s$ is again an idempotent and
\[
                        x=(1-2s)\sum_{i=1}^4d_i(x)^2 .
\]
The right side has fixed sign on the real line. This is impossible.
Thus $\epsilon=1$, and evaluation at $x=0$ gives a member of $G_n$.

Conversely take any $W\in G_n$. Set $\epsilon=1$, $U=0$, $G'_j=0$.
The first two $P'_i$ are zero and the third equals $x$.
This gives an affine-linear choice in \eqref{choice:list}. For
either fixed sign of $u$, multiply the weight-one coordinates by
$u$ and set $t=(u-1)/2$, $b=1$, $v=0$. This is an integral
polynomial section of degree one. A constant one is impossible
because its recovered $X'$ must be $x$.

When $G_n$ is finite, a polynomial tuple taking all its values on
the integers in $G_n$ is constant, coordinate by coordinate.
Hence \emph{all} integral sections of $\pi_n$ in this case are
obtained from the preceding construction. Their number is exactly
$2\#G_n$, including zero when $G_n$ is empty.
\end{proof}

\begin{corollary}\label{choice:hard}
There is a fixed smooth quartic family for which the set of integer
indices admitting a section over $\mathbb Z$ is c.e.-complete. This
is still true if the question is restricted to affine-linear
sections. The local, rational, localized and pointwise assertions of
Theorem~\ref{choice:main} hold at every index.
\end{corollary}
\begin{proof}
Take $E$ c.e.-complete. One can enumerate candidate polynomials
and check the coefficient identities, so both tests are c.e.
The equivalences in Theorem~\ref{choice:main} give the lower
bounds by the identity on the index.
\end{proof}

The obstruction here is compatible with a rational section and
integral sections at every prime, even with an integral choice
for each integer input computable by a fixed finite search. In the
finite-fold version the sections form a finite set whenever they
exist. The decision theorem itself uses only ordinary representation.

\subsection{A case with no external representation input}

Take $E$ to be the integer squares and $g_1(N,W)=W^2-N$.
Use just this equation and \eqref{choice:list} in \eqref{mod:model}.
With $n=2$ there are no integral sections of the resulting equation
over the $x$-line, and with $n=4$ there are four. At $x=0$ the
first family has four integral points and the second has eight.
At $x=1$ there are respectively sixteen and twenty, since the
representations of one are given by a choice of one coordinate and
its sign. The same transition from zero sections to a positive
number can be prescribed on an arbitrary c.e.\ set by changing
only the system tested in the second branch.

\section{Proofs of the introductory theorems}

\begin{proof}[Proof of Theorem~\ref{main:sign}]
Apply the Diophantine representation theorem
\cite{FFDPR,FFMRDP} to $E$, using signed integer coordinates
as in Section~\ref{mod:sec}. Adjoin the test of
Lemma~\ref{mod:sign}. It adds witnesses for every integer value
of the first parameter, so the image of the system is still $E$.
Pass to \eqref{mod:model}. The two signs in the integral
description of Corollary~\ref{mod:cardinality} occur over precisely that
image. Smoothness and the assertions on geometric fibers follow
from Section~\ref{mod:geometry}. Proposition~\ref{sec:constants}
gives the localized sections. The real restriction and the
mixed signature closure are proved in
Theorem~\ref{sec:signature}, with the totally imaginary density
following from Corollary~\ref{jet:one}. Indeed a closed
set containing the section graphs then contains the whole fiber
at every $L$-point of the base. The projection is open and the
$L$-points of affine space are dense, so this closed set is $X_L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:point}]
Apply the local constructions of Proposition~\ref{mod:local}
and the product estimate of Corollary~\ref{mod:product} at the chosen
parameter. In particular the adelic space away from a finite
place is nonempty. Theorem~\ref{app:main} now supplies an
$L$-point. The Brauer and finite cover assertions follow from
Section~\ref{mod:invariants}. Theorem~\ref{thin:main} strengthens
the positive approximation statement to nonthinness, and
Proposition~\ref{sec:realoff} excludes the remaining places.
Combine Theorem~\ref{pur:main} with the argument of Corollary~\ref{thin:puncture} on the open complement for the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:jets}]
Apply Theorem~\ref{jet:main} to the signed model, retaining the
finite scheme structure of $D$. The one-point assertion is
Corollary~\ref{jet:one}. No assumption on the number of
Diophantine witnesses enters the construction of the evaluation
map.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:finite}]
For integer parameters use the conversion following Theorem~\ref{fin:single}
and the finite transfer of Theorem~\ref{fin:transfer}. The sign
test has only finitely many witnesses at each integer. The
argument for sections uses no other feature of the initial
presentation, so all three preceding theorems still hold.
For the second assertion use the input of Theorem~\ref{fin:input}
over the fixed totally real ring directly, without adjoining a
sign test. The proof for individual fibers applies after extension
because the coefficients are still integral and the six squares
and the smoothing variable are unchanged. Finally apply
Theorem~\ref{fin:spectrum} over $\mathbb Z$. The degree for the
empty subset is forced since every input has a lift, and the
degree of listing the full points bounds every projected degree
by taking the indicated coordinates and removing repetitions.
The construction realizes all the stated choices subject to
these restrictions.
\end{proof}

\begingroup\raggedright

\endgroup
\end{document}